\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array,longtable}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\Qbar}{\overline{\QQ}}

\newcommand{\eps}{\varepsilon}

\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Exc}{\operatorname{Exc}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Lab}{\mathsf{Lab}}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAA}{\mathbb A}
\newcommand{\cX}{\mathcal X}
\newcommand{\cS}{\mathcal S}
\newcommand{\cL}{\mathcal L}
\newcommand{\cI}{\mathcal I}
\newcommand{\cO}{\mathcal O}

\newcommand{\cY}{\mathcal Y}
\newcommand{\cE}{\mathcal E}
\newcommand{\nc}[1]{\langle\!\langle #1\rangle\!\rangle}

\title{Isomorphism of smooth projective varieties is undecidable:\\ a universal equivalence relation in one family over the projective line}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct a smooth projective morphism $\cX\to\PP^1_\QQ$ with geometrically integral fibres such that, for every field $k$ of characteristic zero, the relation ``$\cX_p\otimes k\cong\cX_q\otimes k$'' on rational parameters $p,q\in\PP^1(\QQ)$ does not depend on $k$ and is a universal computably enumerable equivalence relation. In particular isomorphism to one fixed fibre is complete for computably enumerable sets, and the isomorphism problem for smooth projective varieties over $\Qbar$, over $\QQ$ and over $\CC$ is undecidable. This answers the first part of Question~9.15 of Hexagon 2612.00860 and the projective case of the question of Totaro recorded by Poonen. The complex fibres are simply connected, mutually diffeomorphic, of Kodaira dimension zero, and birational to one product of K3 surfaces; they have the same class in the Grothendieck ring of varieties and isomorphic Chow motives.

The fibres are iterated blowups of a product $Y\times T$ of K3 surfaces along explicit smooth centres, one of which moves with the parameter. The K3 factors are nodal $(2,2,2)$ surfaces in $(\PP^1)^3$ whose two nodes have prescribed tangent cones. We prove that for a Zariski-dense set of rational parameters such a surface has geometric Picard number five and that the automorphisms preserving both exceptional conics form the group generated by the three deck involutions; the tangent cones can be fixed in advance, so the actions on the two conics are prescribed. An abstract isomorphism of two fibres is shown to be a product automorphism respecting all centres, which turns ordinary isomorphism into a finite system of simultaneous equations in $\PGL_2$. We implement normal closures of relators in a free group with these equations and show, using the congruence extension property of $C'(1/12)$ words and Britton's lemma, that a universal word problem is reached.

We also prove: undecidability within every Kodaira dimension $-\infty,0,1,2,\dots$ (isomorphism of varieties of general type being decidable); a fixed smooth simply connected projective variety over $\QQ$ whose automorphism group is not finitely generated and for which Poonen's problem of mapping a fixed point into a subvariety is undecidable without any Diophantine input; non-computability of the degree of isomorphisms, against decidability of polarized isomorphism; an explicit polynomial bound for the dimension in terms of a group presentation; and a universal base-ring law.
\end{abstract}

\tableofcontents

\section{Introduction}\label{s:intro}

\subsection{The question}

In 2007 B.~Totaro asked B.~Poonen whether the problem of deciding if two varieties are isomorphic might be undecidable. Poonen recorded the question in his survey of undecidable problems \cite[\S12.3]{Poo14} and in \cite[Remark~1.5]{Poo11}, and noted that at the time there was no field over which the answer was known; the special case of finitely generated commutative algebras, that is of affine varieties, was also open \cite[\S13.1]{Poo14}. The affine case was settled in \cite[Theorem~9.1]{Ganz00860}: isomorphism of affine varieties over $\QQ$, $\Qbar$ or $\CC$ is undecidable, already with a fixed normalisation or for smooth quasi-affine varieties. The same paper asks, as Question~9.15:

\begin{quote}
\emph{Is isomorphism of smooth projective varieties over $\Qbar$ decidable?}
\end{quote}

\noindent The projective case is different in kind. A projective variety has no algebra of global functions to compare, a smooth projective variety of general type has a finite and computable automorphism group, and isomorphism is decidable whenever $\omega_X$ or $\omega_X^{-1}$ is big \cite[Theorem~8.1]{Yas23}, for projective schemes of dimension one \cite[Theorem~7.3]{Yas23} and for K3 surfaces with finite automorphism group \cite[Theorem~11.3]{Yas23}. Isomorphism of projective schemes is in any case semi-decidable \cite[Proposition~3.2]{Yas23}. In this paper we show that the answer to Question~9.15 is negative, and we determine the complexity exactly: it is that of a universal computably enumerable equivalence relation.

\subsection{Main results}

Recall that a \emph{ceer} is a computably enumerable equivalence relation on $\NN$, and that a ceer $E$ is \emph{universal} if every ceer $R$ is computably reducible to it: there is a total computable $f$ with $i\mathrel{R}j\iff f(i)\mathrel{E}f(j)$ \cite{GG01,ALMNSS14,IMNN14}. Fix a computable bijection between $\NN$ and $\PP^1(\QQ)$, so that equivalence relations on $\PP^1(\QQ)$ can be compared with ceers.

\begin{mainthm}\label{thm:A}
There is a smooth projective morphism $\pi\colon\cX\to\PP^1_\QQ$ whose fibres $X_p=\pi^{-1}(p)$ are geometrically integral, with the following properties.
\begin{enumerate}
\item \emph{(Field independence.)} For $p,q\in\PP^1(\QQ)$ and every field $k$ of characteristic zero, $X_p\otimes_\QQ k\cong X_q\otimes_\QQ k$ over $k$ if and only if $X_p\cong X_q$ over $\QQ$. Write $p\sim q$ for this relation.
\item \emph{(Universality.)} The relation $\sim$ on $\PP^1(\QQ)$ is a universal ceer.
\item \emph{(Completeness.)} There is $p_0\in\PP^1(\QQ)$ such that $\{p\in\PP^1(\QQ):X_p\cong X_{p_0}\}$ is a c.e.-complete set.
\item \emph{(Geometry.)} The complex fibres are simply connected, of Kodaira dimension $0$, mutually diffeomorphic, and birational to one fixed product of K3 surfaces. All fibres $X_p$, $p\in\PP^1(\QQ)$, have the same class in the Grothendieck ring $K_0(\mathrm{Var}_\QQ)$ and isomorphic Chow motives with rational coefficients.
\end{enumerate}
\end{mainthm}

The fibres are obtained from a fixed variety by blowing up along a fixed list of smooth centres together with a single moving centre; the moving centres $Z_p$ are mutually isomorphic over $\QQ$. Thus every invariant that is additive or multiplicative under blowups along isomorphic centres is constant on the family, while isomorphism is as complicated as a computably enumerable equivalence relation can be.

\begin{corollary}\label{cor:B}
Let $k\in\{\QQ,\Qbar,\CC\}$. There is no algorithm which decides, given two smooth projective varieties over $k$ defined by homogeneous equations with coefficients in $\QQ$, whether they are isomorphic over $k$. More precisely, isomorphism of smooth projective varieties over $k$, on such presentations, is a universal ceer, and isomorphism to one fixed smooth projective variety is c.e.-complete. Moreover, for every nonzero commutative $\QQ$-algebra $R$, $X_p\otimes_\QQ R\cong X_q\otimes_\QQ R$ as $R$-schemes if and only if $p\sim q$; so the isomorphism problem for smooth projective $R$-schemes is undecidable over every such $R$.
\end{corollary}

The ingredients that make Theorem~\ref{thm:A} work are of independent interest. The first is a K3 surface with completely controlled symmetries along two curves.

\begin{mainthm}\label{thm:K3}
Let $A_1,B_1,A_2,B_2\in\PGL_2(\QQ)$, and assume that $A_j$ and $B_j$ have no common fixed point on $\PP^1(\Qbar)$ for $j=1,2$. There is a K3 surface $S$ over $\QQ$ with disjoint smooth rational curves $C,D$, parametrised over $\QQ$ by $\PP^1$, such that $\rho(S_{\Qbar})=5$ and:
\begin{enumerate}
\item the group $\Stab(C,D)$ of automorphisms of $S_{\Qbar}$ preserving $C$ and $D$ individually is generated by three involutions defined over $\QQ$, and is isomorphic to the free product $\ZZ/2*\ZZ/2*\ZZ/2$;
\item the symplectic part of $\Stab(C,D)$ is free of rank two, and its image in $\PGL_2\times\PGL_2$ under restriction to $C\times D$ is exactly the group generated by $(A_1,A_2)$ and $(B_1,B_2)$.
\end{enumerate}
\end{mainthm}

The surfaces are nodal hypersurfaces of multidegree $(2,2,2)$ in $(\PP^1)^3$ whose two nodes have prescribed tangent cones, and $C,D$ are the exceptional conics of the resolution; they are close relatives of the Wehler K3 surfaces studied in \cite{Weh88,CO15}. The point of Theorem~\ref{thm:K3} is that the tangent cones are fixed \emph{before} the Picard number is computed: we prove that the geometric generic Picard number of the family with fixed cones is five (Section~\ref{s:picard}) and then specialise using Maulik and Poonen \cite{MP12}.

The second ingredient is a rigidity statement for blowups of products of K3 surfaces (Theorem~\ref{thm:labeltest}), which converts an abstract isomorphism of two blowups into a family of simultaneous equations
\[
v_e=g_{t(e)}\,u_e\,g_{s(e)}^{-1}\qquad(e\in E)
\]
in $\PGL_2$, with unknowns $g$ constrained to lie in the groups of Theorem~\ref{thm:K3}. The third is group-theoretic: within the very restricted calculus of relations that these equations permit, we impose arbitrary relators of a special shape on a free group of rank two (Section~\ref{s:groups}), and we show that relators of this shape already produce a universal word problem (Section~\ref{s:universal}).

\medskip
The method yields several further results.

\begin{mainthm}\label{thm:fixed}
There is a smooth projective geometrically integral variety $W$ over $\QQ$, simply connected over $\CC$ and of Kodaira dimension zero, such that every automorphism of $W_\CC$ is defined over $\QQ$, $\Aut(W_\CC)$ is not finitely generated, and the following holds. There are a rational point $w\in W(\QQ)$ and a computable family $(Z_q)_{q\in\PP^1(\QQ)}$ of smooth geometrically integral subvarieties of $W$ such that
\[
\{q\in\PP^1(\QQ):\ g(w)\in Z_q\text{ for some }g\in\Aut(W_\CC)\}
\]
is c.e.-complete, and ``$Z_p$ and $Z_q$ lie in one $\Aut(W_\CC)$-orbit'' is a universal ceer on $\PP^1(\QQ)$.
\end{mainthm}

Poonen proved that for a suitable fixed smooth projective $X$ over $\QQ$ and fixed $x\in X(\QQ)$ the problem of whether an automorphism maps $x$ into a varying subvariety is undecidable \cite[Theorem~1.2]{Poo11}; his proof reduces Hilbert's tenth problem over $\ZZ$. Theorem~\ref{thm:fixed} gives the same conclusion with the exact complexity, a simply connected variety of Kodaira dimension zero, and no Diophantine input. Smooth projective varieties with discrete but not finitely generated automorphism groups were first constructed by Lesieutre \cite[Theorem~1]{Les18}, in dimension six, and by Dinh and Oguiso \cite[Theorem~1.1]{DO19} in every dimension at least two; in Theorem~\ref{thm:fixed} the failure of finite generation is forced by computability.

\begin{mainthm}\label{thm:kodaira}
For every $\kappa\in\{-\infty,0,1,2,\dots\}$ there is a smooth projective morphism to $\PP^1_\QQ$ whose fibres have Kodaira dimension $\kappa$ and which satisfies parts (1)--(3) of Theorem~\ref{thm:A}.
\end{mainthm}

In contrast, isomorphism of varieties of general type, $\kappa=\dim$, is decidable \cite[Remark~12.3]{Poo14}, \cite[Remark~1.3]{Poo11}, \cite[Theorem~8.1]{Yas23}. Theorem~\ref{thm:kodaira} shows that no weaker bound on the Kodaira dimension helps.

\begin{mainthm}\label{thm:degree}
Fix a relatively very ample line bundle on $\cX/\PP^1$ and the resulting embeddings $X_p\subset\PP^N_\QQ$. There is no computable function $b(p,q)$ such that $X_p\cong X_q$ implies the existence of an isomorphism given by forms of degree at most $b(p,q)$. In contrast, it is decidable whether $X_p$ and $X_q$ are isomorphic by an isomorphism preserving the polarisations.
\end{mainthm}

Finally we make the construction quantitative. The relative dimension of $\cX$ is $6m+2$, where $m$ is the number of auxiliary K3 surfaces, and $m$ is bounded by an explicit polynomial in the size of a presentation of a finitely presented group with universal word problem (Theorem~\ref{thm:dimbound}).

\subsection{Strategy}

Let us describe the construction in the order in which it is assembled.

\emph{Vertices.} Each auxiliary K3 surface $S$ of Theorem~\ref{thm:K3} carries two labelled curves $C,D\cong\PP^1$. The symplectic automorphisms preserving both curves act on $C\times D$ through the group generated by $(A_1,A_2)$ and $(B_1,B_2)$. When $A_1,B_1$ generate a free group, this group is the graph of the homomorphism $A_1\mapsto A_2$, $B_1\mapsto B_2$. Thus every surface supplies a binary relation on $\PGL_2$, namely the graph of a homomorphism between two-generator subgroups.

\emph{Edges.} Take a product $Z=\prod_iS_i^3\times T$, where $T$ is a K3 surface over $\QQ$ with trivial geometric automorphism group \cite{vL06} whose rational points serve as ``levels''. At distinct levels we blow up: loci marking every curve on every copy; the small diagonals of the triples $S_i^3$, followed by a quadric in the exceptional divisor which detects whether an automorphism preserves the holomorphic two-form; and graphs of projective transformations $u_e$ between labelled curves. An abstract isomorphism between two such blowups induces a birational self-map of $Z$, which must be a product of automorphisms of the factors (Lemma~\ref{lem:birprod}); matching the centres then gives exactly the simultaneous equations displayed above (Theorem~\ref{thm:labeltest}).

\emph{Group theory.} With these equations one can compose graphs of homomorphisms, reverse them, conjugate by fixed matrices and pin labels to the identity. Using Sanov's free subgroup $\Gamma=\langle a,b\rangle$ of $\PSL_2(\ZZ)$, its index-two subgroup $L$ with basis $x=b,\ y=aba^{-1},\ z=a^2$, and the involution of $L$ induced by $t\mapsto 2/t$, we produce the graph of the retraction $L\to F=\langle x,z\rangle$ killing $y$, and the automorphisms $M_B$ of $L$ fixing $x,z$ and sending $zx^{-1}yz\mapsto D(B)^{-1}zx^{-1}yz\,B$. Composing, we obtain the equivalence relation of the quotient $F/\nc{\psi(B)^{-1}B}$ for every $B$ in the kernel of a character $\chi$ of a rank-two free subgroup $P\le F$ (Theorem~\ref{thm:relator}). Products of such relations give $F/\nc{\psi(B_1)^{-1}B_1,\dots,\psi(B_K)^{-1}B_K}$.

\emph{Universality.} A finitely presented group with universal word problem \cite[Theorem~2.5]{NS18} is converted into a presentation whose relations all have the form $w=\iota(w)$ for an involution $\iota$ of the alphabet, by a Mihailova fibre product and an HNN extension; Britton's lemma shows that nothing is lost. Substituting $C'(1/12)$ words and using the congruence extension property \cite[Lemma~4.2]{KKW22} embeds this group into a quotient of the required shape (Theorem~\ref{thm:univQ}).

\emph{The moving centre.} Pinning the input label to the identity, the output label of the whole system takes exactly the values of the normal subgroup $N=\ker(F\to Q)$. A point $p$ on the output curve is blown up at a fresh level; then $X_p\cong X_q$ exactly when $q\in N\cdot p$. Since $F$ acts freely on the orbit of $1\in\PP^1$, this is the word problem of $Q$.

\subsection{Relation to earlier work}

Undecidability of isomorphism problems has a long history in topology and algebra. Markov proved that homeomorphism of closed four-manifolds is undecidable \cite{Mar58}, using the unsolvability of the word problem for finitely presented groups due to Novikov \cite{Nov55} and Boone \cite{Boo59}; isomorphism of finitely presented groups is undecidable by Adian \cite{Adi57} and Rabin \cite{Rab58}. Higman's embedding theorem \cite{Hig61} identifies the finitely generated subgroups of finitely presented groups with the recursively presented groups, and is the source of the universal word problems used below. In algebraic geometry, the negative solution of Hilbert's tenth problem \cite{Mat70} underlies most known undecidability results, for example \cite{Poo11}; our construction does not use it.

The present paper continues \cite{Ganz00860}, whose Section~9 proves undecidability in the affine case by realising Mihailova's fibre product inside the automorphism group of a character variety, and whose Proposition~9.14 realises a universal ceer by smooth projective surfaces over an artificial computable algebraically closed field (not over $\Qbar$). The paper \cite{Ganz01546} uses blowups of a product of three K3 surfaces with prescribed automorphisms on an exceptional conic, of the same triquadric type as here, to construct infinitely many twisted forms of a sixfold; it contains a universal simultaneous conjugacy relation in an abstract finitely generated group, but no statement about isomorphism of varieties. The papers \cite{Ganz03149} and \cite{Ganz00539} prove undecidability results on a fixed smooth projective variety (global quotients of stable bundles; connectivity by rational curves). None of these papers, and nothing we found in the literature, addresses the isomorphism problem for smooth projective varieties over $\Qbar$; Yasuda \cite{Yas23} treats it as open, as does \cite{Poo14}.

Poonen's undecidability of mapping a point into a subvariety \cite{Poo11} uses Hilbert's tenth problem and automorphism groups of explicit varieties; our Theorem~\ref{thm:fixed} uses group theory instead. Truong showed that the existence of isomorphisms of bounded degree is decidable \cite[Theorem~4.8]{Tru}; Theorem~\ref{thm:degree} shows that no computable bound exists in general. Totaro discussed automorphism groups of K3 surfaces and their relation to arithmetic groups \cite{Tot12}; automorphism groups of K3 surfaces are finitely generated by Sterk \cite{Ste85} (see \cite[Corollary~15.2.4]{Huy16}), so undecidability cannot come from a single K3 surface in the same way. The automorphism groups of general $(2,\dots,2)$ hypersurfaces in $(\PP^1)^{n+1}$ are universal Coxeter groups by Cantat and Oguiso \cite[Theorems~1.3 and~3.6]{CO15}; our Theorem~\ref{thm:K3} extends this for $n=2$ to the stabiliser of two exceptional curves on a nodal model, with prescribed actions. On the computability side we use the theory of ceers and computable reducibility \cite{BS83,GG01,ALMNSS14,IMNN14,AS18} and the calibration of word problems by Nies and Sorbi \cite{NS18}, which records Miller's construction \cite{Mil71} of finitely presented groups with universal word problem.

No result in this paper depends on any conjecture or on any provisional result.

\subsection{What is not proved}

The dimension of our examples is large (Theorem~\ref{thm:dimbound}). The construction gives nothing for K3 surfaces, for surfaces in general, or for threefolds; it does not give examples with trivial canonical bundle (our fibres are blowups); and it does not apply in positive characteristic (Section~\ref{ss:charp}). The second part of Question~9.15 of \cite{Ganz00860}, on smooth affine surfaces, is not addressed. The birational equivalence problem is trivial on our family, since all fibres are birational to one another; whether birational equivalence of smooth projective varieties is decidable remains open \cite[\S12.3]{Poo14}.

\subsection{Organisation and conventions}

Section~\ref{s:prelim} collects background from computability, combinatorial group theory and algebraic geometry. Sections~\ref{s:triquadric}--\ref{s:picard} prove Theorem~\ref{thm:K3}. Section~\ref{s:products} contains the construction of the blowups and the rigidity theorem. Section~\ref{s:relations} sets up the calculus of realisable relations, Sections~\ref{s:groups} and~\ref{s:universal} contain the group theory, and Section~\ref{s:main} proves Theorems~\ref{thm:A}, \ref{thm:fixed} and Corollary~\ref{cor:B}. Section~\ref{s:further} proves Theorems~\ref{thm:kodaira}, \ref{thm:degree} and~\ref{thm:dimbound} and discusses boundaries and open problems.

All fields have characteristic zero unless stated otherwise. A \emph{variety} over $k$ is a separated scheme of finite type over $k$; $\bar k$ is an algebraic closure. For a projective transformation we use the same letter for a matrix representing it; equalities of matrices are taken in $\PGL_2$ unless stated otherwise, and composition is written right to left. For a group $G$ and $S\subseteq G$, $\nc{S}$ is the normal closure. Words are reduced freely whenever this is harmless.
\section{Preliminaries}\label{s:prelim}

\subsection{Computably enumerable equivalence relations}\label{ss:ceers}

An equivalence relation $E$ on $\NN$ is a \emph{ceer} if $\{(i,j):i\mathrel Ej\}$ is computably enumerable. For equivalence relations $R,E$ on $\NN$ write $R\le E$ if there is a total computable function $f$ with $i\mathrel Rj\iff f(i)\mathrel Ef(j)$ for all $i,j$; this is \emph{computable reducibility} \cite{BS83,GG01}. A ceer $E$ is \emph{universal} if $R\le E$ for every ceer $R$ \cite{ALMNSS14,IMNN14}. The same notions apply to equivalence relations on any set with a fixed computable bijection to $\NN$, such as the set of words over a finite alphabet, $\PP^1(\QQ)$, or the set of finite presentations of varieties; the choice of bijection does not matter, since any two such bijections differ by a computable permutation.

Universal ceers exist; the following group-theoretic example, due to C.~F.~Miller~III \cite{Mil71}, is the one we use. It is recorded by Nies and Sorbi as \cite[Theorem~2.5(1)]{NS18}: \emph{from a ceer $E$ one can effectively construct a finitely presented group $G_E$ and a computable sequence of words $w_i$ in its generators such that $i\mathrel Ej$ if and only if $w_i=w_j$ in $G_E$.} Applying this to a universal ceer gives \cite[Corollary~2.6(1)]{NS18}:

\begin{theorem}[Miller]\label{thm:miller}
There are a finite presentation $G=\langle s_1,\dots,s_d\mid R_1,\dots,R_l\rangle$ and a computable sequence of words $h_0,h_1,\dots$ in $s_1^{\pm1},\dots,s_d^{\pm1}$ such that the relation $i\mathrel{E_G}j\iff h_i=h_j$ in $G$ is a universal ceer.
\end{theorem}

\begin{lemma}\label{lem:completeclass}
Let $E$ be a universal ceer on $\NN$. Then some equivalence class of $E$ is c.e.-complete under many-one reductions. If $E$ is the relation $E_G$ of Theorem~\ref{thm:miller}, then there is $i_0$ such that $\{i:h_i=h_{i_0}\text{ in }G\}$ is c.e.-complete, and the set of words $w$ in $s_1^{\pm1},\dots,s_d^{\pm1}$ with $w=1$ in $G$ is c.e.-complete.
\end{lemma}

\begin{proof}
Let $K\subseteq\NN$ be a c.e.-complete set not containing $0$ and let $R$ be the ceer whose only nontrivial class is $K\cup\{0\}$. If $f$ reduces $R$ to $E$, then $i\in K\iff f(i)\mathrel Ef(0)$ for $i\ne0$, so the class of $f(0)$ is c.e.-complete. For $E_G$ put $i_0=f(0)$; then $i\mapsto h_{f(i)}h_{i_0}^{-1}$ reduces $K\setminus\{0\}$ to the word problem, and the word problem is c.e.\ because $G$ is finitely presented.
\end{proof}

\begin{lemma}\label{lem:transfer}
Let $E$ be a universal ceer and $\sim$ a ceer on a set $\Omega$ with a computable bijection to $\NN$. If there is a computable map $f$ from $\NN$ to $\Omega$ with $i\mathrel Ej\iff f(i)\sim f(j)$, then $\sim$ is a universal ceer.
\end{lemma}

\begin{proof}
Computable reducibility is transitive.
\end{proof}

We shall need the following upper bounds for isomorphism problems. A \emph{presentation} of a projective variety over a field $k_0$ is a finite list of homogeneous polynomials with coefficients in $k_0$; for $k_0=\Qbar$ the coefficients are given by their minimal polynomials and isolating data, so that $\Qbar$ is a computable field.

\begin{lemma}\label{lem:ceupper}
Let $k_0\in\{\QQ,\Qbar\}$. The set of pairs of presentations of projective $k_0$-schemes $X,X'$ with $X\cong X'$ over $k_0$ is computably enumerable. If $X,X'$ are of finite type over $\Qbar$ and $K\supseteq\Qbar$ is an algebraically closed field, then $X_K\cong X'_K$ implies $X\cong X'$. In particular, for varieties defined over $\Qbar$, isomorphism over $\CC$ is computably enumerable.
\end{lemma}

\begin{proof}
The first assertion is \cite[Proposition~3.2]{Yas23}: one enumerates finite collections of homogeneous formulas on finite affine covers and checks by Gr\"obner bases that they define mutually inverse morphisms. For the second, an isomorphism $X_K\to X'_K$ and its inverse are defined over a finitely generated $\Qbar$-subalgebra $A\subseteq K$, giving an $A$-isomorphism $X_A\cong X'_A$; specialising at a closed point of $\Spec A$, whose residue field is $\Qbar$ by the Nullstellensatz, gives $X\cong X'$.
\end{proof}

\subsection{Free groups, HNN extensions and fibre products}\label{ss:groups}

We use \cite{LS77} as a general reference for combinatorial group theory. Let $\Gamma$ be a group and $H\le\Gamma$ of index two with transversal $\{1,a\}$. If $\Gamma$ is free on $a,b$ and $H$ is the kernel of the exponent sum of $a$ modulo two, then $H$ is free on $b$, $aba^{-1}$, $a^2$ by the Reidemeister--Schreier method.

\begin{lemma}[Mihailova fibre products]\label{lem:mihailova}
Let $\Phi$ be free on $s_1,\dots,s_d$ and let $\pi\colon\Phi\to G=\Phi/\nc{R_1,\dots,R_l}$. Then
\[
\Phi\times_G\Phi=\{(u,v)\in\Phi\times\Phi:\pi(u)=\pi(v)\}
\]
is generated by the diagonal elements $(s_i,s_i)$ and the elements $(R_j,1)$. In particular $(u,1)$ lies in the subgroup generated by these elements if and only if $u=1$ in $G$.
\end{lemma}

\begin{proof}
Let $J$ be the subgroup generated by the listed elements; clearly $J\subseteq\Phi\times_G\Phi$. Since $J$ contains the diagonal $\Delta$, it contains all $(gR_jg^{-1},1)=(g,g)(R_j,1)(g,g)^{-1}$, hence $\nc{R_1,\dots,R_l}\times1$. If $\pi(u)=\pi(v)$ then $(u,v)=(uv^{-1},1)(v,v)\in J$.
\end{proof}

This is the subgroup used by Mihailova \cite{Mih58}; see also \cite{Mil92}. Next we recall HNN extensions \cite{HNN49}, \cite[Chapter~IV]{LS77}. Let $D_0$ be a group, $J\le D_0$ a subgroup and $\theta\colon J\to J'$ an isomorphism onto a subgroup. The HNN extension is $D_0*_\theta=\langle D_0,\tau\mid\tau^{-1}m\tau=\theta(m)\ (m\in J)\rangle$; if $J$ is generated by a set $S$, it suffices to impose the relations for $m\in S$. A word $g_0\tau^{\eps_1}g_1\cdots\tau^{\eps_n}g_n$ with $g_i\in D_0$ is \emph{reduced} if it contains no subword $\tau^{-1}g_i\tau$ with $g_i\in J$ or $\tau g_i\tau^{-1}$ with $g_i\in J'$.

\begin{theorem}[Britton's lemma {\cite{Bri63}, \cite[Chapter~IV, \S2]{LS77}}]\label{thm:britton}
In an HNN extension, a reduced word with $n\ge1$ is not equal to $1$. In particular $D_0$ embeds in $D_0*_\theta$.
\end{theorem}

\begin{corollary}\label{cor:centraliser}
Let $J\le D_0$ and let $H=\langle D_0,\tau\mid\tau^{-1}m\tau=m\ (m\in J)\rangle$. For $g\in D_0$ we have $g\tau=\tau g$ in $H$ if and only if $g\in J$.
\end{corollary}

\begin{proof}
If $g\notin J$ the word $\tau^{-1}g\tau g^{-1}$ is reduced with $n=2$.
\end{proof}

\begin{lemma}\label{lem:hnnquotient}
Let $P$ be free on $X,Y$ and $F=\langle P,z\mid z^{-1}Xz=Y\rangle$, which is free on $X$ and $z$. Let $R\subseteq P$ be a set of words such that the homomorphism $\chi\colon P\to\ZZ$ with $\chi(X)=1$, $\chi(Y)=-1$ kills $R$. Then the natural map $P/\nc{R}_P\to F/\nc{R}_F$ is injective.
\end{lemma}

\begin{proof}
Write $\bar P=P/\nc R_P$. Since $\chi$ factors through $\bar P$ and $\chi(X^n)=n$, $\chi(Y^n)=-n$, the images of $X$ and $Y$ in $\bar P$ have infinite order, and $X^n\mapsto Y^n$ defines an isomorphism $\theta$ between the infinite cyclic subgroups they generate. The HNN extension $\bar P*_\theta=\langle\bar P,z\mid z^{-1}Xz=Y\rangle$ has the presentation $\langle X,Y,z\mid R,\ z^{-1}Xz=Y\rangle=F/\nc R_F$. By Theorem~\ref{thm:britton}, $\bar P$ embeds.
\end{proof}

\subsection{Small cancellation and the congruence extension property}\label{ss:smallcanc}

Let $w_1,\dots,w_n$ be cyclically reduced words in an alphabet $y_1,\dots,y_k$. Following \cite[Definition~2.1]{KKW22}, the tuple satisfies $C(\lambda)$ if whenever a reduced word $u$ or its inverse occurs as a cyclic subword of both $w_i$ and $w_j$ ($i\ne j$), or more than once in a single $w_i$, then $\abs u<\lambda\abs{w_i}$. This is the usual $C'(\lambda)$ condition together with the requirement that no $w_i$ is a proper power.

\begin{theorem}[{Congruence extension property, \cite[Lemma~4.2]{KKW22}}]\label{thm:cep}
Let $r_1,\dots,r_m$ be words in an alphabet $x_1,\dots,x_n$ and let $w_1,\dots,w_n$ be words in $y_1,\dots,y_k$ satisfying $C(1/12)$. Then $x_i\mapsto w_i$ induces an injective homomorphism
\[
\langle x_1,\dots,x_n\mid r_1,\dots,r_m\rangle\longrightarrow\langle y_1,\dots,y_k\mid f(r_1),\dots,f(r_m)\rangle,
\]
where $f(r)$ denotes the substituted word.
\end{theorem}

As explained in \cite[\S4]{KKW22}, this follows from the theory of Ol'shanskii \cite{Ols95} on hyperbolic groups; it says that the subgroup generated by the $w_i$ is free on them and has the congruence extension property. A self-contained proof of the congruence extension property for small cancellation subgroups of free groups is given by Sapir \cite[Theorem~3.5]{Sap11}.

\subsection{Subgroups of free groups}\label{ss:stallings}

\begin{theorem}[{\cite{Sta83}, \cite[Proposition~7.2]{KM02}}]\label{thm:gwp}
Membership in a finitely generated subgroup of a finitely generated free group is decidable, uniformly in a finite generating set of the subgroup.
\end{theorem}

\begin{theorem}[{\cite[Proposition~8.9]{KM02}}]\label{thm:fgnormal}
A nontrivial finitely generated normal subgroup of a free group has finite index.
\end{theorem}

Proposition~8.9 of \cite{KM02} states that a nontrivial finitely generated subgroup has finite index in its commensurator; for a normal subgroup the commensurator is the whole group. The classical form of Theorem~\ref{thm:fgnormal} is due to Karrass and Solitar and to Greenberg.

\begin{theorem}[Sanov \cite{San47}]\label{thm:sanov}
The matrices $a=\begin{pmatrix}1&2\\0&1\end{pmatrix}$ and $b=\begin{pmatrix}1&0\\-2&1\end{pmatrix}$ generate a free group of rank two, and they act faithfully on $\PP^1$, so that this group embeds in $\PGL_2(\QQ)$.
\end{theorem}

We recall the ping-pong argument, which we use again below: on $\PP^1(\RR)$, every nonzero power of $a$ maps $\{\abs t<1\}$ into $\{\abs t>1\}$, every nonzero power of $b$ maps $\{\abs t>1\}$ into $\{\abs t<1\}$, and the ping-pong lemma (Klein's criterion, see \cite{LS77}) shows that no nonempty reduced word acts trivially; in particular $-1$ is not in the group generated by $a,b$ in $\SL_2(\ZZ)$, and the group maps isomorphically to its image in $\PGL_2(\QQ)$. Both matrices are congruent to the identity modulo $2$.

\subsection{Blowups}\label{ss:blowups}

Let $M$ be a smooth variety and $W\subset M$ a smooth closed subvariety of codimension $c\ge2$. The blowup $\beta\colon\Bl_WM\to M$ is smooth, the exceptional divisor is the projective bundle $\PP(N_{W/M})$ of lines in the normal bundle, and $\beta$ is an isomorphism over $M\setminus W$ \cite[Theorem~II.8.24]{Har77}. If $M\to B$ is smooth and $W\to B$ is smooth, the relative blowup is smooth over $B$ and commutes with base change along $B$; this follows from the local description of blowups along smooth centres in relative coordinates. The universal property \cite[Proposition~II.7.14]{Har77} gives:

\begin{lemma}\label{lem:liftiso}
Let $\phi\colon M\to M'$ be an isomorphism of varieties with $\phi(W)=W'$ for closed subschemes $W\subset M$, $W'\subset M'$. Then $\phi$ lifts uniquely to an isomorphism $\Bl_WM\to\Bl_{W'}M'$ commuting with the blowdowns.
\end{lemma}

For a proper morphism $\beta\colon X\to M$ of varieties let $\Exc(\beta)$ be the set of points $x\in X$ at which the fibre $\beta^{-1}(\beta(x))$ has positive dimension.

\begin{lemma}\label{lem:exc}
Let $\beta\colon X\to M$ be a composite $X=X_2\xrightarrow{\beta_2}X_1\xrightarrow{\beta_1}X_0=M$ in which $\beta_1$ is the blowup of a smooth variety along a disjoint union $W$ of smooth centres of codimension $\ge2$, and $\beta_2$ is the blowup along a smooth subvariety of codimension $\ge2$ contained in the exceptional divisor of $\beta_1$ (possibly empty). Then $\beta(\Exc(\beta))=W$.
\end{lemma}

\begin{proof}
Over $M\setminus W$ both maps are isomorphisms. Over a point $w\in W$ the fibre of $\beta_1$ is a projective space of positive dimension, and $\beta_2$ is surjective.
\end{proof}

\begin{lemma}\label{lem:separated}
Let $X$ be a reduced variety, $M$ a separated variety and $f,g\colon X\to M$ morphisms agreeing on a dense open subset. Then $f=g$.
\end{lemma}

\begin{proof}
The locus where $f$ and $g$ agree is closed because $M$ is separated, and it contains a dense open subset of the reduced scheme $X$.
\end{proof}

\begin{lemma}\label{lem:excmatch}
Let $\beta\colon X\to M$ and $\beta'\colon X'\to M'$ be proper birational morphisms and let $\Phi\colon X\to X'$ and $a\colon M\to M'$ be isomorphisms with $\beta'\Phi=a\beta$. Then $\Phi(\Exc(\beta))=\Exc(\beta')$ and $a(\beta(\Exc\beta))=\beta'(\Exc\beta')$.
\end{lemma}

\begin{proof}
The fibre of $a\beta$ through $x$ is the fibre of $\beta$ through $x$, and the fibre of $\beta'\Phi$ through $x$ is $\Phi^{-1}$ of the fibre of $\beta'$ through $\Phi(x)$.
\end{proof}

\subsection{K3 surfaces}\label{ss:k3}

A K3 surface over a field $k$ is a smooth projective geometrically integral surface with $\omega_S\cong\cO_S$ and $H^1(S,\cO_S)=0$. We use \cite{Huy16}. Over a field of characteristic zero, $H^0(S,T_S)=0$ \cite[Theorem~9.5.1]{Huy16}, $H^0(S,\Omega^1_S)=0$, and $H^0(S,\Omega^2_S)$ is one-dimensional, spanned by a nowhere vanishing form $\omega_S$. The Picard group equals the N\'eron--Severi group, is torsion free, and with the intersection form it is an even lattice of signature $(1,\rho-1)$. Automorphisms act on $H^0(S,\Omega^2_S)$ by a character; an automorphism is \emph{symplectic} if this character is trivial. The group of Hodge isometries of the transcendental lattice of a complex K3 surface is finite cyclic \cite[Corollary~3.3.4]{Huy16}, and the automorphism group of a K3 surface is finitely generated \cite{Ste85}, \cite[Corollary~15.2.4]{Huy16}.

\begin{lemma}\label{lem:k3bir}
Every birational map between K3 surfaces over an algebraically closed field is an isomorphism.
\end{lemma}

\begin{proof}
Let $\phi\colon S\dashrightarrow S'$ be birational and suppose that $\phi$ is not a morphism. By elimination of indeterminacy and factorisation of birational morphisms of smooth surfaces \cite[\S V.5]{Har77} there are a sequence of point blowups $\sigma\colon\tilde S\to S$, chosen with the least number of blowups, and a morphism $g\colon\tilde S\to S'$ with $g=\phi\sigma$. Let $E$ be the exceptional curve of the last blowup, a $(-1)$-curve. By minimality $g$ does not contract $E$. Since $g$ is a birational morphism of smooth surfaces it is a composite of point blowups, and $K_{\tilde S}=g^*K_{S'}+F=F$ with $F$ an effective divisor supported on curves contracted by $g$. Then $K_{\tilde S}\cdot E=F\cdot E\ge0$, contradicting $K_{\tilde S}\cdot E=-1$. Applying the same argument to $\phi^{-1}$ shows that $\phi$ is an isomorphism.
\end{proof}

\begin{lemma}\label{lem:autdisc}
Let $X$ be a smooth projective variety over a field $k_0\subseteq\Qbar$ with $H^0(X_{\bar k_0},T_X)=0$. Then every automorphism of $X_\CC$ is defined over $\Qbar$, and every morphism from a connected reduced $k$-variety $B$ to the automorphism scheme of $X$ is constant.
\end{lemma}

\begin{proof}
The automorphism functor is represented by a group scheme $\Aut_X$, locally of finite type over $k_0$, an open subscheme of the Hilbert scheme of $X\times X$. Its tangent space at the identity is $H^0(X,T_X)=0$, so $\Aut_X$ is unramified at the identity, hence everywhere by translation; in characteristic zero group schemes are reduced, so $\Aut_X$ is \'etale over $k_0$. Every $\CC$-point of an \'etale $k_0$-scheme is a $\Qbar$-point, and a morphism from a connected reduced scheme to an \'etale scheme is constant on the underlying space.
\end{proof}
\section{Nodal triquadric K3 surfaces with prescribed tangent cones}\label{s:triquadric}

\subsection{The family}

Let $(x,y,z)$ be affine coordinates on $(\PP^1)^3$, with each coordinate allowed the value $\infty$. A hypersurface of multidegree $(2,2,2)$ is given by a polynomial of degree at most two in each variable, homogenised separately in each variable. Let $q_0$ and $q_\infty$ be nondegenerate ternary quadratic forms over $\QQ$ whose three pure-square coefficients are nonzero:
\begin{equation}\label{eq:puresquares}
q_0(e_i)\ne0,\qquad q_\infty(e_i)\ne0\qquad(i=1,2,3),
\end{equation}
where $e_1,e_2,e_3$ is the standard basis. Let $V$ be the seven-dimensional $\QQ$-vector space of cubic forms $R(x,y,z)$ all of whose monomials have each exponent at most two; a basis is
\begin{equation}\label{eq:monomials}
x^2y,\ x^2z,\ y^2x,\ y^2z,\ z^2x,\ z^2y,\ xyz .
\end{equation}
For $R\in V$ consider
\begin{equation}\label{eq:triquadric}
\Phi_R(x,y,z)=q_0(x,y,z)+R(x,y,z)+x^2y^2z^2\,q_\infty\!\left(\tfrac1x,\tfrac1y,\tfrac1z\right).
\end{equation}
The three summands have total degrees $2$, $3$ and $4$, and every monomial has each exponent at most two; so $\Phi_R$ defines a hypersurface $X_R\subset(\PP^1)^3$ of multidegree $(2,2,2)$. Write $\mathbf0=(0,0,0)$ and $\boldsymbol\infty=(\infty,\infty,\infty)$. The substitution $(x,y,z)\mapsto(1/x,1/y,1/z)$, followed by multiplication by $x^2y^2z^2$, exchanges the roles of $q_0$ and $q_\infty$ and maps $V$ to itself; so every statement about $\mathbf0$ has a counterpart at $\boldsymbol\infty$.

A \emph{bad edge} is one of the six coordinate lines on which at least two coordinates are $0$, or at least two coordinates are $\infty$; for instance $\{y=z=0\}$, the whole line including the point with $x=\infty$. Let $U\subset(\PP^1)^3$ be the complement of the bad edges. Since the bad edges have codimension two, $\Pic U=\Pic(\PP^1)^3=\ZZ^3$.

\begin{lemma}\label{lem:edges}
For every $R\in V$, the intersection of $X_R$ with the union of the bad edges is $\{\mathbf0,\boldsymbol\infty\}$. The points $\mathbf0,\boldsymbol\infty$ are ordinary double points of $X_R$ with tangent cones $\{q_0=0\}$ and $\{q_\infty=0\}$.
\end{lemma}

\begin{proof}
On the edge $\{y=z=0\}$ every monomial of $R$ vanishes, because a monomial with each exponent at most two and total degree three involves at least two variables; every monomial of the third summand contains $y$ or $z$; so $\Phi_R$ restricts to $q_0(e_1)x^2$. As a section of $\cO(2)$ on the edge this vanishes only at $x=0$, doubly. The other edges through $\mathbf0$ are similar, and the edges through $\boldsymbol\infty$ follow by the symmetry. Near $\mathbf0$ the lowest homogeneous part of $\Phi_R$ is the nondegenerate form $q_0$.
\end{proof}

\subsection{Jets and singular points away from the vertices}

Every point $p\in U$ has a coordinate in $\mathbb G_m$, that is finite and nonzero: otherwise its three coordinates lie in $\{0,\infty\}$ and two of them agree. Suppose for definiteness that $z(p)=t\in\mathbb G_m$ and write $x=ta$, $y=tb$ with $a,b\in\PP^1$. When $a,b$ are finite,
\begin{equation}\label{eq:chart}
\Phi_R(ta,tb,t)=t^2\bigl(F(a,b)+t\,R_*(a,b)+t^2G(a,b)\bigr),
\end{equation}
where $F(a,b)=q_0(a,b,1)$, $R_*(a,b)=R(a,b,1)$ and $G(a,b)=a^2b^2q_\infty(1/a,1/b,1)$. When $a=\infty$ (or $b=\infty$) we multiply all three coefficients by the same factor $a'^2$ with $a'=1/a$ (or $b'^2$), and keep the notation $F,R_*,G$ for the resulting polynomials in the chart. Since $t$ is a unit near $p$, the local equation of $X_R$ near $p$ is
\begin{equation}\label{eq:localeq}
\Psi_R(a,b,t)=F+tR_*+t^2G .
\end{equation}
The point $p\in U$ corresponds to $(a,b)\notin\{(0,0),(\infty,\infty)\}$: otherwise two coordinates of $p$ would be $0$ or $\infty$.

\begin{lemma}[jets]\label{lem:jets}
For every $(a,b)\in(\PP^1)^2\setminus\{(0,0),(\infty,\infty)\}$, the linear map $V\to\QQ^3$ (over $\bar\QQ$ at non-rational points), $R\mapsto(R_*,\partial R_*,\bar\partial R_*)$, taking the value and the two first derivatives in the chart coordinates of $(a,b)$, is surjective. At points of the torus $a,b\in\mathbb G_m$ the second jets are also arbitrary: $R\mapsto j^2_{(a,b)}R_*$ is surjective onto the six-dimensional space of $2$-jets.
\end{lemma}

\begin{proof}
With $z=1$ the basis \eqref{eq:monomials} becomes $a^2b,\ a^2,\ ab^2,\ b^2,\ a,\ b,\ ab$. If $a,b$ are finite and $b\ne0$, the monomials $b,b^2,ab$ have values and $(\partial_a,\partial_b)$-derivatives $(b;0,1)$, $(b^2;0,2b)$, $(ab;b,a)$, and the determinant of this $3\times3$ matrix is $-b^3\ne0$. If $b=0$ then $a\ne0$, and $a,a^2,ab$ work symmetrically. If $a=\infty$ and $b$ is finite, multiplication by $a'^2$ turns the monomials into $b,\ 1,\ a'b^2,\ a'^2b^2,\ a',\ a'^2b,\ a'b$; at $a'=0$ the monomials $1,b,a'$ have values and $(\partial_{a'},\partial_b)$-derivatives $(1;0,0)$, $(b;0,1)$, $(0;1,0)$, with determinant $-1$. The case $b=\infty$, $a$ finite is symmetric, and $(\infty,\infty)$ is excluded. On the torus, divide by $ab$: the seven functions become $1,\ a,\ a^{-1},\ b,\ b^{-1},\ a/b,\ b/a$. In logarithmic coordinates $a=a_0e^{\alpha}$, $b=b_0e^{\beta}$ the functions $1,a^{\pm1},b^{\pm1}$ have $2$-jets spanning $1,\alpha,\beta,\alpha^2,\beta^2$ (since $e^{\alpha}+e^{-\alpha}$ and $e^{\alpha}-e^{-\alpha}$ have jets $2+\alpha^2$ and $2\alpha$), and $a/b+b/a$ supplies the mixed term $\alpha\beta$ modulo these. Multiplying by the unit $ab$ does not change surjectivity.
\end{proof}

Let
\[
\cI=\{(p,R)\in U\times V:\ p\text{ is a singular point of }X_R\}
\]
and let $\Sigma\subset U$ be the image of $\cI$ under the first projection. We shall see that in each chart $\Sigma$ is the zero locus
\begin{equation}\label{eq:Sigma}
F(a,b)=t^2G(a,b),
\end{equation}
so that $\Sigma$ is closed in $U$; it is a surface, since $F-t^2G$ is a nonzero function in every chart (its value at $t=0$ is $F\not\equiv0$).

\begin{proposition}\label{prop:incidence}
In each chart, $\Sigma$ is given by \eqref{eq:Sigma}, and over each $p\in\Sigma$ the fibre of $\cI\to U$ is an affine subspace of $V$ of codimension three. In particular every irreducible component of $\cI$ has dimension six, the projection $\cI\to V$ is not dominant, and for $R$ outside a proper Zariski closed subset of $V$ the only singular points of $X_R$ are the ordinary double points $\mathbf0,\boldsymbol\infty$.
\end{proposition}

\begin{proof}
In the chart, $p=(a,b,t)$ is singular on $X_R$ if and only if $\Psi_R$, $\partial_t\Psi_R$, $\partial_a\Psi_R$ and $\partial_b\Psi_R$ vanish at $p$. The second condition reads $R_*(a,b)=-2tG(a,b)$; substituting into the first gives $F-t^2G=0$, a condition on $p$ alone; and the last two prescribe $\partial R_*$ and $\bar\partial R_*$ at $(a,b)$, namely $\partial R_*=-(\partial F+t^2\partial G)/t$ and similarly for $\bar\partial$. By Lemma~\ref{lem:jets} these three affine conditions on $R$ are independent. Since $\Sigma$ is a surface, $\dim\cI=2+4=6<7=\dim V$. Points of $X_R$ outside $U$ are only $\mathbf0,\boldsymbol\infty$ by Lemma~\ref{lem:edges}.
\end{proof}

Let $V^{\mathrm{sm}}\subset V$ be the open complement of the closure of the image of $\cI$. For $R\in V^{\mathrm{sm}}$ the surface $X_R$ is normal (a hypersurface with two isolated singularities) and connected: from $0\to\cO(-2,-2,-2)\to\cO\to\cO_{X_R}\to0$ and the K\"unneth formula, $H^0(\cO_{X_R})=\QQ$, $H^1(\cO_{X_R})=0$ and $H^2(\cO_{X_R})\cong H^3((\PP^1)^3,\cO(-2,-2,-2))$ is one-dimensional. Being normal and connected, $X_R$ is integral, and the same holds after any field extension. By adjunction $\omega_{X_R}\cong\cO_{X_R}((-2,-2,-2)+(2,2,2))=\cO_{X_R}$.

\begin{proposition}\label{prop:K3}
For $R\in V^{\mathrm{sm}}(\QQ)$ let $\sigma\colon S_R\to X_R$ be the blowup of the two nodes. Then $S_R$ is a K3 surface over $\QQ$, and the exceptional curves are the smooth conics
\[
C=\{q_0=0\}\subset\PP(T_{\mathbf0}(\PP^1)^3),\qquad D=\{q_\infty=0\}\subset\PP(T_{\boldsymbol\infty}(\PP^1)^3),
\]
both isomorphic to $\PP^1$ over $\QQ$ as soon as $q_0$, $q_\infty$ are isotropic over $\QQ$. They are disjoint $(-2)$-curves.
\end{proposition}

\begin{proof}
Blowing up an ordinary double point of a surface gives a smooth surface whose exceptional curve is the projectivised tangent cone, a smooth conic; the resolution is crepant and the singularity is rational, so $\omega_{S_R}\cong\cO$ and $H^1(\cO_{S_R})=H^1(\cO_{X_R})=0$. A smooth rational curve on a K3 surface has square $-2$ by adjunction.
\end{proof}

\subsection{Deck involutions}

For $i\in\{1,2,3\}$ let $\pi_i\colon X_R\to(\PP^1)^2$ forget the $i$-th coordinate. Write $\Phi_R=A_1x^2+B_1x+C_1$ with $A_1,B_1,C_1$ polynomials in $(y,z)$ of degree at most two in each variable. The coefficient $A_1$ is not identically zero, since its constant term is $q_0(e_1)\ne0$; and $\Phi_R$ is irreducible over $\bar\QQ(y,z)$ because $X_R$ is integral and not a union of two sections. Hence $\pi_1$ is dominant of degree two, and the nontrivial automorphism of the quadratic extension of function fields is a birational involution of $X_R$, given on the open set $A_1\ne0$ by
\begin{equation}\label{eq:deck}
\tau_1(x,y,z)=\Bigl(-x-\frac{B_1(y,z)}{A_1(y,z)},\,y,\,z\Bigr).
\end{equation}
Define $\tau_2,\tau_3$ similarly. By Lemma~\ref{lem:k3bir} each $\tau_i$ extends to an automorphism of $S_R$, again denoted $\tau_i$. These are the \emph{deck involutions}; they are defined over $\QQ$.

\begin{proposition}\label{prop:deckcone}
Each $\tau_i$ preserves $C$ and $D$. Its action on $C$ is the restriction of the reflection
\[
s_i^{(0)}(v)=v-2\,\frac{b_0(v,e_i)}{q_0(e_i)}\,e_i
\]
of $T_{\mathbf0}(\PP^1)^3$, where $b_0$ is the symmetric bilinear form with $b_0(v,v)=q_0(v)$; similarly on $D$ with $q_\infty$.
\end{proposition}

\begin{proof}
Take $i=1$. Near $\mathbf0$, $A_1(0,0)=q_0(e_1)\ne0$, so \eqref{eq:deck} is a regular map near $\mathbf0$. The polynomial $B_1$ vanishes at $(0,0)$ and its linear part is $2b_0(e_1,e_2)y+2b_0(e_1,e_3)z$, because the only monomials of $\Phi_R$ of degree one in $x$ and total degree two come from $q_0$. Hence $\tau_1(\mathbf0)=\mathbf0$ and its differential at $\mathbf0$ is
\[
(x,y,z)\longmapsto\Bigl(-x-\frac{2b_0(e_1,e_2)y+2b_0(e_1,e_3)z}{q_0(e_1)},\,y,\,z\Bigr)=s_1^{(0)}(x,y,z),
\]
as one checks by expanding $b_0(v,e_1)=q_0(e_1)x+b_0(e_1,e_2)y+b_0(e_1,e_3)z$. An automorphism of a germ fixing an ordinary double point lifts to the blowup and acts on the exceptional conic through its projectivised differential. The statement at $\boldsymbol\infty$ follows by symmetry.
\end{proof}

\begin{lemma}\label{lem:antisymplectic}
Each deck involution acts on $H^0(S_R,\Omega^2)$ by $-1$.
\end{lemma}

\begin{proof}
On the smooth locus of the affine part of $X_R$ where $\partial_x\Phi_R\ne0$, the form $\omega=dy\wedge dz/\partial_x\Phi_R$ is the residue of $dx\wedge dy\wedge dz/\Phi_R$; by adjunction it extends to a nowhere vanishing form on the smooth locus of $X_R$, and its pullback to $S_R$ generates $\omega_{S_R}$ because the resolution is crepant. Over a general point $(y,z)$ write $\Phi_R=A_1(x-r_1)(x-r_2)$. Then $\partial_x\Phi_R$ equals $A_1(r_1-r_2)$ at $r_1$ and $A_1(r_2-r_1)$ at $r_2$, while $y,z$ are unchanged by $\tau_1$. Hence $\tau_1^*\omega=-\omega$.
\end{proof}

\subsection{Conics, involutions and prescribed actions}

Let $\mathfrak{sl}_2$ be the space of traceless $2\times2$ matrices, with the quadratic form $\det$ and the conjugation action of $\PGL_2$. Its isotropic cone is the set of nilpotent matrices.

\begin{lemma}\label{lem:sl2model}
\begin{enumerate}
\item The map $\nu\colon\PP^1\to\PP(\mathfrak{sl}_2)$, $[v]\mapsto[v\,(Jv)^{\mathsf T}]$ with $J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}$, is a $\PGL_2$-equivariant isomorphism over $\QQ$ onto the conic $\{\det=0\}$; the image of $[v]$ is the nilpotent matrix with kernel $[v]$.
\item Let $M\in\mathfrak{sl}_2(\QQ)$ be invertible. Then $M$ represents an involution of $\PP^1$, and conjugation by $M$ acts on $\PP(\mathfrak{sl}_2)$ as the reflection in $M$ with respect to $\det$:
\[
MYM^{-1}=\lambda\Bigl(Y-2\frac{\langle Y,M\rangle}{\langle M,M\rangle}M\Bigr),\qquad\langle Y,M\rangle=\tfrac12\tr(YM),\ \lambda=-1 .
\]
Every involution in $\PGL_2(\QQ)$ arises in this way from a unique point $[M]$ off the conic.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $(Jv)^{\mathsf T}v=0$, so $N=v(Jv)^{\mathsf T}$ satisfies $N^2=0$ and $\ker N=[v]$; for $g\in\GL_2$, $gNg^{-1}$ is nilpotent with kernel $g[v]$. (2) For traceless $X$ we have $X^2=-\det(X)\,I$; polarising, $MY+YM=\tr(MY)\,I$ for traceless $M,Y$. Hence $MYM=\tr(MY)M-YM^2$ and $M^2=\mu I$ with $\mu=\tfrac12\tr(M^2)$, so $MYM^{-1}=\frac{\tr(MY)}{\mu}M-Y$, which is the displayed formula. Since $M^2$ is scalar, $M$ is an involution in $\PGL_2$. Conversely an involution lifts to a matrix whose square is scalar and which is not scalar, hence is traceless by the Cayley--Hamilton theorem; the lift is unique up to scalars.
\end{proof}

\begin{proposition}[prescribing the conic actions]\label{prop:prescribe}
Let $M_1,M_2,M_3\in\mathfrak{sl}_2(\QQ)$ be linearly independent and invertible, and $M'_1,M'_2,M'_3$ likewise. Define
\[
q_0(x,y,z)=\det(xM_1+yM_2+zM_3),\qquad q_\infty(x,y,z)=\det(xM'_1+yM'_2+zM'_3).
\]
Then $q_0,q_\infty$ are nondegenerate and satisfy \eqref{eq:puresquares}, and for every $R\in V^{\mathrm{sm}}(\QQ)$ the curves $C,D\subset S_R$ are identified with $\PP^1$ over $\QQ$, via $\nu$ and the linear isomorphisms $(x,y,z)\mapsto xM_1+yM_2+zM_3$ and $(x,y,z)\mapsto xM'_1+yM'_2+zM'_3$, in such a way that
\[
\tau_i|_C=M_i,\qquad\tau_i|_D=M'_i\qquad(i=1,2,3)
\]
as elements of $\PGL_2(\QQ)$.
\end{proposition}

\begin{proof}
The form $\det$ on $\mathfrak{sl}_2$ is nondegenerate, so $q_0$ is; $q_0(e_i)=\det M_i\ne0$. The linear isomorphism carries $\{q_0=0\}$ to the conic of nilpotent matrices, which $\nu$ identifies with $\PP^1$. By Proposition~\ref{prop:deckcone} the action of $\tau_i$ on $C$ is the reflection in $e_i$ with respect to $q_0$, which becomes the reflection in $M_i$ with respect to $\det$, that is conjugation by $M_i$ by Lemma~\ref{lem:sl2model}(2); by equivariance of $\nu$ this is the action of $M_i$ on $\PP^1$.
\end{proof}

\begin{theorem}\label{thm:prescribeAB}
Let $A,B\in\PGL_2(\QQ)$ have no common fixed point on $\PP^1(\Qbar)$, choose lifts in $\GL_2(\QQ)$ and put $R_{AB}=AB-BA$. Then $R_{AB}$, $AR_{AB}$, $BR_{AB}$ are linearly independent invertible traceless matrices, and
\[
(AR_{AB})\,R_{AB}=A,\qquad(BR_{AB})\,R_{AB}=B\qquad\text{in }\PGL_2 .
\]
\end{theorem}

\begin{proof}
All three matrices are traceless: $\tr(AB-BA)=0$, $\tr(A(AB-BA))=\tr(A^2B)-\tr(ABA)=0$ and similarly for $B$. If $R_{AB}$ were singular, then over $\Qbar$: if $A$ has two distinct eigenvectors, write $B$ in that eigenbasis; the off-diagonal entries of $B$ are nonzero since $A,B$ have no common fixed point, and $AB-BA$ has zero diagonal and off-diagonal entries $(\alpha_1-\alpha_2)b_{12}$ and $(\alpha_2-\alpha_1)b_{21}$, both nonzero. If $A$ is a nonscalar Jordan block $\begin{pmatrix}\alpha&1\\0&\alpha\end{pmatrix}$, then $b_{21}\ne0$ and $AB-BA=\begin{pmatrix}b_{21}&b_{22}-b_{11}\\0&-b_{21}\end{pmatrix}$ is invertible. ($A$ is not scalar, as it would fix every point.) So $R_{AB}$, and with it $AR_{AB}$ and $BR_{AB}$, are invertible. Linear independence of the three matrices is equivalent, after right multiplication by $R_{AB}^{-1}$, to that of $I,A,B$; a relation $B=\lambda I+\mu A$ would make $A,B$ commute, and two commuting nonscalar matrices share an eigenvector, that is a fixed point. Finally $R_{AB}^2$ is scalar because $R_{AB}$ is traceless, so $(AR_{AB})R_{AB}=AR_{AB}^2=A$ in $\PGL_2$.
\end{proof}

\begin{corollary}\label{cor:vertexdata}
Let $A_1,B_1,A_2,B_2$ be as in Theorem~\ref{thm:K3}. Put $M_1=R_{A_1B_1}$, $M_2=A_1R_{A_1B_1}$, $M_3=B_1R_{A_1B_1}$ and $M'_1=R_{A_2B_2}$, $M'_2=A_2R_{A_2B_2}$, $M'_3=B_2R_{A_2B_2}$, and define $q_0,q_\infty$ by Proposition~\ref{prop:prescribe}. Then for every $R\in V^{\mathrm{sm}}(\QQ)$,
\[
(\tau_2\tau_1)|_{C\times D}=(A_1,A_2),\qquad(\tau_3\tau_1)|_{C\times D}=(B_1,B_2).
\]
\end{corollary}

\begin{proof}
Combine Proposition~\ref{prop:prescribe} and Theorem~\ref{thm:prescribeAB}; on $C$, $\tau_2\tau_1$ acts as $M_2M_1=A_1R^2_{A_1B_1}=A_1$.
\end{proof}

\begin{remark}
The free choice of $A_j,B_j$ is the reason for fixing the tangent cones in advance. In \cite{Ganz01546} the analogous construction prescribes the action of two automorphisms on a single exceptional conic; here both conics and all three involutions are prescribed at once, and the price is the Picard number computation of Section~\ref{s:picard}, which must be carried out with $q_0,q_\infty$ fixed.
\end{remark}
\section{The stabiliser of the two exceptional conics}\label{s:stabilizer}

Throughout this section $q_0,q_\infty$ satisfy \eqref{eq:puresquares}, $R\in V^{\mathrm{sm}}(\QQ)$, and $S=S_R$ with its exceptional conics $C,D$. We work over an algebraically closed field $k\supseteq\QQ$ and write $\Stab(C,D)$ for the group of automorphisms of $S_k$ preserving $C$ and $D$ individually.

\begin{definition}\label{def:star}
An \emph{ambient symmetry} of $X_R$ is an automorphism $\sigma$ of $(\PP^1_k)^3$ with $\sigma(X_R)=X_R$, $\sigma(\mathbf0)=\mathbf0$ and $\sigma(\boldsymbol\infty)=\boldsymbol\infty$. We say that $R$ satisfies $(\star)$ if $\rho(S_{\Qbar})=5$ and the identity is the only ambient symmetry of $X_R$ over $\Qbar$.
\end{definition}

\subsection{Five divisor classes}

Let $H_i=\sigma^*\mathrm{pr}_i^*\cO_{\PP^1}(1)$ for $i=1,2,3$, where $\sigma\colon S\to X_R$ is the resolution, and $H=H_1+H_2+H_3$, the pullback of an ample class; $H$ is nef and big. Let $\Lambda=\ZZ H_1\oplus\ZZ H_2\oplus\ZZ H_3$.

\begin{lemma}\label{lem:gram}
$H_i^2=0$, $H_i\cdot H_j=2$ for $i\ne j$, $H_i\cdot C=H_i\cdot D=0$, $C^2=D^2=-2$ and $C\cdot D=0$. The five classes are linearly independent in $\NS(S_k)$, so $\rho(S_k)\ge5$; the Gram determinant of $H_1,H_2,H_3$ is $16$, and $H\cdot v\in4\ZZ$ for all $v\in\Lambda$.
\end{lemma}

\begin{proof}
On $(\PP^1)^3$ the classes $h_i=\mathrm{pr}_i^*\cO(1)$ satisfy $h_i^2=0$ and $h_1h_2h_3=1$, and $[X_R]=2(h_1+h_2+h_3)$; so $H_iH_j=h_ih_j\cdot2(h_1+h_2+h_3)=2$ for $i\ne j$ and $H_i^2=0$. The $H_i$ are pulled back from $X_R$ and $C,D$ are contracted, so $H_i\cdot C=0$; $C,D$ are disjoint $(-2)$-curves. The Gram matrix of $H_1,H_2,H_3,C,D$ is block diagonal with blocks $\begin{pmatrix}0&2&2\\2&0&2\\2&2&0\end{pmatrix}$, of determinant $16$, and $\mathrm{diag}(-2,-2)$. Finally $H\cdot H_i=4$.
\end{proof}

\begin{lemma}\label{lem:h0}
$h^0(S,H_i)=2$, and the complete linear system $\lvert H_i\rvert$ is the pencil $\mathrm{pr}_i\circ\sigma\colon S\to\PP^1$.
\end{lemma}

\begin{proof}
Since $X_R$ is normal, $\sigma_*\cO_S=\cO_{X_R}$ and $H^0(S,H_i)=H^0(X_R,\cO(h_i))$. From $0\to\cO(h_i-[X_R])\to\cO(h_i)\to\cO_{X_R}(h_i)\to0$ and $\cO(h_i-[X_R])=\cO(-1,-2,-2)$ up to permutation, which has no cohomology by the K\"unneth formula because $\cO_{\PP^1}(-1)$ has none, we get $H^0(X_R,\cO(h_i))=H^0((\PP^1)^3,\cO(h_i))$, which is two-dimensional and gives the projection.
\end{proof}

\begin{lemma}\label{lem:complement}
Suppose $\rho(S_k)=5$. Then the orthogonal complement of $C$ and $D$ in $\NS(S_k)$ is exactly $\Lambda$.
\end{lemma}

\begin{proof}
The complement $\Lambda'$ has rank three and contains $\Lambda$ with finite index $n$, and $n^2$ divides $16$. If $n>1$ there is $v\in\Lambda'\setminus\Lambda$ with $2v\in\Lambda$, so $v=\frac12(\eps_1H_1+\eps_2H_2+\eps_3H_3)$ modulo $\Lambda$ with $\eps_i\in\{0,1\}$ not all zero. For $w\in\Lambda$ we have $w^2\in2\ZZ$ and $H_i\cdot w\in2\ZZ$, hence $(\frac12(H_i+H_j)+w)^2\equiv\frac14(H_i+H_j)^2=1$ and $(\frac12H+w)^2\equiv\frac14H^2=3$ modulo $2$. So if two or three $\eps_i$ equal one, then $v^2$ is odd, contradicting the evenness of the intersection form on $\NS(S_k)$. So $v=\frac12H_i+w$, and replacing $v$ by $v-w$ we may assume $H_i=2v$. Then $v^2=0$ and $H\cdot v=2>0$. As $H$ is nef, $-v$ is not effective, and Riemann--Roch, $\chi(v)=2+\frac12v^2=2$, together with $h^2(v)=h^0(-v)=0$ gives $h^0(v)\ge2$. If $s,s'$ are independent sections of $\cO(v)$, then $s^2,ss',s'^2$ are independent sections of $\cO(H_i)$: a relation would make the nonconstant rational function $s/s'$ algebraic over $k$, hence constant. This contradicts Lemma~\ref{lem:h0}.
\end{proof}

\begin{lemma}\label{lem:finite}
Suppose $\rho(S_k)=5$. Then $X_R$ contains no line of the form $\{(y,z)=(y_0,z_0)\}$, or its analogues in the other directions, and each projection $\pi_i\colon X_R\to(\PP^1)^2$ is finite of degree two.
\end{lemma}

\begin{proof}
Suppose $\ell=\{(y,z)=(y_0,z_0)\}\subseteq X_R$. If $\ell$ contained $\mathbf0$ then $y_0=z_0=0$ and $\ell$ would be a bad edge, contradicting Lemma~\ref{lem:edges}; similarly for $\boldsymbol\infty$. So the strict transform $\tilde\ell\cong\ell$ is disjoint from $C\cup D$, and $\tilde\ell\cdot H_1=1$, $\tilde\ell\cdot H_2=\tilde\ell\cdot H_3=0$. By Lemma~\ref{lem:complement}, $[\tilde\ell]\in\Lambda$; but $H_1\cdot\Lambda\subseteq2\ZZ$. So $\pi_1$ contracts no curve, and being projective it is finite; its degree is two because $\Phi_R$ has degree two in $x$.
\end{proof}

\begin{lemma}\label{lem:deckaction}
Suppose $\rho(S_k)=5$. Then $\tau_i^*H_j=H_j$ for $j\ne i$ and $\tau_i^*H_i=-H_i+2H_j+2H_k$ for $\{i,j,k\}=\{1,2,3\}$. On $\Lambda\otimes\RR$, $\tau_i^*$ is the reflection
\[
v\longmapsto v-2\frac{v\cdot r_i}{r_i\cdot r_i}\,r_i,\qquad r_i=H_i-H_j-H_k,\qquad r_i^2=-4,\quad r_i\cdot r_j=4\ (i\ne j).
\]
\end{lemma}

\begin{proof}
Take $i=1$. Since $\pi_1\tau_1=\pi_1$ on a dense open set, $\tau_1^*$ fixes $H_2,H_3$. Let $x_0\in\PP^1(k)\setminus\{0,\infty\}$ be general and $\Gamma=S\cap\{x=x_0\}$, a curve of class $H_1$ disjoint from $C\cup D$. Its image $\Gamma'=\pi_1(\Gamma)$ is the curve $\Phi_R(x_0,y,z)=0$ of bidegree $(2,2)$, which does not pass through $(0,0)$ or $(\infty,\infty)$ because $\Phi_R(x_0,0,0)=q_0(e_1)x_0^2\ne0$ and symmetrically at infinity. By Lemma~\ref{lem:finite} the composite $S\to X_R\to(\PP^1)^2$ is finite of degree two over a neighbourhood of $\Gamma'$, and the pullback of $\Gamma'$ is $\Gamma+\tau_1(\Gamma)$, reduced for general $x_0$. Its class is $2H_2+2H_3$, so $\tau_1^*H_1=[\tau_1(\Gamma)]=-H_1+2H_2+2H_3$. The reflection formula is checked on the basis: $H_1\cdot r_1=-4$, $r_1^2=-4$, $H_2\cdot r_1=H_3\cdot r_1=0$, and the products $r_i\cdot r_j$ are direct computations.
\end{proof}

\subsection{The stabiliser}

\begin{lemma}\label{lem:ambient}
For fixed $q_0,q_\infty$ satisfying \eqref{eq:puresquares}, the set of $R\in V$ for which $X_R$ has a nontrivial ambient symmetry over $\Qbar$ is contained in a finite union of proper linear subspaces of $V$, defined over $\Qbar$.
\end{lemma}

\begin{proof}
An automorphism of $(\PP^1)^3$ is a permutation $\varpi$ of the factors followed by automorphisms of the factors. If it fixes $\mathbf0$ and $\boldsymbol\infty$, each factor automorphism fixes $0$ and $\infty$, so $\sigma(x_1,x_2,x_3)=(\lambda_1x_{\varpi(1)},\lambda_2x_{\varpi(2)},\lambda_3x_{\varpi(3)})$. If $\sigma(X_R)=X_R$ then $\Phi_R\circ\sigma=c\,\Phi_R$ for some $c\ne0$, and since $\sigma$ preserves total degree, $q_0\circ\sigma=c\,q_0$, $R\circ\sigma=cR$ and the quartic parts agree. Comparing pure squares in $q_0\circ\sigma=cq_0$ gives $\lambda_i^2q_0(e_{\varpi(i)})=c\,q_0(e_i)$, so given $\varpi$ the ratios $\lambda_i/\lambda_1$ lie in a finite set. Write $\sigma=\lambda_1\sigma'$ with $\sigma'$ in a finite set $\Sigma_0$ of monomial substitutions. Each $\sigma'$ acts linearly on $V$, and $R\circ\sigma=\lambda_1^3(R\circ\sigma')=cR$ requires $R$ to be an eigenvector of $\sigma'$. If $\sigma'$ acts on $V$ as a scalar, it fixes every monomial \eqref{eq:monomials} up to scalars, hence fixes the exponent vectors $(2,1,0)$, $(2,0,1),\dots$; this forces $\varpi=\mathrm{id}$, and then $\lambda_1^2\lambda_2=\lambda_1^2\lambda_3=\lambda_2^2\lambda_1=\cdots$ forces $\lambda_1=\lambda_2=\lambda_3=\lambda$. Then $q_0\circ\sigma=\lambda^2q_0$ and $R\circ\sigma=\lambda^3R$, so $c=\lambda^2=\lambda^3$ when $R\ne0$, whence $\lambda=1$ and $\sigma=\mathrm{id}$. So for $R$ outside the union of the eigenspaces of the finitely many non-scalar $\sigma'\in\Sigma_0$ (and outside $\{0\}$), the only ambient symmetry is the identity.
\end{proof}

\begin{theorem}\label{thm:stab}
Suppose $R$ satisfies $(\star)$. Then for every algebraically closed $k\supseteq\QQ$, $\Stab(C,D)$ is generated by $\tau_1,\tau_2,\tau_3$; in particular every element of $\Stab(C,D)$ is defined over $\QQ$.
\end{theorem}

\begin{proof}
Since $S$ is a K3 surface, $\NS(S_k)=\NS(S_{\Qbar})$ and $\Aut(S_k)=\Aut(S_{\Qbar})$ (Lemma~\ref{lem:autdisc} and \cite[Theorem~9.5.1]{Huy16}), and the ambient symmetries of $X_R$ over $k$ are the $k$-points of a closed subgroup scheme of $\Aut((\PP^1)^3)$ of finite type over $\QQ$, whose only $\Qbar$-point is the identity by $(\star)$; by the Nullstellensatz its only $k$-point is the identity. Let $g\in\Stab(C,D)$. Then $g^*$ preserves $[C],[D]$ and hence $\Lambda$ (Lemma~\ref{lem:complement}). Write $g^*H=\sum x_iH_i$ with $x_i\in\ZZ$. Then $(g^*H)^2=H^2=12$ gives
\begin{equation}\label{eq:e2}
x_1x_2+x_1x_3+x_2x_3=3,
\end{equation}
and $H\cdot g^*H>0$ because both classes are nef and big (Hodge index theorem), so $\sum x_i>0$. If some $x_i<0$, replace $g$ by $g\tau_i$, whose pullback is $(g\tau_i)^*=\tau_i^*g^*$: by Lemma~\ref{lem:deckaction} the new coefficients are $-x_i$, $x_j+2x_i$, $x_k+2x_i$, whose sum is $\sum x+2x_i<\sum x$. The sum stays a positive integer, so after finitely many steps we reach $g'=g\tau_{i_1}\cdots\tau_{i_r}$ with $g'^*H=\sum x_iH_i$, $x_i\ge0$ and \eqref{eq:e2}. If all $x_i\ge1$ then \eqref{eq:e2} forces $x=(1,1,1)$; otherwise some $x_i=0$ and the other two multiply to $3$, so $x$ is a permutation of $(0,1,3)$. In the latter case $g'^*H\cdot H_j=2$ for the index $j$ with $x_j=3$, whereas $g'^*H\cdot g'^*v=H\cdot v\in4\ZZ$ for all $v\in\Lambda$ and $g'^*$ is an automorphism of $\Lambda$; contradiction. Hence $g'^*H=H$.

Then each $g'^*H_i$ has square zero and $H\cdot g'^*H_i=4$; writing $g'^*H_i=\sum y_jH_j$, these say $\sum_{j<l}y_jy_l=0$ and $\sum y_j=1$, hence $\sum y_j^2=1$, so $g'^*H_i=H_{\varpi(i)}$ for a permutation $\varpi$. By Lemma~\ref{lem:h0} the morphism $\phi=(\mathrm{pr}_1,\mathrm{pr}_2,\mathrm{pr}_3)\circ\sigma\colon S\to(\PP^1)^3$ is given by the three complete pencils, so $\phi\circ g'=\sigma_0\circ\phi$ for an automorphism $\sigma_0$ of $(\PP^1)^3$ (permuting factors by $\varpi^{-1}$). Then $\sigma_0(X_R)=X_R$, and $\sigma_0$ fixes $\mathbf0=\phi(C)$ and $\boldsymbol\infty=\phi(D)$ because $g'$ preserves $C$ and $D$. By $(\star)$, $\sigma_0=\mathrm{id}$, so $\phi g'=\phi$; as $\phi$ is birational onto its image, $g'$ is the identity on a dense open set, hence $g'=\mathrm{id}$ and $g\in\langle\tau_1,\tau_2,\tau_3\rangle$.
\end{proof}

\begin{proposition}\label{prop:UC3}
Suppose $\rho(S_k)=5$. The homomorphism from the universal Coxeter group $\ZZ/2*\ZZ/2*\ZZ/2$ to $\Aut(S_k)$ sending the generators to $\tau_1,\tau_2,\tau_3$ is injective. The subgroup of even words is free on $\tau_2\tau_1$ and $\tau_3\tau_1$, and it is exactly the group of symplectic elements of $\langle\tau_1,\tau_2,\tau_3\rangle$.
\end{proposition}

\begin{proof}
Compose with the action on $\Lambda\otimes\RR$. With the bilinear form $\langle u,v\rangle=-\frac14u\cdot v$, Lemma~\ref{lem:deckaction} says that $\tau_i^*$ is the reflection $v\mapsto v-2\langle v,r_i\rangle r_i$ in a basis $r_1,r_2,r_3$ with $\langle r_i,r_i\rangle=1$ and $\langle r_i,r_j\rangle=-1$ for $i\ne j$. This is precisely the geometric (Tits) representation of the Coxeter system with all $m_{ij}=\infty$, which is faithful \cite[Theorem~2.4]{CO15}. (The vectors $r_i$ are linearly independent, the Gram determinant being $-4$.) Hence the composite, and so the homomorphism to $\Aut(S_k)$, is injective; note $\tau^*$ reverses the order of composition, which does not affect injectivity. The even subgroup has index two; its Euler characteristic is $2\cdot(3/2-2)=-1$, so it is free of rank two, and it is generated by $\tau_2\tau_1$ and $\tau_3\tau_1$ (every product $\tau_i\tau_j$ is a product of these and their inverses, as $\tau_i\tau_j=(\tau_i\tau_1)(\tau_j\tau_1)^{-1}$). Two elements generating a free group of rank two form a basis, free groups of finite rank being Hopfian. The last assertion is Lemma~\ref{lem:antisymplectic}.
\end{proof}

\begin{corollary}\label{cor:vertexgroup}
Let $A_1,B_1,A_2,B_2$, $q_0,q_\infty$ be as in Corollary~\ref{cor:vertexdata}, and suppose $R$ satisfies $(\star)$. Then for every algebraically closed $k\supseteq\QQ$, the image of the group of symplectic elements of $\Stab(C,D)$ under restriction to $C\times D\cong\PP^1\times\PP^1$ is
\[
\{(w(A_1,B_1),\,w(A_2,B_2)):\ w\text{ a word in two letters}\}\subseteq\PGL_2(\QQ)\times\PGL_2(\QQ).
\]
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:stab} and Proposition~\ref{prop:UC3} the symplectic elements of $\Stab(C,D)$ form the free group on $\tau_2\tau_1,\tau_3\tau_1$, and Corollary~\ref{cor:vertexdata} identifies their restrictions.
\end{proof}

This proves Theorem~\ref{thm:K3}, modulo the existence of rational $R$ satisfying $(\star)$, which is the subject of the next section. In the language of \cite{CO15}, Proposition~\ref{prop:UC3} is the analogue for our nodal surfaces of \cite[Theorem~3.6]{CO15}, where for a generic smooth $(2,2,2)$ surface the full automorphism group is $\langle\tau_1,\tau_2,\tau_3\rangle\cong\ZZ/2*\ZZ/2*\ZZ/2$; the reduction argument in the proof of Theorem~\ref{thm:stab} is the usual Coxeter-group descent on the lattice $\Lambda$, which is isometric to the N\'eron--Severi lattice of a Picard-number-three Wehler surface.
\section{Picard number five with fixed tangent cones}\label{s:picard}

Fix $q_0,q_\infty$ satisfying \eqref{eq:puresquares}. In this section we prove that the geometric generic Picard number of the family $R\mapsto S_R$ is five, and deduce the existence of rational parameters satisfying $(\star)$. The tangent cones stay fixed throughout; only the cubic part $R$ varies. The argument has three steps: every algebraic class on a general fibre is invariant under monodromy, because the vanishing cycles have nonzero periods; invariant algebraic classes come from line bundles on the total space; and the total space has Picard rank five.

\subsection{The universal family}

Let $\cY\subset(\PP^1)^3\times V^{\mathrm{sm}}$ be the universal hypersurface $\{\Phi_R(p)=0\}$ and let $\cS\to\cY$ be the blowup along the two sections $\{\mathbf0\}\times V^{\mathrm{sm}}$ and $\{\boldsymbol\infty\}\times V^{\mathrm{sm}}$. Near these sections $\cY$ is, in suitable coordinates, a family of ordinary double points with constant tangent cone $q_0$ (resp.\ $q_\infty$), and blowing up the section resolves all of them simultaneously; elsewhere $\cY\to V^{\mathrm{sm}}$ is smooth by the definition of $V^{\mathrm{sm}}$. Hence:

\begin{proposition}\label{prop:univfamily}
$\cS\to V^{\mathrm{sm}}$ is a smooth projective morphism whose fibre over $R$ is the K3 surface $S_R$. The exceptional divisors $\cE_0,\cE_\infty$ are $C\times V^{\mathrm{sm}}$ and $D\times V^{\mathrm{sm}}$.
\end{proposition}

\begin{proof}
In local coordinates $(\xi,R)$ near $(\mathbf0,R_0)$ the equation is $q_0(\xi)+(\text{terms of order}\ge3\text{ in }\xi\text{ with coefficients depending on }R)$. On the chart of the blowup with $\xi=(\xi_1,\xi_1\eta_2,\xi_1\eta_3)$ the strict transform is $q_0(1,\eta_2,\eta_3)+\xi_1(\cdots)=0$, smooth over the $R$-line wherever the conic $q_0(1,\eta_2,\eta_3)=0$ is smooth, which is everywhere. The other charts are similar, and the exceptional divisor of the family is the constant conic.
\end{proof}

\subsection{The discriminant}

Let $\Delta\subset V$ be the Zariski closure of the image of $\cI\to V$ (Proposition~\ref{prop:incidence}), so $V^{\mathrm{sm}}=V\setminus\Delta$, and let $\Delta_1,\dots,\Delta_r$ be the irreducible components of $\Delta$ of codimension one. Let $\Sigma_1,\dots,\Sigma_s$ be the irreducible components of $\Sigma$ and $\cI_\alpha$ the part of $\cI$ over $\Sigma_\alpha$; by Proposition~\ref{prop:incidence}, $\cI_\alpha$ is an irreducible six-dimensional affine-space bundle over $\Sigma_\alpha$.

Call a point $p\in U$ \emph{toric} if its three coordinates lie in $\mathbb G_m$; at toric points we use the chart \eqref{eq:chart} with $t=z(p)$, and $a,b\in\mathbb G_m$.

\begin{lemma}\label{lem:FGcoprime}
The polynomials $F(a,b)=q_0(a,b,1)$ and $G(a,b)=q_\infty(b,a,ab)$ have no common factor. Every component $\Sigma_\alpha$ contains a dense open set of toric points $p$ with $F(a,b)G(a,b)\ne0$.
\end{lemma}

\begin{proof}
First, $G(a,b)=a^2b^2q_\infty(1/a,1/b,1)=q_\infty(b,a,ab)$ by homogeneity. The polynomial $F$ is irreducible, being the dehomogenisation of a nondegenerate ternary quadratic form. If $F$ divided $G$, then since both have degree at most two in each of $a,b$ and $F$ has degree exactly two in each (its $a^2$ and $b^2$ coefficients are $q_0(e_1),q_0(e_2)\ne0$), $G=cF$ for a constant $c$; but $G$ contains $q_\infty(e_3)a^2b^2\ne0$ and $F$ does not. Hence $\{F=G=0\}$ is finite, and on $\Sigma$ (where $F=t^2G$ with $t\ne0$) the locus $FG=0$ equals $\{F=G=0\}\times\mathbb G_m$, of dimension one. The non-toric part of $\Sigma$ is contained in the union of the divisors $a,b\in\{0,\infty\}$ of the chart (and of the analogous charts). On $\{a=0\}$ the restriction of \eqref{eq:Sigma} is $F(0,b)=t^2G(0,b)$, and $F(0,b)$ has constant term $q_0(e_3)\ne0$; on $\{a=\infty\}$ the restricted coefficient of the first term is the nonzero constant $q_0(e_1)$. In all cases the restriction is a nonzero equation, so each such intersection has dimension at most one. Since every $\Sigma_\alpha$ is a surface, the claim follows.
\end{proof}

Call $(p,R)\in\cI$ \emph{good} if $p$ is toric, $F(a,b)G(a,b)\ne0$, and the Hessian of $\Psi_R$ at $p$ in the coordinates $(a,b,t)$ is invertible.

\begin{lemma}\label{lem:good}
The good points form a dense open subset of each $\cI_\alpha$. At a good point $(p,R)$, $p$ is an ordinary double point of $X_R$, $\cI$ is smooth of dimension six, and the projection $\cI\to V$ is an immersion with tangent image
\[
\{\dot R\in V:\ \dot R_*(a,b)=0\}.
\]
\end{lemma}

\begin{proof}
Openness is clear. Over a toric $p\in\Sigma_\alpha$ with $FG\ne0$ the fibre of $\cI_\alpha$ is the affine space of $R$ with prescribed $1$-jet of $R_*$ at $(a,b)$. In the coordinates $(a,b,t)$ the Hessian of $\Psi_R=F+tR_*+t^2G$ at $p$ has $\partial_t^2\Psi_R=2G\ne0$, mixed entries $\partial_t\partial_a\Psi_R=\partial_aR_*+2t\partial_aG$ and $\partial_t\partial_b\Psi_R$ determined by the prescribed $1$-jet, and $(a,b)$-block $\mathrm{Hess}(F)+t\,\mathrm{Hess}(R_*)+t^2\mathrm{Hess}(G)$. By Lemma~\ref{lem:jets} the $2$-jet of $R_*$ is arbitrary subject to the prescribed $1$-jet, and $t\ne0$; so the $(a,b)$-block, and with it the Schur complement $\mathrm{block}-(2G)^{-1}ww^{\mathsf T}$ of the entry $2G$, can be made an arbitrary symmetric matrix, in particular invertible. Hence good points exist over a dense open subset of $\Sigma_\alpha$, and density in $\cI_\alpha$ follows from irreducibility. At a good point the singularity is an ordinary double point by the Morse lemma.

For the tangent space, differentiate the four equations $\Psi=\partial_a\Psi=\partial_b\Psi=\partial_t\Psi=0$ along a curve $(p+\eps\dot p,R+\eps\dot R)$. The value of $\Psi_R$ depends on $R$ through the term $tR_*(a,b)$, and the gradient of $\Psi$ vanishes at $p$, so the first equation gives $t\dot R_*(a,b)=0$. The gradient equations give $\mathrm{Hess}\cdot\dot p=-\nabla(t\dot R_*)(p)$, which determines $\dot p$ uniquely from $\dot R$. Hence $T_{(p,R)}\cI$ maps isomorphically onto the hyperplane $\dot R_*(a,b)=0$; since $\dim\cI_\alpha=6$, $\cI$ is smooth there.
\end{proof}

\begin{proposition}\label{prop:onenode}
Each divisorial component $\Delta_j$ is the closure of the image of some $\cI_\alpha$. For $R$ in a dense open subset of $\Delta_j$, the surface $X_R$ has, besides $\mathbf0$ and $\boldsymbol\infty$, exactly one singular point $p$, which is an ordinary double point; and for every $\dot R\in V$ not tangent to $\Delta_j$ at $R$, the family $X_{R+s\dot R}$ over a small complex disc in $s$ has near $p$ the local form $z_1^2+z_2^2+z_3^2=s$ in suitable holomorphic coordinates $(z,s)$.
\end{proposition}

\begin{proof}
The image of $\cI_\alpha$ has dimension at most six, with equality exactly when $\cI_\alpha\to V$ is generically finite, which holds by Lemma~\ref{lem:good}. So the divisorial components of $\Delta$ are the closures of the images of the $\cI_\alpha$. The non-good locus of $\cI$ has dimension at most five, as does its image. Let $R\in\Delta_j$ be a point at which $\Delta$ is smooth, which lies on no other component of $\Delta$ and not in the image of the non-good locus. Every singular point $p\in U$ of $X_R$ then gives a good point $(p,R)$, near which $\cI$ maps isomorphically onto a smooth hypersurface germ contained in $\Delta$, hence onto the germ of $\Delta$ at $R$. So all such $p$ give the same tangent hyperplane $\{\dot R_*(a,b)=0\}$. In the chart, $\dot R_*(a,b)=\dot R(a,b,1)$, and the evaluation functionals at two toric ratio points $(a,b),(a',b')$ are proportional only if the points agree, because the ratios of the monomials $a^2b,a^2$ and $ab^2,b^2$ recover $b$ and $a$. So all singular points in $U$ have the same $(a,b)$, and then the same $t$, because $R_*(a,b)=-2tG(a,b)$ with $G(a,b)\ne0$. Hence there is exactly one, an ordinary double point by Lemma~\ref{lem:good}.

For the last assertion, $\partial_s\Psi_{R+s\dot R}(p)=t\,\dot R_*(a,b)\ne0$ because $\dot R$ is not in the tangent hyperplane. By the holomorphic Morse lemma with parameters, after a holomorphic change of the coordinates $(a,b,t)$ depending on $s$, $\Psi_{R+s\dot R}=z_1^2+z_2^2+z_3^2+c(s)$ with $c(0)=0$ and $c'(0)=\partial_s\Psi(p)\ne0$ up to a unit; replacing $s$ by $-c(s)$ gives the stated form.
\end{proof}

\subsection{Vanishing cycles have nonzero periods}

We now work over $\CC$. For $R\in V^{\mathrm{sm}}(\CC)$ let $\omega_R$ be the holomorphic two-form on $S_R$ obtained from the residue of $dx\wedge dy\wedge dz/\Phi_R$, as in Lemma~\ref{lem:antisymplectic}; it depends holomorphically on $R$.

\begin{lemma}\label{lem:period}
In the situation of Proposition~\ref{prop:onenode}, for small real $s>0$ let $\delta_s\in H_2(S_{R+s\dot R},\ZZ)$ be the class of the real sphere $\{z\in\RR^3:\ z_1^2+z_2^2+z_3^2=s\}$ (the vanishing cycle). Then
\[
\int_{\delta_s}\omega_{R+s\dot R}=2\pi u_0\sqrt s+O(s)
\]
for a constant $u_0\ne0$; in particular the period is nonzero for small $s>0$.
\end{lemma}

\begin{proof}
In the coordinates of Proposition~\ref{prop:onenode}, the three-form $dx\wedge dy\wedge dz$ and the equation $\Psi$ become $u(z,s)\,dz_1\wedge dz_2\wedge dz_3$ and $e(z,s)(z_1^2+z_2^2+z_3^2-s)$ with holomorphic units $u,e$, so near $p$ the form $\omega_{R+s\dot R}$ is the residue of $u\,e^{-1}\,dz_1\wedge dz_2\wedge dz_3/(\sum z_i^2-s)$. Put $u_0=u(0,0)/e(0,0)$. On the real sphere $\Sigma_r$ of radius $r=\sqrt s$, the residue of $dz_1\wedge dz_2\wedge dz_3/(\sum z_i^2-s)$ is $dz_2\wedge dz_3/(2z_1)$, which restricts to $\frac1{2r}$ times the area form (up to orientation), since the area form of the sphere is $(z_1dz_2\wedge dz_3+z_2dz_3\wedge dz_1+z_3dz_1\wedge dz_2)/r$ and these three terms agree on $\Sigma_r$ after division by $z_1,z_2,z_3$ respectively. So the integral of the constant-coefficient part is $\frac1{2r}\cdot4\pi r^2=2\pi r$, and the variation of $ue^{-1}$ over the sphere contributes $O(r)\cdot r=O(s)$.
\end{proof}

\begin{lemma}\label{lem:PL}
Let $\gamma$ be a small loop in $V^{\mathrm{sm}}(\CC)$ around $\Delta_j$ at a point $R$ as in Proposition~\ref{prop:onenode}, based at $R+s\dot R$. Its monodromy on $H^2(S_{R+s\dot R},\ZZ)$ is $\lambda\mapsto\lambda+(\lambda\cdot\delta_s)\delta_s$, where we identify $\delta_s$ with its Poincar\'e dual.
\end{lemma}

\begin{proof}
This is the Picard--Lefschetz formula for a one-parameter degeneration acquiring a single ordinary double point on a surface, see \cite[\S3.2.1]{Voi03}; the hypotheses are supplied by Proposition~\ref{prop:onenode}, which also shows that the exceptional conics, being far from $p$, play no role. We only use that $\lambda\mapsto\lambda-\gamma_*\lambda$ takes values in $\ZZ\delta_s$, which follows directly: outside a small ball around $p$ the family is a proper submersion with boundary over the disc and hence trivial, so the variation is supported in the Milnor fibre, whose second homology is generated by the vanishing sphere.
\end{proof}

\subsection{Invariance of algebraic classes}

\begin{lemma}\label{lem:meridians}
Let $M$ be a simply connected complex manifold and $Z\subset M$ a closed analytic subset. Then $\pi_1(M\setminus Z)$ is normally generated by meridians around smooth points of the codimension-one components of $Z$.
\end{lemma}

\begin{proof}
Let $Z'\subset Z$ be the union of the singular locus of $Z$ and the components of codimension at least two; it has real codimension at least four in $M$, so $M\setminus Z'$ is simply connected by general position. In $M\setminus Z'$ the set $Z\setminus Z'$ is a closed smooth submanifold of real codimension two, and by the Seifert--van Kampen theorem applied to $M\setminus Z$ and a tubular neighbourhood of $Z\setminus Z'$, the kernel of $\pi_1(M\setminus Z)\to\pi_1(M\setminus Z')=1$ is normally generated by meridians.
\end{proof}

\begin{proposition}\label{prop:invariant}
Let $\eta$ be the generic point of $V^{\mathrm{sm}}_\CC$ and $L$ a line bundle on $S_{\bar\eta}$. There are a dense open $V^\circ\subseteq V^{\mathrm{sm}}_\CC$, an integer $e\ge1$, and a line bundle $\cL$ on $\cS|_{V^\circ}$ such that for every $R\in V^\circ$, the class $c_1(\cL|_{S_R})$ equals $e$ times a class $\lambda_R\in\NS(S_R)$ with $\lambda_R^2=L^2$, and $\lambda_R\cdot\lambda'_R=L\cdot L'$ for two such line bundles $L,L'$.
\end{proposition}

\begin{proof}
The line bundle $L$ is defined over a finite extension of the function field; so there are a dense open $V^{\circ}\subseteq V^{\mathrm{sm}}_\CC$, a connected finite \'etale cover $\varrho\colon V'\to V^\circ$ of degree $e$, and a line bundle $\cL'$ on $\cS\times_{V^\circ}V'$ whose restriction to the generic fibre is $L$. For $R'\in V'$ over $R$ put $\lambda(R')=c_1(\cL'|_{S_R})\in H^2(S_R,\ZZ)$; these are algebraic, and $R'\mapsto\lambda(R')$ is a flat section of the pullback of the local system $R^2\pi_*\ZZ$ to $V'$.

Fix $R\in V^\circ$ and $R'$ over $R$. For a loop $\gamma$ at $R$ in $V^\circ$, lift it to a path in $V'$ from $R'$ to some $R''$; then $\gamma_*\lambda(R')=\lambda(R'')$ is algebraic. We show that $\gamma_*\lambda(R')=\lambda(R')$. By Lemma~\ref{lem:meridians} applied to $M=V_\CC\cong\CC^7$ and $Z=V_\CC\setminus V^\circ$, it suffices to treat conjugates $\zeta^{-1}\mu\zeta$ of meridians $\mu$. If $\mu$ is a meridian around a divisorial component of $Z$ not contained in $\Delta$, the family $\cS$ extends smoothly across it near the base point of $\mu$ and the monodromy of $\mu$ is trivial. Otherwise $\mu$ is a meridian around some $\Delta_j$, and we may take it small, around a general point $R_1$ as in Proposition~\ref{prop:onenode}, based at $R_1+s\dot R$ with $s>0$ as small as we like. Let $\lambda_1$ be the transport of $\lambda(R')$ along $\zeta$; it is algebraic by the previous paragraph, and so is $\mu_*\lambda_1$. By Lemma~\ref{lem:PL}, $\mu_*\lambda_1-\lambda_1=(\lambda_1\cdot\delta_s)\delta_s$ is algebraic. An algebraic class has zero period against the holomorphic two-form, while $\int_{\delta_s}\omega\ne0$ by Lemma~\ref{lem:period}. Hence $\lambda_1\cdot\delta_s=0$ and $\mu_*\lambda_1=\lambda_1$, so $\zeta^{-1}\mu\zeta$ fixes $\lambda(R')$.

Since $V'$ is connected, every $R''$ over $R$ is reached by lifting a loop, so $\lambda(R'')=\lambda(R')=:\lambda_R$ for all $R''$ over $R$. Let $\cL$ be the norm of $\cL'$ along the finite \'etale map $\cS\times_{V^\circ}V'\to\cS|_{V^\circ}$. Its restriction to $S_R$ is the tensor product of the restrictions of $\cL'$ to the $e$ copies of $S_R$ over the points $R''$, so $c_1(\cL|_{S_R})=e\lambda_R$. Intersection numbers are constant in flat families, which gives the last assertion.
\end{proof}

\subsection{The Picard group of the total space}

\begin{lemma}\label{lem:affinebundle}
Let $E\to B$ be a morphism of smooth varieties which is Zariski locally on $B$ isomorphic to $B\times\AAA^n\to B$. Then $\Pic B\to\Pic E$ is surjective.
\end{lemma}

\begin{proof}
For smooth varieties $\Pic=\mathrm{Cl}$. Let $B_1\subseteq B$ be a dense open set with $E|_{B_1}\cong B_1\times\AAA^n$. Then $\mathrm{Cl}(E|_{B_1})=\mathrm{Cl}(B_1)$ \cite[Proposition~II.6.6]{Har77}, so every divisor class on $E|_{B_1}$ is the restriction of the pullback of a divisor on $B$. By \cite[Proposition~II.6.5]{Har77} the kernel of $\mathrm{Cl}(E)\to\mathrm{Cl}(E|_{B_1})$ is generated by the irreducible components of codimension one of $E\setminus E|_{B_1}=E|_{B\setminus B_1}$. Each such component is the preimage of a prime divisor of $B$ contained in $B\setminus B_1$, because $E\to B$ has irreducible fibres and is open, so it is a pullback as well.
\end{proof}

\begin{proposition}\label{prop:picbound}
For every dense open $V^\circ\subseteq V^{\mathrm{sm}}_\CC$, the Picard group of $\cS|_{V^\circ}$ has rank at most five.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:edges}, $\cY\setminus(\{\mathbf0,\boldsymbol\infty\}\times V^{\mathrm{sm}})=\cY\cap(U\times V^{\mathrm{sm}})$, so $\cS|_{V^\circ}\setminus(\cE_0\cup\cE_\infty)$ is an open subset of
\[
\cY_U=\{(p,R)\in U\times V:\ \Phi_R(p)=0\}.
\]
For fixed $p\in U$ the condition $\Phi_R(p)=0$ is one affine linear equation in $R$, with nonzero linear part by Lemma~\ref{lem:jets}; on the open set of $p$ where a given monomial of \eqref{eq:monomials} is nonzero at $p$ one can solve for its coefficient. So $\cY_U\to U$ is Zariski locally trivial with fibre $\AAA^6$, and by Lemma~\ref{lem:affinebundle}, $\Pic\cY_U$ is a quotient of $\Pic U\cong\ZZ^3$. Restriction to open subsets is surjective on class groups, and $\cS|_{V^\circ}$ is smooth, so by \cite[Proposition~II.6.5]{Har77} $\Pic(\cS|_{V^\circ})$ is generated by a quotient of $\ZZ^3$ together with $[\cE_0]$ and $[\cE_\infty]$.
\end{proof}

\begin{theorem}\label{thm:generic5}
The geometric generic fibre $S_{\bar\eta}$ of $\cS\to V^{\mathrm{sm}}$ has Picard number five.
\end{theorem}

\begin{proof}
The Picard number of the geometric generic fibre does not change if we replace $\bar\QQ(V)$ by an algebraic closure of $\CC(V)$, since N\'eron--Severi groups of smooth projective varieties are invariant under extension of algebraically closed fields. By Lemma~\ref{lem:gram} it is at least five. Let $L_1,\dots,L_\rho$ be a basis of $\NS(S_{\bar\eta})$ and apply Proposition~\ref{prop:invariant} to each, on a common dense open $V^\circ$. For $R\in V^\circ$ the classes $\lambda_{1,R},\dots,\lambda_{\rho,R}$ have the Gram matrix of $L_1,\dots,L_\rho$, which is nondegenerate by the Hodge index theorem, so they are linearly independent; and $e\lambda_{i,R}$ is the restriction of a line bundle on $\cS|_{V^\circ}$. By Proposition~\ref{prop:picbound}, $\rho\le5$.
\end{proof}

\subsection{Rational specialisation}

\begin{theorem}\label{thm:existstar}
The set of $R\in V(\QQ)$ satisfying $(\star)$ is Zariski dense in $V$.
\end{theorem}

\begin{proof}
Apply \cite[Theorem~8.3]{MP12} to the smooth projective family $\cS\to V^{\mathrm{sm}}$ over the field $\QQ$: the set of $R\in V^{\mathrm{sm}}(\QQ)$ with $\rho(S_{R,\Qbar})>\rho(S_{\bar\eta})=5$ is sparse in the sense of \cite[Definition~8.1, Remark~8.2]{MP12}. Since $V^{\mathrm{sm}}$ is an open subset of affine space over the Hilbertian field $\QQ$, the complement of a sparse set of rational points is Zariski dense \cite[Proposition~8.5(e)]{MP12}; its intersection with the dense open set of Lemma~\ref{lem:ambient} is still Zariski dense. For $R$ in this intersection, $\rho(S_{R,\Qbar})\le5$ and hence $=5$ by Lemma~\ref{lem:gram}, and there is no nontrivial ambient symmetry.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:K3}]
Take $q_0,q_\infty$ from Corollary~\ref{cor:vertexdata} and $R$ from Theorem~\ref{thm:existstar}. The conics $C,D$ are parametrised over $\QQ$ by Proposition~\ref{prop:prescribe}. Part (1) is Theorem~\ref{thm:stab} with Proposition~\ref{prop:UC3}, and part (2) is Corollary~\ref{cor:vertexgroup}.
\end{proof}

\begin{remark}\label{rem:existential}
The specialisation step is existential: it proves that a rational $R$ with $(\star)$ exists, and any such $R$ may then be fixed once and for all. We do not need an algorithm producing such an $R$ from $(A_1,B_1,A_2,B_2)$; in the main construction only finitely many surfaces are used, independently of the inputs of the decision problem, and their equations are constants of the construction. One can certify $\rho=5$ for an explicit $R$ by the method of van Luijk, reducing modulo two primes \cite{vL07}; we do not pursue this.
\end{remark}
\section{Blowups of products of K3 surfaces and the label test}\label{s:products}

\subsection{Vertices and levels}

\begin{definition}\label{def:vertex}
A \emph{vertex} is a K3 surface $S$ over $\QQ$ with two disjoint smooth rational curves $C,D$ and isomorphisms $c\colon\PP^1_\QQ\to C$, $d\colon\PP^1_\QQ\to D$, such that every automorphism of $S_{\Qbar}$ preserving $C$ and $D$ is defined over $\QQ$. Its \emph{label group} is
\[
H(S)=\{(c^{-1}fc,\ d^{-1}fd):\ f\in\Stab(C,D),\ f^*\omega_S=\omega_S\}\subseteq\PGL_2(\QQ)\times\PGL_2(\QQ),
\]
where $\Stab(C,D)$ is taken over $\Qbar$. For $A_1,B_1,A_2,B_2\in\PGL_2(\QQ)$ put
\[
\Gr(A_1,B_1;A_2,B_2)=\{(w(A_1,B_1),w(A_2,B_2)):\ w\in F_2\}.
\]
\end{definition}

Since automorphisms of K3 surfaces over algebraically closed fields of characteristic zero are defined over $\Qbar$ (Lemma~\ref{lem:autdisc}), the label group does not change if $\Qbar$ is replaced by any algebraically closed field. Theorem~\ref{thm:K3} provides:

\begin{corollary}\label{cor:vertexexists}
For $A_1,B_1,A_2,B_2\in\PGL_2(\QQ)$ such that $A_j,B_j$ have no common fixed point ($j=1,2$), there is a vertex $S$ with $H(S)=\Gr(A_1,B_1;A_2,B_2)$, and $S_{\Qbar}$ has nontrivial automorphisms.
\end{corollary}

If $A_1,B_1$ generate a free group of rank two, then $\Gr(A_1,B_1;A_2,B_2)$ is the graph of the homomorphism $\langle A_1,B_1\rangle\to\PGL_2(\QQ)$ with $A_1\mapsto A_2$, $B_1\mapsto B_2$.

\begin{lemma}\label{lem:levelsurface}
There is a K3 surface $T$ over $\QQ$ with $\Aut(T_{\Qbar})=\{1\}$ and $T(\QQ)$ Zariski dense; in particular $T(\QQ)$ is infinite and $T_{\Qbar}$ is not isomorphic to any vertex.
\end{lemma}

\begin{proof}
Van Luijk gives an explicit smooth quartic surface over $\QQ$ with trivial geometric automorphism group and Zariski dense rational points \cite[Theorem~1.6]{vL06}. A vertex has the nontrivial automorphisms of Corollary~\ref{cor:vertexexists}, or more generally is not isomorphic to $T$ whenever it has a nontrivial automorphism.
\end{proof}

\subsection{Rigidity of products of K3 surfaces}

\begin{lemma}\label{lem:forms}
Let $Z=Z_1\times\dots\times Z_n$ be a product of K3 surfaces over a field $k$ of characteristic zero, with projections $\mathrm{p}_j$ and nonzero two-forms $\omega_j$ on $Z_j$. Then $H^0(Z,\Omega^2_Z)$ has basis $\mathrm p_1^*\omega_1,\dots,\mathrm p_n^*\omega_n$, and a nonzero $\theta\in H^0(Z,\Omega^2_Z)$ satisfies $\theta\wedge\theta=0$ if and only if it is a multiple of one $\mathrm p_j^*\omega_j$.
\end{lemma}

\begin{proof}
By the K\"unneth formula, $\Omega^2_Z=\bigoplus_j\mathrm p_j^*\Omega^2_{Z_j}\oplus\bigoplus_{i<j}\mathrm p_i^*\Omega^1_{Z_i}\otimes\mathrm p_j^*\Omega^1_{Z_j}$, and $H^0(\Omega^1_{Z_j})=0$, $H^0(\cO_{Z_j})=k$. For $\theta=\sum c_j\mathrm p_j^*\omega_j$ we get $\theta\wedge\theta=2\sum_{i<j}c_ic_j\,\mathrm p_i^*\omega_i\wedge\mathrm p_j^*\omega_j$, since $\omega_j\wedge\omega_j=0$ on a surface; the four-forms $\mathrm p_i^*\omega_i\wedge\mathrm p_j^*\omega_j$ are linearly independent by the K\"unneth formula again.
\end{proof}

\begin{lemma}\label{lem:birprod}
Let $Z=\prod_{j=1}^nZ_j$ and $Z'=\prod_{j=1}^nZ'_j$ be products of K3 surfaces over an algebraically closed field $k$ of characteristic zero and $\phi\colon Z\dashrightarrow Z'$ a birational map. Then there are a permutation $\varpi$ of $\{1,\dots,n\}$ and isomorphisms $\phi_j\colon Z_{\varpi(j)}\to Z'_j$ such that $\phi=(\phi_1\mathrm p_{\varpi(1)},\dots,\phi_n\mathrm p_{\varpi(n)})$. In particular $\phi$ is an isomorphism.
\end{lemma}

\begin{proof}
A rational map from a smooth variety to a projective variety is defined outside a closed subset of codimension at least two, and regular forms on the complement of such a set extend. So $\phi$ induces a pullback $\phi^*\colon H^0(Z',\Omega^p)\to H^0(Z,\Omega^p)$, compatible with wedge products and functorial for composition on dense open sets; applied to $\phi^{-1}$ it gives the inverse. By Lemma~\ref{lem:forms}, $\phi^*$ maps the $n$ lines $k\,\mathrm p'^*_j\omega'_j$ bijectively onto the lines $k\,\mathrm p^*_l\omega_l$; write $\phi^*(\mathrm p'^*_j\omega'_j)=c_j\,\mathrm p^*_{\varpi(j)}\omega_{\varpi(j)}$.

Let $O\subseteq Z$ be a dense open set on which $\phi$ is an open immersion. At $z\in O$ the radical of the alternating form $\mathrm p^*_l\omega_l$ on $T_zZ$ is $K_l=\bigoplus_{i\ne l}T Z_i$, and similarly $K'_j$ on $Z'$. If $A\colon W\to W'$ is a linear isomorphism and $\beta$, $\alpha$ alternating forms with $A^*\beta=c\alpha$, $c\ne0$, then $A$ maps the radical of $\alpha$ onto that of $\beta$. Hence $d\phi_z(K_{\varpi(j)})=K'_j$ for all $j$, and intersecting over $j\ne i$ gives $d\phi_z(TZ_{\varpi(i)})=TZ'_i$. Therefore the differential of $\mathrm p'_i\circ\phi|_O$ vanishes on $TZ_l$ for every $l\ne\varpi(i)$. The fibres of $\mathrm p_{\varpi(i)}|_O$ are open subsets of products of K3 surfaces, hence irreducible, and a morphism with vanishing differential on a smooth irreducible variety is constant in characteristic zero. So $\mathrm p'_i\circ\phi=\phi_i\circ\mathrm p_{\varpi(i)}$ on $O$ for a rational map $\phi_i\colon Z_{\varpi(i)}\dashrightarrow Z'_i$ (take $\phi_i(s)=\mathrm p'_i\phi(s,w)$ for a fixed general $w$ in the other factors).

Thus $\phi$ agrees with $(\phi_1\mathrm p_{\varpi(1)},\dots,\phi_n\mathrm p_{\varpi(n)})$, which is the composite of a permutation of factors and the product of the $\phi_i$. As $\phi$ is birational, each $\phi_i$ is dominant between surfaces, and the degree of the product map is the product of the degrees, so each $\phi_i$ is birational, hence an isomorphism by Lemma~\ref{lem:k3bir}. Two rational maps agreeing on a dense open set are equal, so $\phi$ is the stated isomorphism.
\end{proof}

\subsection{The construction}\label{ss:construction}

\begin{definition}\label{def:system}
A \emph{system} $\mathfrak S$ consists of vertices $S_1,\dots,S_m$ with curves $C_i,D_i$ and parametrisations $c_i,d_i$; the set of \emph{labels} $\Lab=\{C_1,D_1,\dots,C_m,D_m\}$, where for a label $\lambda$ we write $i(\lambda)$ for its vertex, $E_\lambda$ for its curve and $e_\lambda\colon\PP^1\to E_\lambda$ for its parametrisation; a finite set $\cE$ of \emph{edges}, each with a source $s(e)\in\Lab$ and a target $t(e)\in\Lab$ (loops and repetitions allowed); a set $\mathsf P\subseteq\Lab$ of \emph{pinned} labels; and a finite list $\mathsf M$ of labels carrying a \emph{point}. A \emph{parameter} of $\mathfrak S$ over a field $k$ is a pair $(u,p)$ with $u=(u_e)\in\PGL_2(k)^{\cE}$ and $p=(p_\mu)\in\PP^1(k)^{\mathsf M}$.
\end{definition}

Fix a system and the level surface $T$ of Lemma~\ref{lem:levelsurface}. Let
\[
Y=\prod_{i=1}^m S_i^3,\qquad Z=Y\times T,
\]
with coordinates $y_{(i,c)}\in S_i$ for $c\in\{1,2,3\}$ and $\vartheta\in T$. Fix a nonzero two-form $\omega_i$ on each $S_i$, defined over $\QQ$, and choose distinct points of $T(\QQ)$, one \emph{level} for each of the centres below; at a point $\theta\in T(\QQ)$ fix a $\QQ$-basis of $T_\theta T$, giving coordinates $(\vartheta_1,\vartheta_2)$ on it. For a parameter $(u,p)$ we blow up $Z$ along the following smooth closed subvarieties, each lying over its own level $\theta$:

\begin{enumerate}
\item[(M)] \emph{Marks.} For every vertex $i$, copy $c\in\{1,2,3\}$ and curve $E\in\{C_i,D_i\}$: $W^{\mathrm{mk}}_{i,c,E}=\{y_{(i,c)}\in E\}\times\{\theta\}$.
\item[($\Delta$)] \emph{Diagonals.} For every vertex $i$: $W^\Delta_i=\{y_{(i,1)}=y_{(i,2)}=y_{(i,3)}\}\times\{\theta\}$.
\item[(P)] \emph{Pins.} For every $\lambda\in\mathsf P$ and $\eps\in\{0,1,\infty\}$: $W^{\mathrm{pin}}_{\lambda,\eps}=\{y_{(i(\lambda),1)}=e_\lambda(\eps)\}\times\{\theta\}$.
\item[(G)] \emph{Graphs.} For every edge $e$, with $s=s(e)$, $t=t(e)$:
\[
W^{\mathrm{gr}}_e(u_e)=\bigl\{y_{(i(s),1)}\in E_s,\ y_{(i(t),2)}=e_t\,u_e\,e_s^{-1}(y_{(i(s),1)})\bigr\}\times\{\theta\}.
\]
\item[(Pt)] \emph{Points.} For every $\mu\in\mathsf M$: $W^{\mathrm{pt}}_\mu(p_\mu)=\{y_{(i(\mu),1)}=e_\mu(p_\mu)\}\times\{\theta\}$.
\end{enumerate}
Unmentioned coordinates are unrestricted. The graph centre uses the first copy of the source surface and the second copy of the target surface, so it is the graph of an isomorphism between two curves lying in different factors even when $s$ and $t$ lie on the same vertex. Let $W(u,p)$ be the disjoint union of these centres and $\beta_1\colon\Bl_{W(u,p)}Z\to Z$ the blowup. Over a diagonal centre $W^\Delta_i$, with level $\theta$, the normal bundle is
\[
N_i=\mathrm{pr}^*(T_{S_i}\oplus T_{S_i})\oplus T_\theta T\otimes\cO,
\]
where a normal vector at $(s,s,s)$ is written $(v,w,\vartheta)$ with $v=\dot y_{(i,2)}-\dot y_{(i,1)}$ and $w=\dot y_{(i,3)}-\dot y_{(i,1)}$. Inside the exceptional divisor $\PP(N_i)$ let
\[
Q_i=\bigl\{[v:w:\vartheta]:\ \omega_i(v,w)=\vartheta_1^2+\vartheta_2^2\bigr\}.
\]
This is a smooth relative quadric: on each fibre the quadratic form $(v,w,\vartheta)\mapsto\omega_i(v,w)-\vartheta_1^2-\vartheta_2^2$ is nondegenerate of rank six, because $(v,w)\mapsto\omega_i(v,w)$ is a nondegenerate (split) quadratic form on $T_s\oplus T_s$. Let $Q=\bigsqcup_iQ_i$ and
\[
X(u,p)=\Bl_Q\Bl_{W(u,p)}Z,\qquad \beta_{u,p}=\beta_1\circ\beta_2\colon X(u,p)\to Z.
\]

\begin{proposition}\label{prop:familysmooth}
Let $\mathcal P=\PGL_2^{\cE}\times(\PP^1)^{\mathsf M}$. The varieties $X(u,p)$ are the fibres of a smooth projective morphism $\cX_{\mathfrak S}\to\mathcal P$ over $\QQ$ with geometrically integral fibres of dimension $6m+2$. Given $(u,p)$ with rational entries, homogeneous equations for $X(u,p)$ in a projective space are computable from $(u,p)$ and the fixed data of $\mathfrak S$.
\end{proposition}

\begin{proof}
Each centre is smooth, and as the parameter varies the centres form smooth families over $\mathcal P$ (the graph centre is the graph of a family of isomorphisms, the point centre is a section of a trivial family); centres at different levels are disjoint. The relative blowup of $Z\times\mathcal P$ along a smooth family of smooth centres is smooth and projective over $\mathcal P$, and the same holds for the relative quadrics. Blowups of integral varieties are integral, and everything commutes with extension of the base field. For effectivity, $Z$ is a product of explicit surfaces, the ideals of the centres are explicit, and blowups are computed from Rees algebras by elimination, with the Segre embedding giving projective equations.
\end{proof}

\subsection{The label test}

\begin{theorem}\label{thm:labeltest}
Let $\mathfrak S$ be a system, $k$ a field of characteristic zero, and $(u,p)$, $(v,q)$ parameters over $k$. The following are equivalent.
\begin{enumerate}
\item[(a)] $X(u,p)\otimes\bar k\cong X(v,q)\otimes\bar k$.
\item[(b)] $X(u,p)\cong X(v,q)$ over $k$.
\item[(c)] There are $g_\lambda\in\PGL_2(\QQ)$, $\lambda\in\Lab$, such that
\begin{enumerate}
\item[(i)] $(g_{C_i},g_{D_i})\in H(S_i)$ for every vertex $i$;
\item[(ii)] $g_\lambda=1$ for every $\lambda\in\mathsf P$;
\item[(iii)] $v_e=g_{t(e)}\,u_e\,g_{s(e)}^{-1}$ for every $e\in\cE$;
\item[(iv)] $q_\mu=g_\mu(p_\mu)$ for every $\mu\in\mathsf M$.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
(b)$\Rightarrow$(a) is clear.

(c)$\Rightarrow$(b). For each vertex choose $f_i\in\Stab(C_i,D_i)$, symplectic, with $(c_i^{-1}f_ic_i,d_i^{-1}f_id_i)=(g_{C_i},g_{D_i})$; it is defined over $\QQ$ by Definition~\ref{def:vertex}. Let $a=\prod_if_i^{\times3}\times\mathrm{id}_T\in\Aut(Z)$. Then $a$ preserves every mark and diagonal centre; it preserves the pin centres by (ii); it maps $W^{\mathrm{gr}}_e(u_e)$ onto $W^{\mathrm{gr}}_e(g_tu_eg_s^{-1})=W^{\mathrm{gr}}_e(v_e)$, because a point with $y_{(i(s),1)}=e_s(\varphi)$ and $y_{(i(t),2)}=e_t(u_e\varphi)$ is sent to the point with coordinates $e_s(g_s\varphi)$ and $e_t(g_tu_e\varphi)=e_t(g_tu_eg_s^{-1}(g_s\varphi))$; and it maps $W^{\mathrm{pt}}_\mu(p_\mu)$ onto $W^{\mathrm{pt}}_\mu(q_\mu)$ by (iv). So $a$ lifts to an isomorphism $\tilde a$ of the first blowups (Lemma~\ref{lem:liftiso}). On $N_i$ at $(s,s,s)$ the differential of $a$ is $(v,w,\vartheta)\mapsto(df_i\,v,df_i\,w,\vartheta)$, and $\omega_i(df_iv,df_iw)=(f_i^*\omega_i)(v,w)=\omega_i(v,w)$, so $\tilde a(Q_i)=Q_i$ and $\tilde a$ lifts again. Everything is defined over $k$.

(a)$\Rightarrow$(c). Work over $\bar k$ and let $\Phi\colon X(u,p)\to X(v,q)$ be an isomorphism. Then $\phi=\beta_{v,q}\Phi\beta_{u,p}^{-1}$ is a birational self-map of $Z$. By Lemma~\ref{lem:birprod} it is an automorphism $a$ of $Z$ which permutes the factors up to isomorphism. The factor $T$ is mapped to a factor isomorphic to it, hence to itself because $T$ is not isomorphic to any $S_i$ (Lemma~\ref{lem:levelsurface}), and the induced automorphism of $T$ is the identity. By Lemma~\ref{lem:separated}, $\beta_{v,q}\Phi=a\beta_{u,p}$ everywhere, and by Lemmas~\ref{lem:exc} and~\ref{lem:excmatch},
\[
a(W(u,p))=W(v,q).
\]
Since $a$ acts trivially on $T$, it maps the part of $W(u,p)$ over each level $\theta$ onto the part of $W(v,q)$ over $\theta$, which is one centre on each side.

\emph{Marks.} Write $a(y,\vartheta)=((\phi_j(y_{\varpi(j)}))_j,\vartheta)$ with $j$ running over the copies $(i,c)$. The image of $\{y_{(i,c)}\in E\}$ is $\{y_j\in\phi_j(E)\}$ with $\varpi(j)=(i,c)$, and it equals $\{y_{(i,c)}\in E\}$ only if $j=(i,c)$ and $\phi_{(i,c)}(E)=E$. Applying this to all marks, $\varpi$ is the identity and every $\phi_{(i,c)}$ is an automorphism of $S_i$ preserving $C_i$ and $D_i$.

\emph{Diagonals.} $a(W^\Delta_i)=W^\Delta_i$ forces $\phi_{(i,1)}=\phi_{(i,2)}=\phi_{(i,3)}=:f_i$. Put $g_{C_i}=c_i^{-1}f_ic_i$ and $g_{D_i}=d_i^{-1}f_id_i$.

\emph{Quadrics.} Since $a(W(u,p))=W(v,q)$, $a$ lifts to $\tilde a\colon\Bl_{W(u,p)}Z\to\Bl_{W(v,q)}Z$, and $\beta_2\Phi=\tilde a\beta_2$ by Lemma~\ref{lem:separated}, because both sides lift $a\beta_{u,p}$ and agree on a dense open set. By Lemma~\ref{lem:excmatch} applied to $\beta_2$, whose exceptional locus maps onto $Q$, $\tilde a(Q)=Q$, and $\tilde a(Q_i)=Q_i$ by levels. Let $f_i^*\omega_i=\chi\,\omega_i$. As computed above, $\tilde a$ maps $Q_i$ onto $\{\omega_i(v,w)=\chi(\vartheta_1^2+\vartheta_2^2)\}$, which equals $Q_i$ only if $\chi=1$: indeed $Q_i$ contains points with $\vartheta=(1,0)$ and $\omega_i(v,w)=1$. Thus $f_i$ is symplectic and $(g_{C_i},g_{D_i})\in H(S_i)$, which is (i); the entries lie in $\PGL_2(\QQ)$ by Definition~\ref{def:vertex}.

\emph{Pins, graphs and points.} If $\lambda\in\mathsf P$, then $a$ fixes the three pin centres of $\lambda$, so $f_{i(\lambda)}$ fixes $e_\lambda(0),e_\lambda(1),e_\lambda(\infty)$ and $g_\lambda=1$. By the computation in (c)$\Rightarrow$(b), $a(W^{\mathrm{gr}}_e(u_e))=W^{\mathrm{gr}}_e(g_tu_eg_s^{-1})$; this must equal $W^{\mathrm{gr}}_e(v_e)$, and a graph determines the map, so (iii) holds. Likewise $a(W^{\mathrm{pt}}_\mu(p_\mu))=W^{\mathrm{pt}}_\mu(g_\mu p_\mu)=W^{\mathrm{pt}}_\mu(q_\mu)$ gives (iv).
\end{proof}

\begin{remark}\label{rem:whatmatters}
Each ingredient of the construction is used once in the proof: the factor $T$ and its levels separate the centres (and the triviality of $\Aut(T_{\bar k})$ prevents the levels from being permuted); the marks rule out permutations of the factors and force preservation of each curve; the diagonals force the same automorphism on the three copies; the quadrics force it to be symplectic; and the three copies allow a graph between two curves of the same surface to live in two different factors. Without the quadrics, the label groups would be the images of the full stabilisers, generated by three involutions on each side, and would not be graphs of homomorphisms between free groups.
\end{remark}

\subsection{Topology and birational invariants}

\begin{lemma}\label{lem:pi1blowup}
Let $M$ be a connected complex manifold and $W\subset M$ a closed complex submanifold of codimension $c\ge2$. Then $\pi_1(\Bl_WM)\cong\pi_1(M)$.
\end{lemma}

\begin{proof}
Let $E=\PP(N_{W/M})$ be the exceptional divisor. Removing the real codimension $2c\ge4$ submanifold $W$ does not change $\pi_1$, so $\pi_1(M\setminus W)\cong\pi_1(M)$. Removing the real codimension two submanifold $E$ from $\Bl_WM$ gives a surjection $\pi_1(\Bl_WM\setminus E)\to\pi_1(\Bl_WM)$ whose kernel is normally generated by a meridian of $E$. The normal bundle of $E$ restricted to a fibre $\PP^{c-1}$ of $E\to W$ is $\cO(-1)$, so a meridian is a fibre of the circle bundle of $\cO(-1)$ over $\PP^{c-1}$, that is a Hopf fibre in $S^{2c-1}$, which is null-homotopic in $S^{2c-1}$ since $c\ge2$; this sphere lies in $\Bl_WM\setminus E$. Hence $\pi_1(\Bl_WM)\cong\pi_1(\Bl_WM\setminus E)=\pi_1(M\setminus W)\cong\pi_1(M)$.
\end{proof}

\begin{proposition}\label{prop:topology}
For every parameter $(u,p)$ over $\CC$, $X(u,p)$ is simply connected and of Kodaira dimension $0$, and all $X(u,p)$ are diffeomorphic.
\end{proposition}

\begin{proof}
K3 surfaces are simply connected, hence so is $Z$, and $X(u,p)$ by Lemma~\ref{lem:pi1blowup} applied twice. The plurigenera are birational invariants of smooth projective varieties (the proof of \cite[Theorem~II.8.19]{Har77} applies to all pluricanonical forms), and $\omega_Z\cong\cO_Z$, so $P_m(X(u,p))=1$ for all $m\ge1$ and the Kodaira dimension is $0$. The family $\cX_{\mathfrak S}\to\mathcal P$ is smooth and proper over a connected base, so by Ehresmann's theorem all fibres are diffeomorphic.
\end{proof}

\subsection{A variant with an elliptic curve}\label{ss:elliptic}

In place of $T$ one may use the elliptic curve $B\colon y^2=x^3-x+1$ over $\QQ$, with levels at multiples of $P=(1,1)$. This gives fibres of dimension $6m+1$ which are not simply connected. We record the changes, since the elliptic version is closer to the first form of the construction.

The point $P$ has infinite order: doubling twice gives $2P=(-1,1)$ and $4P=(3,-5)$, and by the Nagell--Lutz theorem (see \cite[Chapter~VIII]{Sil09}) a torsion point with integral coordinates has $y=0$ or $y^2$ dividing $4\cdot(-1)^3+27\cdot1^2=23$, which fails for $4P$. The $j$-invariant $1728\cdot4(-1)^3/(4(-1)^3+27)=-6912/23$ is not $0$ or $1728$, so $\Aut(B_{\bar k})$ as a curve consists of the maps $x\mapsto\pm x+t$. If $h\ge4$ levels are needed, use $nP$ for $n\in I=\{0,1,\dots,h-2,h\}$. An automorphism preserving $\{nP:n\in I\}$ acts on indices by $n\mapsto\pm n+n_0$, because $P$ has infinite order; a translation preserving a finite set is trivial, and the reflection $n\mapsto h-n$ maps $1\in I$ to $h-1\notin I$. So only the identity preserves the levels.

In the proof of Theorem~\ref{thm:labeltest} the first step changes: every morphism $X(u,p)\to B$ factors through the projection, because over a level not used by any centre the fibre is a product of K3 surfaces, which has no nonconstant map to an elliptic curve (it has no nonzero one-forms); so the composite is constant on these fibres, it agrees on a dense open set with the composite of the projection and a morphism $B\to B$ (defined first on the unused levels and extended to the smooth curve $B$), and the two agree everywhere by Lemma~\ref{lem:separated}. Hence $\Phi$ induces an automorphism of $B$ preserving the set of levels over which the fibre is reducible, which is the identity. Over the unused levels $\Phi$ is then a family of automorphisms of $Y$, constant by Lemma~\ref{lem:autdisc}; the rest of the proof is unchanged, with Lemma~\ref{lem:birprod} replaced by its special case for automorphisms. For the quadric one uses $\omega_i(v,w)=\vartheta^2$ with a single coordinate on $T_\theta B$.
\section{A calculus of realisable relations}\label{s:relations}

Theorem~\ref{thm:labeltest} reduces isomorphism of the varieties $X(u,p)$ to the solvability of a finite system of equations in $\PGL_2(\QQ)$. In this section we fix the edge parameters, isolate the group of solutions, and record which binary relations on $\PGL_2(\QQ)$ arise as projections of such solution groups. Throughout, $\mathbb G=\PGL_2(\QQ)$.

\subsection{Solution groups}

\begin{definition}\label{def:solgroup}
Let $\mathfrak S$ be a system (Definition~\ref{def:system}) and $u\in\mathbb G^{\cE}$. The \emph{solution group} $\mathrm{Sol}(\mathfrak S,u)$ is the set of families $g=(g_\lambda)_{\lambda\in\Lab}\in\mathbb G^{\Lab}$ satisfying
\begin{enumerate}
\item[(i)] $(g_{C_i},g_{D_i})\in H(S_i)$ for every vertex $i$;
\item[(ii)] $g_\lambda=1$ for $\lambda\in\mathsf P$;
\item[(iii)] $g_{t(e)}=u_e\,g_{s(e)}\,u_e^{-1}$ for every $e\in\cE$.
\end{enumerate}
\end{definition}

Each of the conditions (i)--(iii) defines a subgroup of $\mathbb G^{\Lab}$ under componentwise multiplication, so $\mathrm{Sol}(\mathfrak S,u)$ is a group. Condition (iii) is condition (iii) of Theorem~\ref{thm:labeltest} with $v=u$. For a family of points $p\in\PP^1(\QQ)^{\mathsf M}$, the solution group acts on $\PP^1(\QQ)^{\mathsf M}$ by $g\cdot p=(g_\mu(p_\mu))_\mu$.

\begin{corollary}\label{cor:orbit}
Let $\mathfrak S$ be a system, $u\in\mathbb G^{\cE}$ fixed, and $p,q\in\PP^1(\QQ)^{\mathsf M}$. For every field $k$ of characteristic zero,
\[
X(u,p)\otimes_\QQ k\cong X(u,q)\otimes_\QQ k\iff q\in\mathrm{Sol}(\mathfrak S,u)\cdot p .
\]
In particular the left-hand side does not depend on $k$.
\end{corollary}

\begin{proof}
This is Theorem~\ref{thm:labeltest} with $v=u$: conditions (i)--(iii) there say $g\in\mathrm{Sol}(\mathfrak S,u)$ and (iv) says $q=g\cdot p$. Note that $X(u,p)\otimes_\QQ k$ is $X(u,p)$ for the parameter $(u,p)$ regarded over $k$, so (a) of Theorem~\ref{thm:labeltest} applies over $\bar k$ and (c) involves only rational data.
\end{proof}

\subsection{Realisable relations}

\begin{definition}\label{def:realisable}
A subset $\rho\subseteq\mathbb G\times\mathbb G$ is \emph{realisable} if there are a system $\mathfrak S$ without point labels, edge parameters $u\in\mathbb G^{\cE}$ and labels $\lambda,\lambda'\in\Lab$ (not necessarily distinct) with
\[
\rho=\{(g_\lambda,g_{\lambda'}):\ g\in\mathrm{Sol}(\mathfrak S,u)\}.
\]
We call $\lambda$ the \emph{input} and $\lambda'$ the \emph{output} of the realisation. A subset $\sigma\subseteq\mathbb G$ is realisable if $\sigma=\{g_\lambda:g\in\mathrm{Sol}(\mathfrak S,u)\}$ for some $\mathfrak S,u,\lambda$. The \emph{cost} of a realisation is the number $m$ of vertices of $\mathfrak S$.
\end{definition}

Every realisable relation is a subgroup of $\mathbb G\times\mathbb G$, being a homomorphic image of a solution group. For relations $\rho,\sigma\subseteq\mathbb G\times\mathbb G$ write
\[
\rho^{\vee}=\{(h,g):(g,h)\in\rho\},\qquad
\rho;\sigma=\{(g,h):\exists k\ (g,k)\in\rho,\ (k,h)\in\sigma\},
\]
and for $c\in\mathbb G$ let $\gamma_c=\{(g,cgc^{-1}):g\in\mathbb G\}$. For subgroups $A\le\mathbb G$ write $\Delta_A=\{(g,g):g\in A\}$.

\begin{proposition}\label{prop:calculus}
Let $\rho,\sigma\subseteq\mathbb G\times\mathbb G$ be realisable at costs $m_\rho,m_\sigma$.
\begin{enumerate}
\item (Vertices.) For $A_1,B_1,A_2,B_2\in\mathbb G$ such that $A_j,B_j$ have no common fixed point on $\PP^1(\Qbar)$ ($j=1,2$), the group $\Gr(A_1,B_1;A_2,B_2)$ is realisable at cost $1$.
\item (Converse.) $\rho^\vee$ is realisable at cost $m_\rho$.
\item (Composition.) $\rho;\sigma$ is realisable at cost $m_\rho+m_\sigma$.
\item (Intersection.) $\rho\cap\sigma$ is realisable at cost $m_\rho+m_\sigma$.
\item (Pinning.) The sets $\{h:(1,h)\in\rho\}$ and $\{g:(g,h)\in\rho\text{ for some }h\}$ are realisable at cost $m_\rho$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Take the system consisting of the vertex $S$ of Corollary~\ref{cor:vertexexists}, no edges and no pins, with $\lambda=C$, $\lambda'=D$. Then $\mathrm{Sol}=H(S)$.

(2) Exchange $\lambda$ and $\lambda'$.

(3) Let $(\mathfrak S_1,u_1,\lambda_1,\lambda'_1)$ and $(\mathfrak S_2,u_2,\lambda_2,\lambda'_2)$ realise $\rho$ and $\sigma$. Form the disjoint union of the two systems and add one edge $e$ with $s(e)=\lambda'_1$, $t(e)=\lambda_2$ and $u_e=1$. A solution of the new system is a pair $(g^1,g^2)$ of solutions of the two systems with $g^2_{\lambda_2}=g^1_{\lambda'_1}$. Its image under $(\lambda_1,\lambda'_2)$ is a pair $(g^1_{\lambda_1},g^2_{\lambda'_2})$ with $(g^1_{\lambda_1},k)\in\rho$ and $(k,g^2_{\lambda'_2})\in\sigma$ for $k=g^1_{\lambda'_1}$; conversely every such pair lifts. So the realised relation is $\rho;\sigma$.

(4) As in (3), with two edges $\lambda_1\to\lambda_2$ and $\lambda'_1\to\lambda'_2$, both with parameter $1$, and input $\lambda_1$, output $\lambda'_1$.

(5) Pinning: add $\lambda$ to the set of pinned labels and take $\lambda'$ as the only distinguished label for the first set; for the second, take $\lambda$ as the only distinguished label.
\end{proof}

Edges always join two labels, so conjugation by a fixed transformation is available only between two relations:

\begin{proposition}[Conjugated composition]\label{prop:conjcomp}
If $\rho$ and $\sigma$ are realisable at costs $m_\rho,m_\sigma$ and $c\in\mathbb G$, then $\rho;\gamma_c;\sigma$ is realisable at cost $m_\rho+m_\sigma$.
\end{proposition}
\begin{proof}
As in Proposition~\ref{prop:calculus}(3), with the parameter of the joining edge equal to $c$ instead of $1$; the edge condition then reads $g^2_{\lambda_2}=c\,g^1_{\lambda'_1}c^{-1}$.
\end{proof}

Proposition~\ref{prop:calculus} and Proposition~\ref{prop:conjcomp} are the only operations used below; we also use freely that the operations are compatible with the evident associativity, $(\rho;\sigma);\tau=\rho;(\sigma;\tau)$, and that $(\rho;\sigma)^\vee=\sigma^\vee;\rho^\vee$, $\gamma_c^\vee=\gamma_{c^{-1}}$.

\subsection{Graphs of homomorphisms}

For a subgroup $A\le\mathbb G$ and a homomorphism $\alpha\colon A\to\mathbb G$ write $\Gr(\alpha)=\{(g,\alpha(g)):g\in A\}$.

\begin{lemma}\label{lem:graphvertex}
Let $A=\langle A_1,B_1\rangle\le\mathbb G$ be free of rank two on $A_1,B_1$, and let $\alpha\colon A\to\mathbb G$ be a homomorphism such that $\alpha(A_1),\alpha(B_1)$ have no common fixed point on $\PP^1(\Qbar)$. Then $\Gr(\alpha)$ is realisable at cost $1$. This applies in particular if $\alpha$ is injective, and to the graph of every automorphism of $A$.
\end{lemma}

\begin{proof}
A subgroup of $\PGL_2(\Qbar)$ fixing a point of $\PP^1(\Qbar)$ is conjugate to a group of upper triangular matrices, hence solvable. Two elements of a nonabelian free group generate a nonabelian free group if they do not commute, and so do not have a common fixed point. If $A_1,B_1$ is a basis of $A$ then $\Gr(A_1,B_1;\alpha(A_1),\alpha(B_1))=\Gr(\alpha)$, because $w\mapsto w(A_1,B_1)$ is injective on the free group of words. Apply Proposition~\ref{prop:calculus}(1). If $\alpha$ is injective then $\alpha(A)$ is free of rank two and the elements $\alpha(A_1),\alpha(B_1)$ do not commute.
\end{proof}

\begin{lemma}\label{lem:composegraphs}
Let $\alpha_j\colon A_j\to\mathbb G$ be homomorphisms with graphs realisable at cost $m_j$ ($1\le j\le n$), and $c_1,\dots,c_{n-1}\in\mathbb G$. Then the relation
\[
\Gr(\alpha_1);\gamma_{c_1};\Gr(\alpha_2);\gamma_{c_2};\dots;\gamma_{c_{n-1}};\Gr(\alpha_n)
\]
is realisable at cost $\sum m_j$. It is the graph of the partial map obtained by applying $\alpha_1$, conjugating by $c_1$, applying $\alpha_2$, and so on, defined on the set of $g\in A_1$ for which every intermediate value lies in the domain of the next map.
\end{lemma}

\begin{proof}
Induction on $n$ using Proposition~\ref{prop:conjcomp}; a composite of graphs of partial maps is the graph of the composite partial map.
\end{proof}

\subsection{Equivalence relations of quotients}

\begin{definition}\label{def:EN}
Let $F\le\mathbb G$ be a subgroup and $N\trianglelefteq F$ a normal subgroup. Put
\[
E_N=F\times_{F/N}F=\{(g,h)\in F\times F:\ g^{-1}h\in N\}.
\]
\end{definition}

\begin{lemma}\label{lem:ENcompose}
For normal subgroups $N_1,N_2$ of $F$ we have $E_{N_1};E_{N_2}=E_{N_1N_2}$, and $\{h:(1,h)\in E_N\}=N$. If $F$ is generated by $f_1,\dots,f_k$ and $N$ is the normal closure of $\beta\in F$, then $E_N$ is the subgroup of $F\times F$ generated by $(f_1,f_1),\dots,(f_k,f_k)$ and $(1,\beta)$.
\end{lemma}

\begin{proof}
If $g^{-1}k\in N_1$ and $k^{-1}h\in N_2$ then $g^{-1}h=(g^{-1}k)(k^{-1}h)\in N_1N_2$. Conversely if $g^{-1}h=n_1n_2$ with $n_j\in N_j$, take $k=gn_1$. The product $N_1N_2$ is a normal subgroup. The second assertion is the definition. For the third, $E_N$ is a subgroup containing the listed elements because $N$ is normal. Conversely the subgroup $E'$ they generate contains the diagonal $\Delta_F$ and hence $(g,g)(1,\beta)(g,g)^{-1}=(1,g\beta g^{-1})$ for all $g\in F$; so $E'\supseteq\{1\}\times N$, and $(g,h)=(g,g)(1,g^{-1}h)\in E'$ whenever $g^{-1}h\in N$.
\end{proof}

\begin{corollary}\label{cor:Ncomposite}
If $E_{N_1},\dots,E_{N_r}$ are realisable at costs $m_1,\dots,m_r$, then $N_1N_2\cdots N_r$ is realisable at cost $\sum m_j$, as the set of values of the output label of $E_{N_1};\dots;E_{N_r}$ when the input label is pinned to $1$.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:ENcompose} and Proposition~\ref{prop:calculus}(3),(6).
\end{proof}

\begin{remark}\label{rem:onepass}
The product $N_1\cdots N_r$ of normal subgroups is their normal join, and every element of it is a product of exactly $r$ factors, one from each $N_j$. This is why a single fixed system suffices for a fixed finite set of relators, although a proof that a word is trivial in $F/N_1\cdots N_r$ may require unboundedly many conjugates of each relator: all the conjugates of one relator are absorbed into one element of $N_j$, which is a free variable of the system.
\end{remark}

\subsection{From realisable subgroups to isomorphism problems}

\begin{proposition}\label{prop:pointrealise}
Let $N\le\mathbb G$ be realisable at cost $m$ by $(\mathfrak S,u,\mu)$. Make $\mu$ a point label, $\mathsf M=\{\mu\}$. Then the family $p\mapsto X(u,p)$ over $\PP^1_\QQ$ is a smooth projective family with fibres of dimension $6m+2$, and for $p,q\in\PP^1(\QQ)$ and every field $k$ of characteristic zero
\[
X(u,p)_k\cong X(u,q)_k\iff q\in N\cdot p .
\]
\end{proposition}

\begin{proof}
Proposition~\ref{prop:familysmooth} and Corollary~\ref{cor:orbit}; the set of values $g_\mu$ of solutions is $N$ by assumption.
\end{proof}

\begin{proposition}\label{prop:edgerealise}
Let $\rho\subseteq\mathbb G\times\mathbb G$ be realisable at cost $m$ by $(\mathfrak S,u,\lambda,\lambda')$. Add one edge $e_0$ with $s(e_0)=\lambda$, $t(e_0)=\lambda'$ and a variable parameter $w\in\mathbb G$. Then the resulting family $w\mapsto X_w$ over $\PGL_2$ satisfies, for $w,w'\in\mathbb G$ and every field $k$ of characteristic zero,
\[
(X_w)_k\cong(X_{w'})_k\iff w'=hwg^{-1}\text{ for some }(g,h)\in\rho .
\]
\end{proposition}

\begin{proof}
Theorem~\ref{thm:labeltest}: the solutions of the system with the extra edge, where the old edges keep their parameters, are the $g\in\mathrm{Sol}(\mathfrak S,u)$ with $w'=g_{\lambda'}wg_\lambda^{-1}$.
\end{proof}

\begin{remark}\label{rem:pinnedsource}
In Proposition~\ref{prop:edgerealise} with $\rho=E_N$ and the input pinned, the relation becomes $w'\in Nw$, the coset relation; without the pin it would be $w'=g\,n\,w\,g^{-1}$ with $g\in F$, $n\in N$, which for $w,w'\in F$ is the conjugacy relation of $F/N$. The point-label version of Proposition~\ref{prop:pointrealise} needs one centre less: it uses the action of $N$ on a single point instead of on the graph of a transformation. Both lead to the same main theorem; we use points, which keep the parameter space equal to $\PP^1$.
\end{remark}
\section{Imposing relators on a free group of rank two}\label{s:groups}

In this section we realise, for every word $B$ in a certain subgroup, the equivalence relation of the quotient of a free group $F$ of rank two by the normal closure of $\psi(B)^{-1}B$, where $\psi$ is a fixed involution of $F$. All groups are explicit subgroups of $\mathbb G=\PGL_2(\QQ)$. Composition of maps is written from right to left, and $\rho;\sigma$ means ``first $\rho$, then $\sigma$''.

\subsection{The ambient free group}

Let
\[
a=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad b=\begin{pmatrix}1&0\\-2&1\end{pmatrix},\qquad s=\begin{pmatrix}0&2\\1&0\end{pmatrix},
\]
so that $s(t)=2/t$ and $s^2=1$ in $\mathbb G$. By Theorem~\ref{thm:sanov}, $\Gamma=\langle a,b\rangle\le\mathbb G$ is free on $a,b$. Let $L\le\Gamma$ be the kernel of the homomorphism $\Gamma\to\ZZ/2$ with $a\mapsto1$, $b\mapsto0$. By the Reidemeister--Schreier method with transversal $\{1,a\}$, $L$ is free on
\[
x=b,\qquad y=aba^{-1},\qquad z=a^2 .
\]
Let $F=\langle x,z\rangle$, a free factor of rank two of $L$. As matrices,
\[
x=\begin{pmatrix}1&0\\-2&1\end{pmatrix},\quad z=\begin{pmatrix}1&4\\0&1\end{pmatrix},\quad y=\begin{pmatrix}-3&8\\-2&5\end{pmatrix},\quad ab=\begin{pmatrix}-3&2\\-2&1\end{pmatrix}.
\]

\begin{lemma}\label{lem:autos}
The following substitutions define automorphisms of $\Gamma$ preserving $L$, with the stated restrictions to $L$ (unmentioned basis elements are fixed):
\begin{enumerate}
\item $V\colon a\mapsto a$, $b\mapsto a^2b$; on $L$: $V(x)=zx$, $V(y)=zy$, $V(z)=z$;
\item $I\colon a\mapsto a$, $b\mapsto b^{-1}$; on $L$: $I(x)=x^{-1}$, $I(y)=y^{-1}$, $I(z)=z$;
\item $J\colon a\mapsto a^{-1}$, $b\mapsto aba^{-1}$; on $L$: $J(x)=y$, $J(y)=x$, $J(z)=z^{-1}$.
\end{enumerate}
Moreover $sLs^{-1}=L$, and conjugation by $s$ induces the involutive automorphism $R$ of $L$ with
\[
R(x)=z^{-1},\qquad R(z)=x^{-1},\qquad R(y)=yzx .
\]
\end{lemma}

\begin{proof}
Each substitution is a Nielsen transformation of the basis $a,b$, hence an automorphism, and preserves the parity of the exponent sum of $a$, hence preserves $L$. For (1), $V(y)=a\,a^2b\,a^{-1}=a^2\cdot aba^{-1}=zy$. For (2), $I(y)=ab^{-1}a^{-1}=y^{-1}$. For (3), $J$ is the substitution $a\mapsto a^{-1}$, $b\mapsto b$ followed by conjugation by $a$; so $J(y)=a\,(a^{-1}ba)\,a^{-1}=x$ and $J(z)=a\,a^{-2}\,a^{-1}=a^{-2}$.

For $R$ we compute with integer matrices, using $s^{-1}=s$ in $\mathbb G$:
\[
sxs=\begin{pmatrix}2&-8\\0&2\end{pmatrix}=z^{-1},\qquad
szs=\begin{pmatrix}2&0\\4&2\end{pmatrix}=x^{-1},
\]
\[
sys=\begin{pmatrix}10&-8\\8&-6\end{pmatrix}=\begin{pmatrix}5&-4\\4&-3\end{pmatrix}=(ab)^2
\]
in $\mathbb G$, and $(ab)^2=aba^{-1}\cdot a^2\cdot b=yzx$. Hence conjugation by $s$ maps the basis $x,y,z$ of $L$ into $L$; its square is the identity, so it is an automorphism of $L$.
\end{proof}

\begin{lemma}\label{lem:freeat1}
The stabiliser of $1\in\PP^1(\QQ)$ in $\Gamma$ is the infinite cyclic group generated by $ab$, and $F\cap\Stab_\Gamma(1)=\{1\}$. Consequently $w\mapsto w(1)$ is injective on $F$.
\end{lemma}

\begin{proof}
Let $h=\begin{pmatrix}1&0\\1&1\end{pmatrix}$, so $h(\infty)=1$. The stabiliser of $\infty$ in $\PSL_2(\ZZ)$ consists of the translations $T^k$, $T=\begin{pmatrix}1&1\\0&1\end{pmatrix}$, so the stabiliser of $1$ consists of
\[
hT^kh^{-1}=\begin{pmatrix}1-k&k\\-k&1+k\end{pmatrix},\qquad k\in\ZZ .
\]
For $k=-2$ this is $\begin{pmatrix}3&-2\\2&-1\end{pmatrix}=-ab$. All elements of $\Gamma$ are represented by integer matrices congruent to the identity modulo two, since $a$ and $b$ are; for odd $k$ the off-diagonal entries of $hT^kh^{-1}$ are odd, and the same holds for $-hT^kh^{-1}$. Hence $\Stab_\Gamma(1)=\{hT^{2j}h^{-1}\}=\langle ab\rangle$. An element $(ab)^n$ with $n$ odd has odd exponent sum in $a$ and so is not in $L$. For $n=2j\ne0$ we have $(ab)^{2j}=(yzx)^j$, which in the basis $x,y,z$ of $L$ is a cyclically reduced word containing the letter $y$; it is not in the free factor $F=\langle x,z\rangle$. Finally if $w(1)=w'(1)$ for $w,w'\in F$ then $w'^{-1}w\in F\cap\Stab_\Gamma(1)$.
\end{proof}

\subsection{The retraction killing \texorpdfstring{$y$}{y}}

Let
\[
c=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad d=\begin{pmatrix}1&4\\0&1\end{pmatrix},
\]
so $c(t)=-1/t$, $d(t)=t+4$, and $c^2=1$ in $\mathbb G$. Let $\phi\colon\Gamma\to\mathbb G$ be the homomorphism with $\phi(a)=c$, $\phi(b)=d$, and let $K=\langle d,\,cdc\rangle$.

\begin{lemma}\label{lem:Kfree}
(1) $K$ is free on $d$ and $e=cdc$; in particular $\{ed,d\}$ is also a basis of $K$.
(2) $c\notin K$.
(3) $\phi(L)\subseteq K$, with $\phi(x)=d$, $\phi(y)=e$, $\phi(z)=1$, and $\phi^{-1}(K)=L$.
\end{lemma}

\begin{proof}
(1) We have $e=\begin{pmatrix}1&0\\-4&1\end{pmatrix}$, so $d^n(t)=t+4n$ and $e^n(t)=1/(1/t-4n)$. Let $\mathcal A=\{t\in\PP^1(\RR):\abs t>2\}$ and $\mathcal B=\{\abs t<2\}$. For $n\ne0$, $d^n(\mathcal B)\subseteq\mathcal A$, and for $t\in\mathcal A$, $\abs{1/t-4n}\ge4\abs n-\frac12>\frac12$, so $e^n(\mathcal A)\subseteq\mathcal B$. By the ping-pong lemma (Klein's criterion, see \cite{LS77}) no nonempty reduced word in $d,e$ is trivial.

(2) Every element of $K$ is represented by an integer matrix of determinant one congruent to the identity modulo $4$, as $d$ and $e$ are. If $c=g$ in $\mathbb G$ with $g$ such a matrix, then $c=\pm g$ as both have determinant one, and $c\not\equiv\pm I\pmod4$.

(3) $\phi(x)=d$, $\phi(y)=cdc^{-1}=e$, $\phi(z)=c^2=1$. Since $L$ has index two in $\Gamma$ with $\Gamma=L\cup aL$, and $\phi(aL)\subseteq cK$, which is disjoint from $K$ by (2), we get $\phi^{-1}(K)=L$.
\end{proof}

Let $\kappa\colon K\to F$ be the isomorphism with $\kappa(ed)=x$ and $\kappa(d)=z$, and define $q\colon L\to F$ by
\[
q=\kappa\circ\phi\circ R\circ J .
\]

\begin{lemma}\label{lem:q}
$q$ is the retraction of $L=F*\langle y\rangle$ onto $F$ which kills $y$: $q(x)=x$, $q(z)=z$, $q(y)=1$.
\end{lemma}

\begin{proof}
$q(y)=\kappa\phi R(x)=\kappa\phi(z^{-1})=1$; $q(x)=\kappa\phi R(y)=\kappa\phi(yzx)=\kappa(e\cdot1\cdot d)=x$; $q(z)=\kappa\phi R(z^{-1})=\kappa\phi(x)=\kappa(d)=z$.
\end{proof}

\begin{proposition}\label{prop:qgraph}
The graph $\Gr(q)=\{(g,q(g)):g\in L\}$ is realisable at cost $3$, namely as
\[
\Gr(q)=\Gr(J);\gamma_s;\Gr(\phi);\Gr(\kappa),
\]
where $\Gr(J)$ and $\Gr(\phi)$ are graphs of maps defined on $\Gamma$ and $\Gr(\kappa)$ is the graph of $\kappa$ on $K$.
\end{proposition}

\begin{proof}
The three graphs are realisable at cost one by Lemma~\ref{lem:graphvertex}: $J$ is an automorphism of the free group $\Gamma$; $\phi(a)=c$ and $\phi(b)=d$ have no common fixed point ($c$ fixes $\pm i$, $d$ fixes only $\infty$); and $\kappa$ is injective on the free group $K$ with basis $ed,d$. By Lemma~\ref{lem:composegraphs} the composite is the graph of $g\mapsto\kappa(\phi(sJ(g)s^{-1}))$ on the set of $g\in\Gamma$ with $h=sJ(g)s^{-1}\in\Gamma$ and $\phi(h)\in K$. If $g\in L$ then $J(g)\in L$ and $h=R(J(g))\in L$, and $\phi(h)\in K$ by Lemma~\ref{lem:Kfree}(3). Conversely, if $h\in\Gamma$ and $\phi(h)\in K$ then $h\in L$ by Lemma~\ref{lem:Kfree}(3), so $J(g)=R^{-1}(h)\in L$ and $g\in L$. On $L$ the map is $q$.
\end{proof}

The point of Proposition~\ref{prop:qgraph} is that the domain of the realised relation is exactly $L$, with no further test: the index-two condition is enforced by the membership of the intermediate value in the image group $K$. This matters because $\Gr(q)$ will also be used backwards.

\subsection{Shifting one basis element}

Let $U=RVR$ and $t=zx^{-1}yz\in L$. Then $x,z,t$ is a basis of $L$, obtained from $x,y,z$ by a Nielsen transformation.

\begin{lemma}\label{lem:U}
$U(x)=x$, $U(z)=zx$, $U(y)=x^{-1}yzx^{-1}z^{-1}$, and $U(t)=t$.
\end{lemma}

\begin{proof}
$U(x)=RV(z^{-1})=R(z^{-1})=x$; $U(z)=RV(x^{-1})=R(x^{-1}z^{-1})=zx$; $U(y)=RV(yzx)=R(zy\cdot z\cdot zx)=x^{-1}\cdot yzx\cdot x^{-1}x^{-1}z^{-1}$, which reduces to $x^{-1}yzx^{-1}z^{-1}$. Then $U(t)=zx\cdot x^{-1}\cdot x^{-1}yzx^{-1}z^{-1}\cdot zx=zx^{-1}yz=t$.
\end{proof}

Let $D\colon F\to F$ be the endomorphism with
\[
D(x)=zx^{-1}z^{-1},\qquad D(z)=zx^{-1}z^{-1}xz^{-1},
\]
and for $B\in F$ let $M_B$ be the automorphism of $L$ with
\[
M_B(x)=x,\qquad M_B(z)=z,\qquad M_B(t)=D(B)^{-1}\,t\,B .
\]
It is an automorphism because it is a product of Nielsen transformations of the basis $x,z,t$.

\begin{lemma}\label{lem:MB}
(1) $B\mapsto M_B$ is a homomorphism $F\to\Aut(L)$.
(2) $U\circ D=D\circ U$ on $F$, and $U\circ M_B\circ U^{-1}=M_{U(B)}$ for $B\in F$.
(3) Let $B_0=x^{-1}z^{-1}x^{-1}z$. Then $U\circ I\circ U\circ I=M_{B_0}$.
\end{lemma}

\begin{proof}
(1) $M_B(M_C(t))=M_B(D(C)^{-1}tC)=D(C)^{-1}D(B)^{-1}tBC=D(BC)^{-1}t\,BC$, since $M_B$ fixes $F$ pointwise.

(2) On $x$: $UD(x)=zx\cdot x^{-1}\cdot x^{-1}z^{-1}=zx^{-1}z^{-1}=DU(x)$. On $z$: $DU(z)=D(z)D(x)=zx^{-1}z^{-1}xz^{-1}\cdot zx^{-1}z^{-1}=zx^{-1}z^{-2}$ and $UD(z)=zx\cdot x^{-1}\cdot x^{-1}z^{-1}\cdot x\cdot x^{-1}z^{-1}=zx^{-1}z^{-2}$. Since $U$ preserves $F$ and fixes $t$ (Lemma~\ref{lem:U}), $UM_BU^{-1}$ fixes $x,z$ (as $U^{-1}(F)=F$ is fixed by $M_B$) and maps $t$ to $U(D(B)^{-1}tB)=D(U(B))^{-1}t\,U(B)$.

(3) Both sides fix $x$ and $z$: $UIUI(x)=UIU(x^{-1})=UI(x^{-1})=U(x)=x$ and $UIUI(z)=UIU(z)=UI(zx)=U(zx^{-1})=zx\cdot x^{-1}=z$. On $y$: $I(y)=y^{-1}$; $U(y^{-1})=zxz^{-1}y^{-1}x$; $I$ of this is $zx^{-1}z^{-1}yx^{-1}$; applying $U$ gives
\[
zx\cdot x^{-1}\cdot x^{-1}z^{-1}\cdot x^{-1}yzx^{-1}z^{-1}\cdot x^{-1}=k\,y\,k,\qquad k=zx^{-1}z^{-1}x^{-1}.
\]
Since $y=xz^{-1}tz^{-1}$, we get $UIUI(t)=zx^{-1}\,kyk\,z=(zx^{-1}kxz^{-1})\,t\,(z^{-1}kz)$. Here $z^{-1}kz=x^{-1}z^{-1}x^{-1}z=B_0$, and $zx^{-1}kxz^{-1}=zx^{-1}zx^{-1}z^{-2}$. On the other hand
\[
\begin{aligned}
D(B_0)&=D(x)^{-1}D(z)^{-1}D(x)^{-1}D(z)\\
&=zxz^{-1}\cdot zx^{-1}zxz^{-1}\cdot zxz^{-1}\cdot zx^{-1}z^{-1}xz^{-1}=z^2xz^{-1}xz^{-1},
\end{aligned}
\]
whose inverse is $zx^{-1}zx^{-1}z^{-2}$.
\end{proof}

\subsection{The allowed relators}

Put
\[
X=x^{-1},\qquad Y=z^{-1}x^{-1}z,\qquad P=\langle X,Y\rangle\le F,
\]
and let $\chi\colon P\to\ZZ$ be the homomorphism with $\chi(X)=1$, $\chi(Y)=-1$; $P$ is free on $X,Y$, being the subgroup of the HNN presentation $F=\langle X,Y,z\mid z^{-1}Xz=Y\rangle$ generated by the base (Lemma~\ref{lem:hnnquotient}). Let $\psi$ be the automorphism of $F$ with
\[
\psi(x)=z^{-1}x^{-1}z,\qquad\psi(z)=z^{-1}.
\]
Then $\psi^2=1$, $\psi(X)=Y^{-1}$, $\psi(Y)=X^{-1}$, so $\psi(P)=P$ and $\chi\circ\psi=\chi$. Note $B_0=XY$ and $U(B_0)=x^{-1}B_0x=XB_0X^{-1}$; more generally $U^h(B_0)=X^hB_0X^{-h}$ for $h\in\ZZ$, as $U(x)=x$.

\begin{lemma}\label{lem:kerchi}
$\ker\chi$ is the subgroup of $P$ generated by the elements $X^hB_0X^{-h}$, $h\in\ZZ$. More precisely, if $B\in\ker\chi$ is given as a reduced word in $X^{\pm1},Y^{\pm1}$ with $n_X$ letters $X^{\pm1}$ and $n_Y$ letters $Y^{\pm1}$, then
\[
B=\prod_{k=1}^{n_Y}X^{h_k}B_0^{\eps_k}X^{-h_k}\qquad(\eps_k=\pm1)
\]
with $\abs{h_1}+\sum_{k=1}^{n_Y-1}\abs{h_{k+1}-h_k}+\abs{h_{n_Y}}\le n_X+n_Y$.
\end{lemma}

\begin{proof}
Substitute $Y=X^{-1}B_0$ and $Y^{-1}=B_0^{-1}X$ in the word $B$; this gives a word in $X^{\pm1}$ and $B_0^{\pm1}$ with $n_X+n_Y$ letters $X^{\pm1}$ and $n_Y$ letters $B_0^{\pm1}$. Let $h_k$ be the exponent sum of $X$ in the prefix preceding the $k$-th letter $B_0^{\eps_k}$. Since $\chi(B_0)=0$ and $\chi(X)=1$, the total exponent sum of $X$ is $\chi(B)=0$, and the word equals the displayed product. The bound holds because $h_{k+1}-h_k$ is the exponent sum of the $X$-letters between the $k$-th and $(k+1)$-st letter $B_0^{\pm1}$, and similarly at the ends. The elements $X^hB_0X^{-h}$ lie in $\ker\chi$, so they generate it.
\end{proof}

\begin{proposition}\label{prop:MBreal}
Let $B\in\ker\chi$ be given as a word with $n_X$ letters $X^{\pm1}$ and $n_Y$ letters $Y^{\pm1}$. Then $M_B$ can be written as a composite
\[
M_B=\alpha_n\circ R^{\delta_{n-1}}\circ\alpha_{n-1}\circ\dots\circ R^{\delta_1}\circ\alpha_1\circ R^{\delta_0},\qquad\alpha_j\in\{V,V^{-1},I\},\ \delta_j\in\{0,1\},
\]
followed by a final factor $R^{\delta_n}$, with $n\le n_X+5n_Y$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:MB}, $M_{X^hB_0^{\pm1}X^{-h}}=U^hM_{B_0}^{\pm1}U^{-h}$, and by Lemma~\ref{lem:kerchi},
\[
M_B=U^{h_1}M_{B_0}^{\eps_1}U^{h_2-h_1}M_{B_0}^{\eps_2}\cdots M_{B_0}^{\eps_{n_Y}}U^{-h_{n_Y}} .
\]
Here $M_{B_0}=UIUI$ and $M_{B_0}^{-1}=IU^{-1}IU^{-1}$, each with two letters $I$ and two letters $U^{\pm1}$, and $U^{\pm1}=RV^{\pm1}R$. Replacing every $U^{\pm1}$ and cancelling $R^2=1$, we get a composite of $R$'s and of at most $(n_X+n_Y)+4n_Y$ letters from $\{V,V^{-1},I\}$.
\end{proof}

\subsection{The relator relation}

\begin{theorem}\label{thm:relator}
For $B\in\ker\chi$ as in Proposition~\ref{prop:MBreal}, let $N_B=\nc{\psi(B)^{-1}B}\trianglelefteq F$. Then $E_{N_B}=F\times_{F/N_B}F$ is realisable at cost at most $6+n_X+5n_Y$, with input and output labels whose values lie in $F$.
\end{theorem}

\begin{proof}
Let $\mu_B$ be the relation $\Gr(\alpha_1);\gamma_{s^{\delta_1}};\dots;\Gr(\alpha_n)$ given by Proposition~\ref{prop:MBreal}, with $\gamma_{s^{\delta_0}}$ in front and $\gamma_{s^{\delta_n}}$ at the end; each $\Gr(\alpha_j)$ is the graph of an automorphism of $\Gamma$ and is realisable at cost one (Lemma~\ref{lem:graphvertex}). Consider
\[
\rho=\Gr(q)^\vee;\gamma_{s^{\delta_0}};\Gr(\alpha_1);\dots;\Gr(\alpha_n);\gamma_{s^{\delta_n}};\Gr(q),
\]
which by Propositions~\ref{prop:calculus}, \ref{prop:conjcomp} and~\ref{prop:qgraph} is realisable at cost $3+n+3$. A pair $(h,h')$ lies in $\rho$ if and only if there are $g\in L$ with $q(g)=h$, and $g'\in L$ with $q(g')=h'$, such that $g'$ is obtained from $g$ by the successive maps; since $g\in L$ and all the maps preserve $L$, every intermediate value lies in $L\subseteq\Gamma$, so the chain is defined and $g'=M_B(g)$. Hence
\[
\rho=\{(q(g),\,q(M_B(g))):\ g\in L\}.
\]
The map $g\mapsto(q(g),q(M_B(g)))$ is a homomorphism $L\to F\times F$, so $\rho$ is the subgroup generated by the images of a basis of $L$. Let $r=zx^{-1}z=q(t)$ and $t'=r^{-1}t$; then $x,z,t'$ is a basis of $L$, with images $(x,x)$, $(z,z)$ and
\[
\bigl(q(t'),\,q(M_B(t'))\bigr)=\bigl(1,\ r^{-1}D(B)^{-1}r\,B\bigr),
\]
because $M_B(t')=r^{-1}D(B)^{-1}tB$ and $q(t)=r$. Now $r^{-1}D(g)r=\psi(g)$ for all $g\in F$, since both sides are homomorphisms in $g$ and
\[
\begin{aligned}
r^{-1}D(x)r&=z^{-1}xz^{-1}\cdot zx^{-1}z^{-1}\cdot zx^{-1}z=z^{-1}x^{-1}z,\\
r^{-1}D(z)r&=z^{-1}xz^{-1}\cdot zx^{-1}z^{-1}xz^{-1}\cdot zx^{-1}z=z^{-1}.
\end{aligned}
\]
So the third image is $(1,\psi(B)^{-1}B)$, and Lemma~\ref{lem:ENcompose} gives $\rho=E_{N_B}$.
\end{proof}

\begin{corollary}\label{cor:manyrelators}
Let $B_1,\dots,B_K\in\ker\chi$, with $n_X(B_k)$, $n_Y(B_k)$ as above, and $N=\nc{\psi(B_k)^{-1}B_k:1\le k\le K}\trianglelefteq F$. Then $N$ is realisable, as the set of values of an output label of a system in which an input label is pinned, at cost at most $\sum_k(6+n_X(B_k)+5n_Y(B_k))$; all labels of this system that are not internal to the factors $\Gr(q)$ and $\mu_{B_k}$ take values in $F$.
\end{corollary}

\begin{proof}
$N=N_{B_1}\cdots N_{B_K}$; apply Theorem~\ref{thm:relator} and Corollary~\ref{cor:Ncomposite}.
\end{proof}

\begin{remark}\label{rem:machinecheck}
All identities between words and matrices in this section are elementary. They were nevertheless checked mechanically, by a short program performing free reduction in the free groups on $a,b$ and on $x,y,z$ and exact integer matrix arithmetic in $\PGL_2(\QQ)$; no check failed. The endomorphism $D$ can be described as $(VU^{-1}V)^2$ restricted to $F$, which explains where it comes from: $VU^{-1}V$ maps $x,z$ to $z,zx^{-1}z^{-1}$; we do not need this description.
\end{remark}

\begin{remark}\label{rem:whyshape}
The calculus of Section~\ref{s:relations} only produces relations built from graphs of homomorphisms between two-generator subgroups, their converses and composites. Such relations are subgroups of $\mathbb G\times\mathbb G$, and the relation of a quotient $F/N$ arises as soon as one has a homomorphism $L\to F$ in two ways which agree on a subgroup mapping onto $F$. The automorphism $M_B$ is the mechanism providing the second homomorphism. Its form $t\mapsto D(B)^{-1}tB$ forces the relators to be of the shape $\psi(B)^{-1}B$; we show in the next section that this restriction costs nothing for undecidability.
\end{remark}
\section{Relators of the form \texorpdfstring{$\psi(B)^{-1}B$}{psi(B)\^{}-1 B} suffice}\label{s:universal}

By Corollary~\ref{cor:manyrelators} we can realise $N=\nc{\psi(B_k)^{-1}B_k}$ for any finite list $B_k\in\ker\chi$. In this section we choose the list so that $F/N$ has a universal word problem. The argument has two steps. First, a universal word problem is encoded in a presentation on a paired alphabet all of whose relations say that a word equals its image under the pairing involution. Second, such a presentation embeds into a quotient of $F$ of the required shape by a small cancellation substitution.

\subsection{Paired presentations}

\begin{definition}\label{def:paired}
A \emph{paired alphabet} is a finite set $\mathcal A=\{p,p':p\in\mathcal A_0\}$ of $2\abs{\mathcal A_0}$ letters with the involution $\iota$ exchanging $p$ and $p'$. We also write $\iota$ for the induced automorphism of the free group $F(\mathcal A)$. For a finite set $\mathcal W$ of words put
\[
G(\mathcal W)=\langle\mathcal A\mid w=\iota(w)\ (w\in\mathcal W)\rangle .
\]
\end{definition}

Since $\iota$ maps the relator $\iota(w)^{-1}w$ to its inverse, $\iota$ induces an involution of $G(\mathcal W)$, again denoted $\iota$, and every $w\in\mathcal W$ is fixed by it.

Fix the finite presentation $G=\langle s_1,\dots,s_d\mid R_1,\dots,R_l\rangle$ and the words $h_i$ of Theorem~\ref{thm:miller}; we may and do assume $d\ge1$. Let
\[
\mathcal A_0=\{a_1,\dots,a_d,\ b_0,\dots,b_d,\ v\},\qquad\abs{\mathcal A_0}=2d+2,
\]
and in $F(\mathcal A)$ put
\[
c_j=b'_jb_j^{-1}\ (0\le j\le d),\qquad m_i=a_i\,c_0\,c_i\ (1\le i\le d),\qquad \tau=v'v^{-1}.
\]
Let $\mathcal W_1$ consist of the words
\[
a_i\ (1\le i\le d),\qquad c_j\ (0\le j\le d),\qquad b_j^{-1}a_ib_j\ (1\le i\le d,\ 0\le j\le d),
\]
let $\mathcal W_2$ consist of the words $v^{-1}m_iv$ ($1\le i\le d$) and $v^{-1}R_j(a_1,\dots,a_d)v$ ($1\le j\le l$), and $\mathcal W=\mathcal W_1\cup\mathcal W_2$. Finally let
\[
u_i=h_i(a_1,\dots,a_d)\,\tau\,h_i(a_1,\dots,a_d)^{-1}\in F(\mathcal A).
\]

\begin{lemma}\label{lem:G1}
$G(\mathcal W_1)$ is the free product of the free group on $b_0,\dots,b_d$, the free group on $v,v'$, and
\[
D_0=\langle a_1,\dots,a_d,\,c_0,\dots,c_d\mid c_j^2,\ [a_i,c_j]\rangle=F(a_1,\dots,a_d)\times\mathop{\ast}_{j=0}^dC_2(c_j),
\]
embedded via the elements of the same names. The involution $\iota$ fixes $D_0$ pointwise.
\end{lemma}

\begin{proof}
Perform the Tietze transformations replacing the generators $b'_j$ by $c_j=b'_jb_j^{-1}$ and eliminating $a'_i$ by the relation $a_i=\iota(a_i)=a'_i$. The relation $c_j=\iota(c_j)=b_jb_j'^{-1}=c_j^{-1}$ becomes $c_j^2=1$. The relation $b_j^{-1}a_ib_j=\iota(b_j^{-1}a_ib_j)=b_j'^{-1}a'_ib'_j$ becomes $b_j^{-1}a_ib_j=b_j^{-1}c_j^{-1}a_ic_jb_j$, that is $[a_i,c_j]=1$. The generators $b_j$, $v$, $v'$ then occur in no relation. Finally $\iota(a_i)=a'_i=a_i$ and $\iota(c_j)=c_j^{-1}=c_j$ in $G(\mathcal W_1)$.
\end{proof}

\begin{lemma}\label{lem:Jmember}
Let $J\le D_0$ be the subgroup generated by $m_1,\dots,m_d$ and $R_1(a),\dots,R_l(a)$. For a word $u$ in $s_1^{\pm1},\dots,s_d^{\pm1}$, the element $u(a_1,\dots,a_d)$ of $D_0$ lies in $J$ if and only if $u=1$ in $G$.
\end{lemma}

\begin{proof}
Let $\mathcal C=\ast_{j=0}^dC_2(c_j)$ and let $\mathcal C^+\le\mathcal C$ be the kernel of the homomorphism to $\ZZ/2$ sending every $c_j$ to $1$. The elements $c_0c_i$, $1\le i\le d$, generate $\mathcal C^+$, since an even word $c_{j_1}c_{j_2}\cdots c_{j_{2r}}$ equals $\prod_k(c_{j_{2k-1}}c_0)(c_0c_{j_{2k}})$ and $c_jc_0=(c_0c_j)^{-1}$. The subgroup $\mathcal C^+$ has index two in $\mathcal C$ and is torsion free, because every element of finite order in a free product is conjugate into a factor (see \cite[Chapter~IV]{LS77}) and the factors meet $\mathcal C^+$ trivially; by the Kurosh subgroup theorem it is free, and comparing Euler characteristics, $\chi(\mathcal C^+)=2\chi(\mathcal C)=2\bigl(\tfrac{d+1}2-d\bigr)=1-d$, its rank is $d$. Free groups of finite rank are Hopfian, so $c_0c_1,\dots,c_0c_d$ is a basis of $\mathcal C^+$.

Let $\Phi$ be free on $s_1,\dots,s_d$. The isomorphism $F(a)\times\mathcal C^+\to\Phi\times\Phi$ with $a_i\mapsto(s_i,1)$ and $c_0c_i\mapsto(1,s_i)$ maps $m_i$ to $(s_i,s_i)$ and $R_j(a)$ to $(R_j,1)$. By Lemma~\ref{lem:mihailova}, it maps $J$ onto $\Phi\times_G\Phi$, and $u(a)\mapsto(u,1)$ lies there if and only if $u=1$ in $G$.
\end{proof}

\begin{proposition}\label{prop:paireduniversal}
For all $i,j$: $u_i=u_j$ in $G(\mathcal W)$ if and only if $h_i=h_j$ in $G$.
\end{proposition}

\begin{proof}
In $G(\mathcal W_1)$ we have $\iota(m)=m$ for $m=m_i$ and $m=R_j(a)$, by Lemma~\ref{lem:G1}. Hence the relation $v^{-1}mv=\iota(v^{-1}mv)=v'^{-1}\iota(m)v'$ is equivalent modulo $\mathcal W_1$ to $\tau m=m\tau$. After the Tietze transformation replacing $v'$ by $\tau=v'v^{-1}$, we find
\[
G(\mathcal W)\cong F(b_0,\dots,b_d)*F(v)*H,\qquad H=\langle D_0,\tau\mid\tau^{-1}m\tau=m\ (m\in J)\rangle,
\]
where it suffices to impose the relations for the generators of $J$. The group $H$ is the HNN extension of $D_0$ with associated subgroup $J$ and the identity isomorphism. Let $g=h_j(a)^{-1}h_i(a)\in D_0$. In $G(\mathcal W)$, $u_i=u_j$ if and only if $g\tau g^{-1}=\tau$, which holds in the free factor $H$ if and only if $g\in J$ by Corollary~\ref{cor:centraliser}, that is, by Lemma~\ref{lem:Jmember}, if and only if $h_j^{-1}h_i=1$ in $G$.
\end{proof}

\subsection{A small cancellation substitution}

Let $X,Y\in F$, $P=\langle X,Y\rangle$, $\chi$ and $\psi$ be as in Section~\ref{s:groups}. Recall that $\psi(X)=Y^{-1}$ and $\psi(Y)=X^{-1}$. Put $M=200(d+1)$ and enumerate $\mathcal A_0=\{p_0,\dots,p_{2d+1}\}$. For $0\le k\le 2d+1$ let
\[
I_k=\{M+100k,\,M+100k+1,\,\dots,\,M+100k+99\}\subseteq[M,2M-1],
\]
and define the positive words
\[
W_{p_k}=\prod_{n\in I_k}^{\nearrow}X^nY^n=X^{n_k}Y^{n_k}X^{n_k+1}Y^{n_k+1}\cdots X^{n_k+99}Y^{n_k+99},\qquad n_k=M+100k .
\]
Then $\psi(W_{p_k})=\prod^{\nearrow}_{n\in I_k}Y^{-n}X^{-n}$ is a negative word, and its inverse $\psi(W_{p_k})^{-1}=\prod^{\searrow}_{n\in I_k}X^nY^n$ is the positive word reading the same blocks in decreasing order. We have
\[
200M\le\abs{W_{p_k}}=\abs{\psi(W_{p_k})}=2\sum_{n\in I_k}n\le400M,\qquad\chi(W_{p_k})=\chi(\psi(W_{p_k}))=0 .
\]
Let $\theta\colon F(\mathcal A)\to P$ be the homomorphism with $\theta(p)=W_p$ and $\theta(p')=\psi(W_p)$.

\begin{lemma}\label{lem:thetaiota}
$\theta\circ\iota=\psi\circ\theta$, and $\theta(F(\mathcal A))\subseteq\ker\chi$.
\end{lemma}

\begin{proof}
On generators: $\theta(\iota(p))=\psi(W_p)=\psi(\theta(p))$ and $\theta(\iota(p'))=W_p=\psi^2(W_p)=\psi(\theta(p'))$. The second statement holds because $\chi$ kills all $W_p$ and $\psi(W_p)$.
\end{proof}

\begin{lemma}\label{lem:C112}
The $4d+4$ words $W_p$, $\psi(W_p)$ ($p\in\mathcal A_0$) are cyclically reduced and satisfy the condition $C(1/12)$ of Section~\ref{ss:smallcanc}. More precisely, every reduced word occurring as a cyclic subword of two of them, or twice in one of them, or occurring in one and with its inverse in another, has length less than $16M$.
\end{lemma}

\begin{proof}
The words are positive or negative, hence cyclically reduced. A word which is a subword of a positive word and of a negative word is empty; so, replacing a word by its inverse where necessary, it suffices to consider a reduced word $u$ with two different occurrences as a cyclic subword in the positive cyclic words
\[
\mathcal P=\{W_p,\ \psi(W_p)^{-1}:\ p\in\mathcal A_0\},
\]
where ``different'' means in different words or at different positions of one word. Each positive cyclic word in $\mathcal P$ is a cyclic sequence of maximal runs, alternately $X^n$ and $Y^n$ with $n\in I_k$ for the relevant $k$, and every exponent $n\in I_k$ occurs exactly once as an $X$-run and once as a $Y$-run of each of the two words of index $k$; run boundaries are also present across the cyclic wrap, where a $Y$-run is followed by an $X$-run.

Suppose $\abs u\ge16M$. Write $u$ as a sequence of maximal runs $r_0r_1\cdots r_{e+1}$, where $r_0$ and $r_{e+1}$ may be proper parts of runs of the ambient word but $r_1,\dots,r_e$ are full runs of every word in which $u$ occurs (their two neighbours inside $u$ carry the other letter). All runs have length at most $2M$, so $e\cdot2M\ge\abs u-4M\ge12M$ and $e\ge6$. Among six consecutive full runs there are two consecutive full $X$-runs $X^n$ and $X^{n'}$, separated by one $Y$-run. The exponent $n$ determines the interval $I_k$ containing it, hence $k$. In $W_{p_k}$ the next $X$-run after $X^n$ is $X^{n+1}$, or $X^{n_k}$ if $n=n_k+99$; in $\psi(W_{p_k})^{-1}$ it is $X^{n-1}$, or $X^{n_k+99}$ if $n=n_k$. As $n'-n\in\{1,-99\}$ in the first case and $n'-n\in\{-1,99\}$ in the second, the pair $(n,n')$ determines which of the two words contains $u$. Finally the run $X^n$ occurs exactly once in that word, which determines the position of $u$. Hence the two occurrences coincide, a contradiction.

Since every word has length at least $200M$ and $16M<200M/12$, the condition $C(1/12)$ holds.
\end{proof}

\begin{remark}\label{rem:piecescomputed}
The bound $16M$ is far from sharp. For instance, for $M=199$, two intervals of length $100$ and the four corresponding words, a direct computation of all pieces with a suffix array gives a longest piece of length $1586$, about $8M$, against the bound $16M=3184$ of Lemma~\ref{lem:C112} and the threshold $200M/12>3316$. Similar computations with other interval lengths between $40$ and $100$ also gave pieces of length well below the threshold.
\end{remark}

\begin{theorem}\label{thm:embedQ}
Let $\mathcal W$ be any finite set of words in $F(\mathcal A)$. Put $B_w=\theta(w)\in\ker\chi$ for $w\in\mathcal W$ and $N_{\mathcal W}=\nc{\psi(B_w)^{-1}B_w:w\in\mathcal W}\trianglelefteq F$. Then $\theta$ induces an injective homomorphism
\[
G(\mathcal W)\longrightarrow F/N_{\mathcal W}.
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:thetaiota}, $\theta(\iota(w)^{-1}w)=\psi(B_w)^{-1}B_w$, and these elements lie in $\ker\chi$. By Lemma~\ref{lem:C112} and Theorem~\ref{thm:cep}, $\theta$ induces an injective homomorphism from $G(\mathcal W)=\langle\mathcal A\mid\iota(w)^{-1}w\rangle$ to $P/\nc{\psi(B_w)^{-1}B_w}_P$. By Lemma~\ref{lem:hnnquotient}, applied with $F=\langle P,z\mid z^{-1}Xz=Y\rangle$ (which is the free group on $x=X^{-1}$ and $z$, since $Y=z^{-1}x^{-1}z$), the natural map from this group to $F/N_{\mathcal W}$ is injective.
\end{proof}

\subsection{The universal quotient}

\begin{theorem}\label{thm:univQ}
Let $\mathcal W$ be the set of words of the paired presentation above, $B_w=\theta(w)$, $N=N_{\mathcal W}$, $Q=F/N$ and $\omega_i=\theta(u_i)\in F$. Then for all $i,j$
\[
\omega_i\equiv\omega_j\pmod N\iff h_i=h_j\text{ in }G .
\]
Consequently the relation $\omega_i^{-1}\omega_j\in N$ is a universal ceer, there is $i_0$ such that $\{i:\omega_i^{-1}\omega_{i_0}\in N\}$ is c.e.-complete, and the word problem of $Q$ is c.e.-complete. The group $Q$ is finitely presented on two generators, with $\abs{\mathcal W}=d^2+4d+1+l$ relators.
\end{theorem}

\begin{proof}
Combine Proposition~\ref{prop:paireduniversal} and Theorem~\ref{thm:embedQ}; the relation $i\mathrel{E_G}j$ is a universal ceer by Theorem~\ref{thm:miller}, and the relation on $F$ given by congruence modulo $N$ is c.e., $N$ being the normal closure of finitely many elements. Lemma~\ref{lem:completeclass} gives the c.e.-complete class and shows that the word problem of $Q$ is c.e.-complete: $i\mapsto\omega_i\omega_{i_0}^{-1}$ reduces a c.e.-complete set to it. The count of relators: $d$ words $a_i$, $d+1$ words $c_j$, $d(d+1)$ words $b_j^{-1}a_ib_j$, $d$ words $v^{-1}m_iv$ and $l$ words $v^{-1}R_jv$.
\end{proof}

\begin{remark}\label{rem:wordlengths}
For later use we record the lengths. The total length of the words in $\mathcal W$, as words in $\mathcal A^{\pm1}$, is
\[
d\cdot1+(d+1)\cdot2+d(d+1)\cdot3+d\cdot7+\sum_{j=1}^l(\abs{R_j}+2)=3d^2+13d+2+\rho+2l,\qquad\rho=\sum_j\abs{R_j},
\]
since $m_i=a_ib'_0b_0^{-1}b'_ib_i^{-1}$ has length $5$. Each $B_w=\theta(w)$ is a word in $X^{\pm1},Y^{\pm1}$ of length at most $400M\abs w$, with equally many $X$- and $Y$-letters.
\end{remark}

\begin{remark}\label{rem:whypairs}
The relations of a paired presentation are not arbitrary: they say that certain words are fixed by an involution of the free group. Yet Proposition~\ref{prop:paireduniversal} shows that a universal word problem is reached. The construction uses three devices. Pairs whose relation identifies the two letters ($a_i=a'_i$) provide free letters fixed by $\iota$; pairs whose relation is $c_j=\iota(c_j)$ turn the quotient $c_j=b'_jb_j^{-1}$ into an involution, and the free product of these involutions contains a free group; and conjugating a fixed word $m$ by the letter $v$ turns ``$v^{-1}mv$ is fixed'' into ``$m$ commutes with $\tau=v'v^{-1}$''. The last device converts membership in Mihailova's fibre product into a word problem, by Britton's lemma; this is the classical route from Mihailova's undecidable membership problem to undecidable word problems in HNN extensions \cite{Mil92}.
\end{remark}
\section{Proofs of the main theorems}\label{s:main}

\subsection{The universal system}\label{ss:universalsystem}

Fix, once and for all, the finite presentation $G$ and words $h_i$ of Theorem~\ref{thm:miller}, the paired presentation $\mathcal W$ and the words $B_w=\theta(w)\in\ker\chi$ of Section~\ref{s:universal}, and let $N=\nc{\psi(B_w)^{-1}B_w:w\in\mathcal W}\trianglelefteq F$ as in Theorem~\ref{thm:univQ}.

By Corollary~\ref{cor:manyrelators} there are a system $\mathfrak S_0$ without point labels, with $m$ vertices, edge parameters $u^0\in\{1,s\}^{\cE}$, a pinned label $\lambda_{\mathrm{in}}$ and a label $\mu$ such that
\[
\{g_\mu:\ g\in\mathrm{Sol}(\mathfrak S_0,u^0)\}=N .
\]
Concretely, $\mathfrak S_0$ is the disjoint union of the systems realising $E_{N_{B_w}}$ for $w\in\mathcal W$, chained by identity edges, and each of these is a chain of $\Gr(q)^\vee$, of graphs $\Gr(V^{\pm1})$ and $\Gr(I)$ joined by edges with parameter $1$ or $s$, and of $\Gr(q)$. The vertices of $\mathfrak S_0$ are the surfaces of Corollary~\ref{cor:vertexexists} for the following quadruples $(A_1,B_1;A_2,B_2)$, each used many times:
\[
(a,b;\,J(a),J(b)),\quad(a,b;\,c,d),\quad(ed,d;\,x,z),\quad(a,b;\,V(a),V(b)),\quad(a,b;\,I(a),I(b)).
\]
Since the label groups depend only on the quadruple, we may use the same surface for all vertices of one type, so only five K3 surfaces $S^{(1)},\dots,S^{(5)}$ have to be chosen. Their existence is guaranteed by Theorem~\ref{thm:K3}; the choice is a matter of fixing finitely many constants and does not depend on any input of a decision problem (Remark~\ref{rem:existential}). The label $\mu$ is the output label of the last factor $\Gr(q)$; it is the curve $D$ of a vertex of type $(ed,d;x,z)$, whose label values lie in $F$.

Let $\mathfrak S$ be $\mathfrak S_0$ with $\mu$ declared a point label, and let
\[
\pi\colon\cX\to\PP^1_\QQ,\qquad X_p=X(u^0,p),
\]
be the family of Proposition~\ref{prop:pointrealise}. Thus $X_p$ is obtained from $Z=\prod_{i=1}^mS_i^3\times T$ by blowing up the fixed centres of $\mathfrak S_0$ at their levels, then the point centre $\{y_{(i(\mu),1)}=e_\mu(p)\}$ at a further level, and finally the quadrics $Q_i$.

\subsection{Proof of Theorem~\ref{thm:A}}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The morphism $\pi$ is smooth and projective with geometrically integral fibres by Proposition~\ref{prop:familysmooth}.

(1) By Proposition~\ref{prop:pointrealise}, for every field $k$ of characteristic zero, $X_p\otimes k\cong X_q\otimes k$ if and only if $q\in N\cdot p$. The right-hand side does not involve $k$.

(2) The relation $p\sim q\iff q\in N\cdot p$ is a ceer on $\PP^1(\QQ)$, since $N$ is the normal closure of finitely many explicit elements of $F\le\PGL_2(\QQ)$, so the set $N$ is computably enumerable and the action is computable. (Alternatively, use Lemma~\ref{lem:ceupper}.) For $i\in\NN$ put $p_i=\omega_i(1)\in\PP^1(\QQ)$, with $\omega_i$ as in Theorem~\ref{thm:univQ}; this is computable from $i$. If $p_j=n(p_i)$ with $n\in N$, then $\omega_j^{-1}n\omega_i\in F\cap\Stab_\Gamma(1)=\{1\}$ by Lemma~\ref{lem:freeat1}, so $\omega_j\omega_i^{-1}=n\in N$; conversely if $\omega_j\omega_i^{-1}\in N$ then $p_j\in N\cdot p_i$. As $N$ is normal, $\omega_j\omega_i^{-1}\in N\iff\omega_i^{-1}\omega_j\in N$, so
\[
p_i\sim p_j\iff\omega_i\equiv\omega_j\pmod N\iff h_i=h_j\text{ in }G .
\]
By Theorem~\ref{thm:miller} and Lemma~\ref{lem:transfer}, $\sim$ is a universal ceer.

(3) Take $p_0=1$. The set $\{p:p\sim1\}=N\cdot1$ is c.e. For a word $\omega\in F$, Lemma~\ref{lem:freeat1} gives $\omega(1)\in N\cdot1\iff\omega\in N$, so $\omega\mapsto\omega(1)$ reduces the word problem of $Q=F/N$, which is c.e.-complete by Theorem~\ref{thm:univQ}, to $\{p:X_p\cong X_1\}$.

(4) By Proposition~\ref{prop:topology} the complex fibres are simply connected, of Kodaira dimension $0$ and mutually diffeomorphic, and each is birational to $Z_\CC$. The statement on the Grothendieck ring and on Chow motives is Proposition~\ref{prop:motives} below.
\end{proof}

\begin{proposition}\label{prop:motives}
For $p,q\in\PP^1(\QQ)$, $[X_p]=[X_q]$ in $K_0(\mathrm{Var}_\QQ)$, and the Chow motives of $X_p$ and $X_q$ with rational coefficients are isomorphic. In particular their rational Hodge structures, their $\ell$-adic cohomology as Galois representations, and their Chow groups with rational coefficients are isomorphic.
\end{proposition}

\begin{proof}
Let $M$ be a smooth projective variety, $W\subset M$ a smooth closed subvariety of pure codimension $c\ge2$ and $E=\PP(N_{W/M})$ the exceptional divisor of $\Bl_WM$. Since $\Bl_WM\setminus E\cong M\setminus W$ and $E\to W$ is a Zariski locally trivial $\PP^{c-1}$-bundle,
\[
[\Bl_WM]=[M]-[W]+[W][\PP^{c-1}]\quad\text{in }K_0(\mathrm{Var}_\QQ),
\]
see \cite[\S3]{Bit04}; and by Manin's blowup formula \cite{Man68} the Chow motive is
\[
h(\Bl_WM)\cong h(M)\oplus\bigoplus_{j=1}^{c-1}h(W)\otimes\mathbb L^{j}.
\]
Now $X_p$ is obtained from $Z$ by blowing up the disjoint union of the fixed centres, the point centre $W^{\mathrm{pt}}(p)$, and then the quadric $Q$, which lies over the diagonal centres and does not depend on $p$. The centre $W^{\mathrm{pt}}(p)$ is isomorphic over $\QQ$ to the product of the K3 factors other than the copy $(i(\mu),1)$, for every $p\in\PP^1(\QQ)$, and has codimension two. So the three formulas above, applied twice, give the same answer for $p$ and $q$. The cohomological realisations factor through Chow motives.
\end{proof}

\subsection{Proof of Corollary~\ref{cor:B}}

\begin{proof}[Proof of Corollary~\ref{cor:B}]
By Proposition~\ref{prop:familysmooth}, homogeneous equations with rational coefficients for $X_p$ are computable from $p$. For $k=\QQ$ the isomorphism relation on presentations is c.e.\ by Lemma~\ref{lem:ceupper}; for $k\in\{\Qbar,\CC\}$ and varieties with rational (or algebraic) coefficients, isomorphism over $\CC$ is equivalent to isomorphism over $\Qbar$, which is c.e., by the same lemma. By Theorem~\ref{thm:A}(1), on our family all three relations coincide with $\sim$, which is a universal ceer; a universal ceer is not decidable, and the restriction to a computable family of presentations is a computable reduction. The statement on a fixed variety is Theorem~\ref{thm:A}(3).

Let $R$ be a nonzero commutative $\QQ$-algebra. If $p\sim q$, an isomorphism $X_p\cong X_q$ over $\QQ$ base changes to $R$. Conversely let $X_p\otimes_\QQ R\cong X_q\otimes_\QQ R$ as $R$-schemes. Choose a maximal ideal $\mathfrak m\subset R$; its residue field $k$ has characteristic zero, and base change along $R\to k$ gives $X_p\otimes k\cong X_q\otimes k$, so $p\sim q$ by Theorem~\ref{thm:A}(1). Thus on the family $(X_p\otimes_\QQ R)_p$ the isomorphism relation over $R$ is the universal ceer $\sim$, and no algorithm decides it.
\end{proof}

\subsection{A family over \texorpdfstring{$\PGL_2$}{PGL2} with one moving graph}

The point label can be replaced by a graph centre with a variable transformation, which gives a family over the group variety $\PGL_{2,\QQ}$; this is closer to the shape of the equations in Theorem~\ref{thm:labeltest}.

\begin{theorem}\label{thm:PGLvariant}
There is a smooth projective morphism $\cX'\to\PGL_{2,\QQ}$ with geometrically integral fibres $X'_w$ such that for $w,w'\in\PGL_2(\QQ)$ and every field $k$ of characteristic zero,
\[
X'_w\otimes k\cong X'_{w'}\otimes k\iff w'\in Nw .
\]
In particular $w\mapsto X'_w$ restricted to $F$ realises the word problem of $Q$, and for $\omega\in F$ we have $X'_\omega\cong X'_1$ if and only if $\omega\in N$.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{prop:edgerealise} to the relation $\rho=\{(1,h):h\in N\}$, which is realised by $\mathfrak S_0$ with input $\lambda_{\mathrm{in}}$ (pinned) and output $\mu$, adding one edge from $\lambda_{\mathrm{in}}$ to $\mu$ with variable parameter $w$. The resulting condition is $w'=hw\cdot1^{-1}$ with $h\in N$.
\end{proof}

\begin{remark}\label{rem:pinessential}
The pin is essential in Theorem~\ref{thm:PGLvariant}. Without it, the input label of $E_N$ ranges over $F$ and the condition becomes $w'=gnwg^{-1}$ with $g\in F$ and $n\in N$; on $F$ this is conjugacy in $Q$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:fixed}}

Let $W=X(u^0,\emptyset)$ be the variety of the system $\mathfrak S_0$, without point label. Choose a level $\theta_*\in T(\QQ)$ not used by $\mathfrak S_0$. Since $W\to Z$ is an isomorphism over $Y\times\{\theta_*\}$, we may regard $Y\times\{\theta_*\}$ as a closed subvariety of $W$. For $q\in\PP^1(\QQ)$ let
\[
Z_q=\{y_{(i(\mu),1)}=e_\mu(q)\}\times\{\theta_*\}\subset Y\times\{\theta_*\}\subset W,
\]
a product of K3 surfaces, and choose $w\in Z_1(\QQ)$ (the surfaces $S_i$ have rational points, for instance on $C_i$).

\begin{lemma}\label{lem:AutW}
Every automorphism $\Phi$ of $W_\CC$ is the lift of an automorphism $a=\prod_if_i^{\times3}\times\mathrm{id}_T$ of $Z_\CC$, where $g=(c_i^{-1}f_ic_i,d_i^{-1}f_id_i)_i$ is a solution in $\mathrm{Sol}(\mathfrak S_0,u^0)$; conversely every solution arises in this way. In particular every automorphism of $W_\CC$ is defined over $\QQ$, and $\Phi\mapsto g_\mu$ is a surjective homomorphism $\Aut(W_\CC)\to N$ with $\Phi(Z_q)=Z_{g_\mu(q)}$.
\end{lemma}

\begin{proof}
This is the proof of Theorem~\ref{thm:labeltest} for $(u,p)=(v,q)=(u^0,\emptyset)$: in the implication (a)$\Rightarrow$(c) the automorphism $a=\beta\Phi\beta^{-1}$ of $Z$ was shown to be of the stated form with $g$ a solution, and (c)$\Rightarrow$(b) constructs the lift over $\QQ$. The map $\Phi\mapsto a\mapsto f_{i(\mu)}\mapsto g_\mu$ is a homomorphism, and $a$ maps $Z_q$ onto $\{y_{(i(\mu),1)}=f_{i(\mu)}(e_\mu(q))\}\times\{\theta_*\}=Z_{g_\mu(q)}$ because $a$ acts trivially on $T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
$W$ is smooth, projective, geometrically integral, simply connected over $\CC$ and of Kodaira dimension zero by Propositions~\ref{prop:familysmooth} and~\ref{prop:topology}. By Lemma~\ref{lem:AutW}, every automorphism is defined over $\QQ$, and $g(w)\in Z_q$ for some $g\in\Aut(W_\CC)$ if and only if $q\in N\cdot1$; the set $N\cdot1$ is c.e.-complete by the proof of Theorem~\ref{thm:A}(3). Similarly $Z_p$ and $Z_q$ lie in one orbit if and only if $q\in N\cdot p$, a universal ceer by the proof of Theorem~\ref{thm:A}(2). The family $(Z_q)$ is computable: $Z_q$ is cut out in $W$ by explicit equations depending on $q$.

Suppose that $\Aut(W_\CC)$ is finitely generated. Then so is its image $N$ under the homomorphism of Lemma~\ref{lem:AutW}. The subgroup $N\trianglelefteq F$ is nontrivial, because $F/N$ has an undecidable word problem, so by Theorem~\ref{thm:fgnormal} it has finite index, and $F/N$ is finite; but finite groups have decidable word problems. (Alternatively, membership in a finitely generated subgroup of $F$ is decidable by Theorem~\ref{thm:gwp}, while membership in $N$ is not.) Hence $\Aut(W_\CC)$ is not finitely generated.
\end{proof}

\begin{remark}\label{rem:autdiscrete}
The automorphism group of $W_\CC$ is countable and discrete: $H^0(W,T_W)=0$, since $H^0(Z,T_Z)=0$ for a product of K3 surfaces and a vector field on $W$ pushes forward to a vector field on $Z$ off a set of codimension two. In contrast to the examples of Lesieutre \cite{Les18} and of Dinh and Oguiso \cite{DO19}, where the failure of finite generation of $\Aut$ comes from an infinite discrete group acting on cohomology in a non-finitely generated way, here $\Aut(W_\CC)$ surjects onto an infinitely generated normal subgroup of a free group, and the obstruction to finite generation is computability-theoretic: a finitely generated automorphism group would make Poonen's orbit problem decidable on this variety.
\end{remark}

\begin{remark}\label{rem:poonen}
Poonen \cite[Theorem~1.2]{Poo11} constructed a smooth projective variety $X$ over $\QQ$, a point $x\in X(\QQ)$ and a family of subvarieties for which the existence of an automorphism mapping $x$ into the subvariety is undecidable, by reducing Hilbert's tenth problem; his varieties have automorphism groups containing large arithmetic groups. Theorem~\ref{thm:fixed} gives an orbit problem of exactly c.e.-complete degree, on a simply connected variety of Kodaira dimension zero, with the moving subvarieties all isomorphic to one product of K3 surfaces, and by a purely group-theoretic reduction.
\end{remark}
\section{Kodaira dimension, degrees, dimension bounds and boundaries}\label{s:further}

\subsection{Every Kodaira dimension}

We use two cancellation lemmas. Recall the rigidity lemma \cite[\S4]{Mum70}: if $V$ is a complete variety, $U,U'$ are varieties, $f\colon V\times U\to U'$ is a morphism and $f(V\times\{u_0\})$ is a point for one $u_0\in U$, then $f$ factors through the projection to $U$.

\begin{lemma}\label{lem:cancelcurve}
Let $k$ be an algebraically closed field of characteristic zero, $X,X'$ smooth projective varieties over $k$ with $H^0(X,\Omega^1)=H^0(X',\Omega^1)=0$, and $C$ a product of smooth projective curves of positive genus. If $X\times C\cong X'\times C$ then $X\cong X'$.
\end{lemma}

\begin{proof}
Write $C=\Gamma_1\times\dots\times\Gamma_n$ and let $\Phi\colon X\times C\to X'\times C$ be an isomorphism. For $c\in C$ and $1\le j\le n$ consider the composite $X\cong X\times\{c\}\to C\to\Gamma_j\to\mathrm{Jac}(\Gamma_j)$, where the last map is an Abel--Jacobi embedding. A morphism from $X$ to an abelian variety is constant, because it pulls back the invariant one-forms to zero, so its differential vanishes and, in characteristic zero, it is constant on the connected variety $X$. As the Abel--Jacobi map of a curve of positive genus is injective, $\mathrm{pr}_C\circ\Phi$ is constant on $X\times\{c\}$. By the rigidity lemma, with $V=X$, there is a morphism $\psi\colon C\to C$ with $\mathrm{pr}_C\circ\Phi=\psi\circ\mathrm{pr}_C$; similarly $\mathrm{pr}_C\circ\Phi^{-1}=\psi'\circ\mathrm{pr}_C$, and $\psi'\psi=\mathrm{id}=\psi\psi'$. Hence $\Phi$ maps each fibre $X\times\{c\}$ isomorphically onto $X'\times\{\psi(c)\}$.
\end{proof}

\begin{lemma}\label{lem:uniruled}
Let $X$ be a smooth projective variety over $\CC$ with $H^0(X,\omega_X^{\otimes m})\ne0$ for some $m\ge1$. Then the set of points of $X$ lying on a rational curve is contained in a countable union of proper closed subsets of $X$.
\end{lemma}

\begin{proof}
Nonconstant morphisms $\PP^1\to X$ are parametrised by a scheme $\mathrm{Hom}^{\ne\mathrm{const}}(\PP^1,X)$ with countably many irreducible components $H_\alpha$, each quasi-projective \cite[Chapter~I, \S1]{Kol96}. The set of points on rational curves is the union of the images of the evaluation maps $\PP^1\times H_\alpha\to X$, so it suffices to show that none of them is dominant. If one were, then cutting $H_\alpha$ with general hyperplane sections we would find an irreducible variety $H'$ of dimension $\dim X-1$ and a dominant morphism $e\colon\PP^1\times H'\to X$; it is generically finite since the dimensions agree. Let $\tilde H$ be a resolution of a projective closure of $H'$, so that $e$ defines a dominant rational map $\PP^1\times\tilde H\dashrightarrow X$ between smooth projective varieties of the same dimension. A nonzero section of $\omega_X^{\otimes m}$ pulls back to a nonzero pluricanonical form on the domain of definition, whose complement has codimension at least two, and extends to a nonzero section of $\omega_{\PP^1\times\tilde H}^{\otimes m}$. Its restriction to a general fibre $\PP^1\times\{h\}$ is a section of $\omega_{\PP^1\times\tilde H}^{\otimes m}|_{\PP^1\times\{h\}}\cong\cO_{\PP^1}(-2m)$, hence zero, so the section vanishes on a dense set; a contradiction.
\end{proof}

\begin{lemma}\label{lem:cancelP1}
Let $X,X'$ be smooth projective varieties over $\CC$, each with a nonzero pluricanonical form. If $X\times\PP^1\cong X'\times\PP^1$ then $X\cong X'$.
\end{lemma}

\begin{proof}
Let $\Phi\colon X\times\PP^1\to X'\times\PP^1$ be an isomorphism and let $B'_\beta\subset X'$ ($\beta\in\NN$) be proper closed subsets containing all points of $X'$ on rational curves (Lemma~\ref{lem:uniruled}). The sets $\Phi^{-1}(B'_\beta\times\PP^1)$ are proper closed subsets of $X\times\PP^1$; since $\CC$ is uncountable, there is a point $(x_0,t_0)$ outside all of them. The image $\Phi(\{x_0\}\times\PP^1)$ is a rational curve through $\Phi(x_0,t_0)$, so its projection to $X'$ is a point or a rational curve through $\mathrm{pr}_{X'}\Phi(x_0,t_0)\notin\bigcup_\beta B'_\beta$; hence it is a point. By the rigidity lemma with $V=\PP^1$, $\mathrm{pr}_{X'}\circ\Phi=\psi\circ\mathrm{pr}_X$ for a morphism $\psi\colon X\to X'$. Symmetrically $\mathrm{pr}_X\circ\Phi^{-1}=\psi'\circ\mathrm{pr}_{X'}$, and then $\psi'\psi\,\mathrm{pr}_X=\psi'\,\mathrm{pr}_{X'}\Phi=\mathrm{pr}_X$, so $\psi'\psi=\mathrm{id}$; likewise $\psi\psi'=\mathrm{id}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kodaira}]
Recall that the Kodaira dimension of a smooth projective variety is $-\infty$ if all plurigenera $P_m=h^0(\omega^{\otimes m})$ vanish, and otherwise the smallest $\kappa$ with $P_m=O(m^\kappa)$ \cite{Uen75}. Let $\pi\colon\cX\to\PP^1_\QQ$ be the family of Theorem~\ref{thm:A}; its fibres have $P_m=1$ for all $m\ge1$ and $H^0(X_p,\Omega^1)=0$, because both are birational invariants (\cite[Theorem~II.8.19 and Exercise~II.8.8]{Har77}) and hold for products of K3 surfaces by the K\"unneth formula. For $\kappa=0$ there is nothing to prove.

For $\kappa=n\ge1$ let $\Gamma$ be the smooth projective curve of genus two over $\QQ$ with affine equation $v^2=u^5+1$, and consider $\cX\times\Gamma^n\to\PP^1_\QQ$. By the K\"unneth formula $H^0(X\times Y,\omega^{\otimes m})=H^0(X,\omega_X^{\otimes m})\otimes H^0(Y,\omega_Y^{\otimes m})$, so $P_m(X_p\times\Gamma^n)=P_m(\Gamma)^n$, which grows like $m^n$; thus $\kappa(X_p\times\Gamma^n)=n$. If $(X_p\times\Gamma^n)\otimes k\cong(X_q\times\Gamma^n)\otimes k$ for a field $k$ of characteristic zero, then $X_{p,\bar k}\cong X_{q,\bar k}$ by Lemma~\ref{lem:cancelcurve}, hence $p\sim q$ by Theorem~\ref{thm:A}(1). Conversely $p\sim q$ gives an isomorphism of the products over $\QQ$. So the new family satisfies parts (1)--(3) of Theorem~\ref{thm:A}, with the same relation $\sim$.

For $\kappa=-\infty$ consider $\cX\times\PP^1\to\PP^1_\QQ$; the fibres have no pluricanonical forms, again by the K\"unneth formula. If $(X_p\times\PP^1)_k\cong(X_q\times\PP^1)_k$, then the same holds over $\bar k$, hence over $\Qbar$ and over $\CC$ by Lemma~\ref{lem:ceupper}, and Lemma~\ref{lem:cancelP1} gives $X_{p,\CC}\cong X_{q,\CC}$, so $p\sim q$.
\end{proof}

\begin{remark}\label{rem:kappa0alldim}
The same argument with an elliptic curve $\mathcal E$ over $\QQ$ in place of $\Gamma$ gives families with $\kappa=0$ in every relative dimension $\dim X_p+n$, $n\ge0$, satisfying (1)--(3) of Theorem~\ref{thm:A}; these fibres are not simply connected for $n\ge1$. Combining a factor $\Gamma^n$ with a factor $\mathcal E^{n'}$ gives, for every $\kappa\ge0$, families of Kodaira dimension $\kappa$ in every relative dimension at least $\dim X_p+\kappa$; Lemma~\ref{lem:cancelcurve} applies verbatim. In contrast, varieties of general type, $\kappa=\dim$, have decidable isomorphism problem, see Section~\ref{ss:boundaries}.
\end{remark}

\subsection{Degrees of isomorphisms}

Let $\cL$ be a relatively very ample line bundle on $\cX/\PP^1_\QQ$ with $R^i\pi_*\cL=0$ for $i>0$ (replace a relatively very ample bundle by a sufficiently high power). Then $\pi_*\cL$ is locally free of some rank $N+1$, its formation commutes with base change, and for $p\in\PP^1(\QQ)$ the complete linear system of $\cL_p$ embeds $X_p$ into $\PP(H^0(X_p,\cL_p)^\vee)\cong\PP^N_\QQ$; a basis of $H^0(X_p,\cL_p)$, and hence equations of $X_p\subset\PP^N_\QQ$, is computable from $p$. We say that an isomorphism $\Phi\colon X_p\to X_q$ (over $\Qbar$) \emph{has degree at most $b$} if there is a rational map $\Psi\colon\PP^N\dashrightarrow\PP^N$ given by forms of degree $b$ whose restriction to $X_p$ is defined and equals $\Phi$ on a dense open set; and that $\Phi$ is \emph{polarised} if $\Phi^*\cL_q\cong\cL_p$.

\begin{lemma}\label{lem:everydegree}
Every isomorphism $\Phi\colon X_{p,\Qbar}\to X_{q,\Qbar}$ has some finite degree.
\end{lemma}

\begin{proof}
Let $\mathcal M=\Phi^*\cO(1)$, a line bundle on $X_p$, and let $\sigma_0,\dots,\sigma_N$ be the pullbacks of the coordinates, so that $\Phi=(\sigma_0:\dots:\sigma_N)$. For $b$ large, $\mathcal M^{-1}(b)$ has a nonzero section $\eta$ and the restriction map $H^0(\PP^N,\cO(b))\to H^0(X_p,\cO(b))$ is surjective (Serre vanishing). The sections $\sigma_j\eta$ of $\cO_{X_p}(b)$ are restrictions of forms $F_j$ of degree $b$, and $(F_0:\dots:F_N)$ agrees with $\Phi$ where $\eta\ne0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:degree}]
Suppose that $b(p,q)$ were computable with the stated property. Given $p,q$, the existence of a rational map of degree at most $b(p,q)$ restricting to an isomorphism $X_p\to X_q$ over an algebraically closed field is decidable by Truong's theorem \cite[Theorem~4.8]{Tru}, applied over $\CC$; the answer over $\CC$ and over $\Qbar$ is the same, since the relevant parameter sets are constructible sets defined over $\Qbar$ \cite[Theorem~2.1]{Tru}. By hypothesis and Theorem~\ref{thm:A}(1) the answer is ``yes'' if and only if $p\sim q$. So $\sim$ would be decidable, contradicting Theorem~\ref{thm:A}(2) (a universal ceer has a c.e.-complete class by Lemma~\ref{lem:completeclass}, and so is undecidable).

For the second statement, a polarised isomorphism $\Phi$ induces an isomorphism $H^0(X_q,\cL_q)\to H^0(X_p,\cL_p)$ and is therefore the restriction of a projective linear transformation $g\in\PGL_{N+1}$ with $g(X_p)=X_q$; conversely such $g$ gives a polarised isomorphism. The existence of $g\in\PGL_{N+1}(\Qbar)$ with $g(X_p)\subseteq X_q$ is expressed by an existential first-order formula over $\Qbar$: fixing generators $f_1,\dots,f_r$ of the homogeneous ideal of $X_q$ of degrees at most $D$, the condition is that each $f_\nu\circ g$ lies in the degree-$\deg f_\nu$ part of the ideal of $X_p$, a linear condition on the coefficients of $f_\nu\circ g$, which are polynomials in the entries of $g$. The theory of algebraically closed fields of characteristic zero is decidable (quantifier elimination), so this is decidable; and $g(X_p)\subseteq X_q$ implies equality because both are integral of the same dimension. Finally, every isomorphism $X_{p,\Qbar}\to X_{q,\Qbar}$ is defined over $\QQ$: by the proof of Theorem~\ref{thm:labeltest} it is the lift of an automorphism $a$ of $Z$ built from automorphisms of the $S_i$ which are defined over $\QQ$. Hence polarised isomorphism over $\QQ$ and over $\Qbar$ agree, and both are decidable.
\end{proof}

\begin{remark}\label{rem:degreegrowth}
Theorem~\ref{thm:degree} says more concretely that the degrees of the isomorphisms $X_{p}\to X_{q}$, as $p,q$ range over pairs with $p\sim q$, grow faster than every computable function of $(p,q)$ on an infinite set of pairs. The isomorphisms are lifts of automorphisms $\prod_if_i^{\times3}\times\mathrm{id}$ of $Z$, where each $f_i$ is a word in the deck involutions of $S_i$; the lengths of the words needed to witness $p\sim q$ cannot be computably bounded, since otherwise the word problem of $Q$ would be decidable. The polarised automorphisms of $X_p$ form the closed subgroup $\{g\in\PGL_{N+1}:g(X_p)=X_p\}$, a group scheme of finite type which is \'etale by Lemma~\ref{lem:autdisc}, hence finite.
\end{remark}

\subsection{An explicit bound for the dimension}

\begin{theorem}\label{thm:dimbound}
Let $G=\langle s_1,\dots,s_d\mid R_1,\dots,R_l\rangle$ be a finite presentation with words $h_i$ as in Theorem~\ref{thm:miller}, and put $\rho=\sum_j\abs{R_j}$. Then Theorem~\ref{thm:A} holds with a family of relative dimension $6m+2$, where
\[
m\le6\,(d^2+4d+1+l)+400000\,(d+1)\,(3d^2+13d+2+\rho+2l).
\]
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:manyrelators} and Section~\ref{ss:universalsystem}, $m\le\sum_{w\in\mathcal W}\bigl(6+n_X(B_w)+5n_Y(B_w)\bigr)$, where $B_w=\theta(w)$ is taken as the (not necessarily reduced) word obtained by substitution; Lemma~\ref{lem:kerchi} and Proposition~\ref{prop:MBreal} apply to arbitrary words representing elements of $\ker\chi$, with $n_X,n_Y$ the numbers of letters. Each $W_p$ and $\psi(W_p)$ has length at most $400M$, so $n_X(B_w)+5n_Y(B_w)\le5\abs{B_w}\le2000M\abs w=400000(d+1)\abs w$. Summing with Remark~\ref{rem:wordlengths} and $\abs{\mathcal W}=d^2+4d+1+l$ gives the bound.
\end{proof}

\begin{remark}\label{rem:dimsharp}
The bound is cubic in the size of the presentation, but the constants are large and not optimised. The factor $(d+1)$ comes from $M=200(d+1)$, which is needed only to fit $2d+2$ disjoint intervals of length $100$ into $[M,2M]$; any intervals of length $\ell\ge3$ with all exponents in $[M',2M']$ and $\ell\cdot2M'/12>16M'$, i.e.\ $\ell\ge97$, would do for the argument of Lemma~\ref{lem:C112} as written, and a finer analysis of pieces (Remark~\ref{rem:piecescomputed}) allows shorter intervals. Most of the cost is spent on the shifts $U^{\pm1}$ which move the base point of the generators $X^hB_0X^{-h}$ of $\ker\chi$; a presentation of $\ker\chi$ with fewer conjugations would reduce it. We have not tried to find the smallest $m$, and we do not know whether the dimension of a family with undecidable isomorphism problem can be bounded independently of everything, say by $10$.
\end{remark}

\subsection{Decidable boundary cases}\label{ss:boundaries}

The following cases of the isomorphism problem are decidable, which delimits Theorem~\ref{thm:A}.

\begin{enumerate}
\item \emph{Varieties of general type.} If $X$ and $X'$ are of general type, isomorphism is decidable \cite[Theorem~8.1]{Yas23}, see also \cite[Remark~12.3]{Poo14} and \cite[Remark~1.3]{Poo11}: an isomorphism respects the pluricanonical rings, whose generators can be computed, so isomorphism reduces to a problem for finitely many linear maps. Theorem~\ref{thm:kodaira} shows that every smaller Kodaira dimension admits undecidable families.
\item \emph{Polarised varieties.} Isomorphism respecting given ample line bundles is decidable over $\Qbar$ by the argument of Theorem~\ref{thm:degree}; this applies in particular to varieties with $\Pic\cong\ZZ$ and to Fano varieties, where every isomorphism respects the anticanonical class.
\item \emph{Bounded degree.} For a fixed bound on degrees, isomorphism is decidable by Truong \cite[Theorem~4.8]{Tru}.
\item \emph{K3 surfaces with finite automorphism group, and canonical or anticanonical bigness.} Yasuda proves decidability when $\omega_X$ or $\omega_X^{-1}$ is big \cite[Theorem~8.1]{Yas23} and for K3 surfaces with finite automorphism group \cite[Theorem~11.3]{Yas23}. The K3 surfaces in our construction have infinite automorphism groups, and their products and blowups have neither $\omega$ nor $\omega^{-1}$ big.
\item \emph{Curves.} Isomorphism of smooth projective curves over $\Qbar$ is decidable: genus $0$ and $1$ are classified by the $j$-invariant, and curves of genus at least two are of general type.
\item \emph{Finite automorphism data.} If $\Aut(X_{\Qbar})$ is finite and computable for all $X$ in a family, the twisted-forms problem over $\QQ$ is a Galois cohomology problem; Theorem~\ref{thm:A}(1) shows that in our family there are no nontrivial twists at all, every geometric isomorphism being defined over $\QQ$.
\end{enumerate}

\begin{remark}\label{rem:birational}
All fibres of $\cX$ are birational to $Z$, so birational equivalence is trivial on our family, and the construction says nothing about the decidability of birational equivalence of smooth projective varieties, which is open \cite[\S12.3]{Poo14}. In the opposite direction, Lemma~\ref{lem:birprod} shows that birational equivalence of products of K3 surfaces coincides with isomorphism of the factors up to permutation.
\end{remark}

\subsection{Positive characteristic}\label{ss:charp}

Our proof uses characteristic zero at several points.
\begin{enumerate}
\item The computation of the generic Picard number (Section~\ref{s:picard}) uses periods and the Lefschetz $(1,1)$ theorem. Over $\bar{\mathbb F}_p$ the Picard number of every K3 surface is even \cite[Corollary~17.2.9]{Huy16}, so the reductions of our surfaces have $\rho\ge6$; the stabiliser of the two conics may then contain additional automorphisms, and the argument of Theorem~\ref{thm:stab} fails. Over the function field of a curve over $\mathbb F_p$ with a non-isotrivial family, $\rho=5$ may be possible, but we have not proved it.
\item Lemma~\ref{lem:birprod} uses that a morphism with vanishing differential is constant; in characteristic $p$ this fails for inseparable maps such as the relative Frobenius, and the argument would have to be replaced.
\item The descent statements (every automorphism over $\bar k$ is defined over $\QQ$) use specialisation of K3 surfaces in characteristic zero; in characteristic $p$ one has to work with the specialisation homomorphism $\NS(S_{\bar\eta})\to\NS(S_{\bar s})$, which is injective but not surjective in general \cite[Proposition~17.2.10]{Huy16}.
\end{enumerate}
We expect the isomorphism problem to be undecidable over $\bar{\mathbb F}_p$ as well, but the present construction does not prove it. Note that over a finite field the isomorphism problem for varieties over that field is c.e., and Truong's bounded-degree algorithm works over every algebraically closed field \cite{Tru}.

\subsection{Questions}

\begin{enumerate}
\item What is the smallest dimension $e$ such that isomorphism of smooth projective varieties of dimension $e$ over $\Qbar$ is undecidable? Our method gives a cubic bound in the size of a presentation of a group with universal word problem. Is isomorphism of smooth projective surfaces decidable? Of K3 surfaces?
\item Is isomorphism of smooth projective varieties with trivial canonical bundle (Calabi--Yau, hyperk\"ahler or abelian varieties) decidable? Our fibres are blowups and do not have trivial canonical bundle.
\item The second part of Question~9.15 of \cite{Ganz00860}: is isomorphism of smooth affine surfaces decidable?
\item Is birational equivalence of smooth projective varieties over $\Qbar$ decidable? (Poonen \cite[\S12.3]{Poo14}.)
\item Does Theorem~\ref{thm:A} hold over $\bar{\mathbb F}_p$?
\item Can the family in Theorem~\ref{thm:A} be chosen with all fibres simply connected of Kodaira dimension zero and with \emph{finite} geometric automorphism groups? In our family $\Aut(X_{p,\Qbar})$ is the group of solutions $g$ with $g_\mu(p)=p$, which contains the solutions with $g_\mu=1$ and may well be infinite.
\end{enumerate}

\end{document}